\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{iftex}
\ifPDFTeX\usepackage[utf8]{inputenc}\fi
\usepackage{lmodern,amssymb,mathtools,microtype,needspace}
\usepackage[width=155mm,height=245.5mm,hmarginratio=1:1,top=29mm,headsep=6mm,headheight=14pt]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{ochre}{HTML}{98480C}
\definecolor{ink}{HTML}{174862}
\definecolor{pine}{HTML}{11605D}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=pine,urlcolor=pine,
  pdfauthor={MarseilleTeamMaths},
  pdftitle={The real Grothendieck constant of order four exceeds 3/2},
  pdfsubject={Real Grothendieck constants of orders three and four, version 1.0},
  pdfkeywords={Grothendieck inequality, spherical harmonics, cubic kernels, hemispherical strategies, correlation Bell inequalities},
  pdfinfo={DocumentDate={11 December 2026},Version={1.0},DOI={10.5281/zenodo.25087810}}]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\KG}{K_{\mathrm G}}
\newcommand{\B}{\mathcal B}
\newcommand{\Cc}{\mathcal C}
\newcommand{\bound}{\frac{23\,484\,375}{154\,210\,948}\,\pi^2}
\newcommand{\D}{\mathcal D}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ind}{\mathbf 1}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\tr}{tr}
\allowdisplaybreaks[1]
\title[The real Grothendieck constant of order four]{The real Grothendieck constant of order four exceeds \boldmath$3/2$}
\author{Marseille Team Maths}
\email{marseilleteam@proton.me}
\date{11 December 2026}
\thanks{Version 1.0. \href{https://doi.org/10.5281/zenodo.25087810}{DOI 10.5281/zenodo.25087810}.}

\begin{document}
\begin{abstract}
For the real Grothendieck constants of orders four and three, we prove
\(1.5055270762<K_{\mathrm G}(4)\le1.5189856861370\) and
\(1.44063581809<K_{\mathrm G}(3)\le1.4452157418528\).
For the kernel \(k_c(t)=t-ct^3\) of Bene and Vértesi on \(S^3\),
at \(c=7000/5211\), the score obtained by assigning each point
to itself is at least \(9\,624\,375\pi^2/63\,093\,368\) times
the largest score over pairs of measurable sign functions.
By discretizing \(S^3\), averaging over independent rotations of the row and column
grids, and approximating a rank factorization by rational matrices, we prove
the existence of
a \(7\,984\times7\,984\) integer matrix of rank at most twenty for which a
four-dimensional vector assignment scores more than \(1.501166\) times the
maximum over row and column signs.
For \(d\in\{3,4\}\), aligned hemispheres on \(S^{d-1}\) maximize the sign score for
\(0\le c\le c_d\), where \(c_3=1\) and \(c_4=35/27\). As
\(c\downarrow c_d\), the excess of the maximum sign score
over the score of aligned hemispheres has order \((c-c_d)^2\).
The lower bound in order three uses a \(1\,202\times321\) integer
matrix obtained by modifying Pokutta's witness. To certify the sign maximum of
the modified matrix, we use Pokutta's exhaustive search for high-scoring column
sign vectors.
The upper bounds combine
averages of spherical sign functions with a second variation at a
maximizing vector assignment.
\end{abstract}
\maketitle

\section{Introduction}

Let $n_1,n_2,d$ be positive integers, let $A=(a_{ij})\in\R^{n_1\times n_2}$,
and write $S^{d-1}$ for the unit sphere in $\R^d$. For lists
$u=(u_i)_{i=1}^{n_1}$ and $v=(v_j)_{j=1}^{n_2}$ of unit vectors, define
\[
 S_A(u,v)=\sum_{i=1}^{n_1}\sum_{j=1}^{n_2}a_{ij}\,u_i\cdot v_j,
 \qquad
 Q_d(A)=\max_{\substack{u\in(S^{d-1})^{n_1}\\v\in(S^{d-1})^{n_2}}} S_A(u,v).
\]
Since $S^0=\{-1,1\}$, the sign optimum $Q_1(A)$ is the maximum of
$\sum_{i,j}a_{ij}\varepsilon_i\varepsilon'_j$ over
$\varepsilon\in\{-1,1\}^{n_1}$ and $\varepsilon'\in\{-1,1\}^{n_2}$.
Since sign vectors span both coordinate spaces and the row signs can be reversed, $Q_1(A)>0$ for $A\ne0$. Letting the row and column counts vary independently over the positive integers gives the real Grothendieck constant of order $d$,
\[
  \KG(d)=\sup_{n_1,n_2\ge1}\ \sup_{0\ne A\in\R^{n_1\times n_2}}
                        \frac{Q_d(A)}{Q_1(A)} .
\]

Every choice of $u,v$ gives the lower bound $S_A(u,v)/Q_1(A)\le\KG(d)$ for $A\ne0$. For a $72\times360$ matrix $A$, Márton, Bene, Diviánszky and Vértesi computed $Q_1(A)$ exactly and evaluated $S_A(u,v)$ numerically at specified vectors in $S^3$, obtaining $S_A(u,v)/Q_1(A)\approx1.486092$ \cite[Table~4]{MBDV}. Bene and Vértesi proposed the
lower bound $\KG(4)\ge855\pi^2/5632=1.498315\ldots$ conditional on
their conjecture on hemispherical optimality \cite{BV}. We prove
the conjecture in dimensions three and four. The order-four lower bound below uses their kernel $t-ct^3$ at $c=7000/5211$, where aligned hemispheres are suboptimal.

\begin{theorem}\label{thm:main}
The real Grothendieck constants of orders four and three satisfy
\begin{align*}
 1.5055270762
   &<\frac{9\,624\,375\pi^2}{63\,093\,368}
         \le\KG(4)\le1.5189856861370,\\
 1.44063581809
   &<\KG(3)\le1.4452157418528 .
\end{align*}
There exists a $7\,984\times 7\,984$ integer matrix $A$ of rank
at most twenty such that $Q_4(A)>1.501166\,Q_1(A)$.
The proof of the order-three lower bound uses Pokutta's exhaustive search
for column sign vectors in the high-score range of his witness
\cite[Sec.~2.3]{Pokutta}.
\end{theorem}

Krivine's upper bound in order four is $\KG(4)\le\pi/2$, with
$\pi/2=1.570796\ldots$ \cite{Krivine,Pisier}.
In order three, Pokutta proved
$1.44063580573550<\KG(3)<1.450259749626$ \cite{Pokutta}.
Márton et al.\ also report an upper bound of $1.44705$ from unpublished
work of Porto et al.\ \cite{MBDV}. Proposition~\ref{strongthree:matrix} improves Pokutta's
lower bound by approximately $1.24\times10^{-8}$. The proof combines Pokutta's bound for column sign vectors of small reference score with his exhaustive search for the remaining high-scoring vectors. Section~\ref{strongthree:section} specifies both thresholds, computes the sign maximum of the modified matrix and evaluates its three-dimensional vector assignment. Both upper bounds in Theorem~\ref{thm:main} follow from spherical estimates valid for every finite matrix.

\subsection{The spherical problem}
Fix an integer $d\ge3$ and equip $S^{d-1}$ with the uniform
probability measure $\sigma$. We call a measurable function
$f:S^{d-1}\to[-1,1]$ a response. For $c\ge0$, let
$k_c(t)=t-ct^3$ be the kernel of Bene and Vértesi
\cite[Sec.~II.B]{BV}. For two responses $f,g$, define their score $\B_c(f,g)$ and the maximum
sign score $\Cc_c$ by
\begin{equation}\label{eq:game}
 \begin{aligned}
 \B_c(f,g)&=\iint_{S^{d-1}\times S^{d-1}}
 f(\omega)k_c(\omega\cdot\omega')g(\omega')\dd\sigma(\omega)\dd\sigma(\omega'),\\
 \Cc_c&=\sup_{f,g}\B_c(f,g).
 \end{aligned}
\end{equation}
In the supremum, $f$ and $g$ range independently over the real unit ball
of $L^\infty(\sigma)$. We suppress the fixed dimension $d$ in $\B_c$ and $\Cc_c$. We take $\sgn(0)=1$.
The score is a finite sum of products of integrals of $f$ and $g$
against coordinate monomials. Each monomial belongs to $L^1(\sigma)$,
so these integrals are weak-star continuous linear functionals on
$L^\infty(\sigma)$. Hence $\B_c$ is jointly continuous for the product
of the weak-star topologies. The unit ball of $L^\infty(\sigma)$
is weak-star compact, so $\B_c$ attains its maximum on the product
of two such balls.

To obtain a maximizing pair of sign functions, start with any maximizing
pair of responses. For fixed $g$, choose
$f(\omega)=\sgn\big(\int k_c(\omega\cdot\omega')g(\omega')\dd\sigma(\omega')\big)$.
The selected row sign maximizes the outer integrand at each $\omega$.
With that row response fixed, choose the column sign at $\omega'$ to be
the sign of $\int f(\omega)k_c(\omega\cdot\omega')\dd\sigma(\omega)$.
Neither replacement decreases the score, so the two sign functions still attain $\Cc_c$.

We compare $\Cc_c$ with two explicit scores. For $e\in S^{d-1}$ let
$H_e(\omega)=\sgn(e\cdot\omega)$. Two aligned hemispheres give
$L_c=\B_c(H_e,H_e)$, independent of $e$ by rotation invariance.
The row and column assignments $u(\omega)=\omega$ and
$v(\omega')=\omega'$ give the vector score
\[
 V_c=\iint k_c(\omega\cdot\omega')\,(\omega\cdot\omega')
                    \dd\sigma(\omega)\dd\sigma(\omega').
\]
With
$\mu=\int|\omega_d|\dd\sigma(\omega)$, the evaluations of
Bene and Vértesi \cite[Eqs.~(36) and (42)]{BV} are
\begin{equation}\label{eq:scores}
 V_c=\frac1d\left(1-\frac{3c}{d+2}\right),\qquad
 L_c=\mu^2\left(1-\frac{(3d+1)c}{(d+1)^2}\right).
\end{equation}
Section~\ref{sec:setup} derives both identities with our normalization.
For $V_c>0$ and each integer $N\ge1$, Proposition~\ref{prop:finite}
constructs a nonzero $N\times N$ matrix and bounds $Q_d(A)/Q_1(A)$ from
below. As $N\to\infty$, the lower bound tends to $V_c/\Cc_c$,
whence $\KG(d)\ge V_c/\Cc_c$.

Bene and Vértesi \cite[Conjecture~1]{BV} conjectured that for
every integer $d\ge3$ one has $\Cc_c=L_c$ throughout the interval
\[
       0\le c\le c_d,\qquad c_d=\frac{(d+1)(d+3)}{3(d+5)}.
\]
They proved that opposite cubic deformations of the boundaries give
$\Cc_c>L_c$ for $c>c_d$ \cite[Sec.~II.C and Appendix~A]{BV}.
As $c$ increases, $V_c/L_c$ increases wherever $L_c>0$, since
$(3d+1)/(d+1)^2-3/(d+2)=(d-1)/((d+1)^2(d+2))>0$.
In dimension four, $\Cc_c\ge L_c$ therefore gives, even without
the conjecture,
\begin{equation}\label{eq:endratio}
 \frac{V_c}{\Cc_c}\le\frac{V_c}{L_c}\le
 \frac{V_{c_4}}{L_{c_4}}=\frac{855\pi^2}{5632}=1.498315\ldots,
 \qquad 0\le c\le c_4=\frac{35}{27}.
\end{equation}
Thus we must take $c>c_4$ to prove $\KG(4)>3/2$ by this method.
In that range we need an upper bound on the excess $\Cc_c-L_c$.

\subsection{The maximum sign score above the threshold}
For a fixed pair $(f,g)$, write $\Delta_c=L_c-\B_c(f,g)$ for
its signed deficit relative to aligned hemispheres and abbreviate
$\Delta_{c_d}$ to $\Delta$. To compare the scores above the threshold
with the scores at $c=c_d$ and $c=0$, write $c=c_d/(1-\varepsilon)$ with
$0\le\varepsilon<1$. The identity
$(1-\varepsilon)k_c=k_{c_d}-\varepsilon k_0$ gives
$(1-\varepsilon)(\B_c(f,g)-L_c)=\varepsilon\Delta_0-\Delta$.
Taking the supremum over all pairs yields
\begin{equation}\label{eq:excess}
 (1-\varepsilon)(\Cc_c-L_c)
       =\sup_{f,g}(\varepsilon\Delta_0-\Delta).
\end{equation}
Thus a pair $(f,g)$ satisfies $\B_c(f,g)>L_c$ precisely when its
deficit $\Delta$ at the threshold is less than $\varepsilon\Delta_0$,
where $\Delta_0$ is its deficit for the linear kernel. The following
estimate compares these two deficits for each pair.

\begin{theorem}\label{thm:comparison}
In dimension four set
\begin{equation}\label{eq:params}
  \tau=\frac1{38},\qquad \delta=\frac{249}{250\,000},\qquad
  c(\eta)=\frac{c_4}{1-\eta\tau}\quad(0\le \eta\le1).
\end{equation}
For every pair of responses on $S^3$ and every $0\le \eta\le1$,
\begin{equation}\label{eq:target}
       \Delta-\eta\tau\Delta_0\ge-\delta\mu^2\eta^2,\qquad \mu=\frac4{3\pi}.
\end{equation}
Consequently
\[
    \frac{V_c}{\Cc_c}>\frac32
       \qquad\left(\frac{5320}{4077}=c(1/4)\le c\le c(1)=\frac{1330}{999}\right).
\]
At the right endpoint, $V_c/\Cc_c\ge\bound>1.50301$.
\end{theorem}

At $\eta=0$, inequality \eqref{eq:target} gives $\Delta\ge0$, hence
$\Cc_{c_4}=L_{c_4}$. Theorem~\ref{thm:global} identifies
all maximizing pairs and bounds the deficit of any pair of responses
in terms of its distance to the nearest maximizing pair.

Substitution of the deficit bound \eqref{eq:target} into the identity
\eqref{eq:excess}, followed by evaluation of $V_c$ and $L_c$ from
\eqref{eq:scores}, yields
\begin{equation}\label{eq:ratio}
 \frac{V_{c(\eta)}}{\Cc_{c(\eta)}}\ge
 \frac{(19-54\eta\tau)\pi^2}{384(44/135-\eta\tau+\delta \eta^2)} .
\end{equation}
At $\eta=1$ the right-hand side exceeds $3/2$ provided
$\delta<(19-54\tau)\pi^2/576-44/135+\tau=0.001600\ldots$.
Theorem~\ref{thm:comparison} gives $\delta=249/250\,000=0.000996$.
More generally, put $K=\delta/\tau^2$ and $\varepsilon=\eta\tau$.
By cross multiplication, the lower bound in \eqref{eq:ratio}
exceeds $3/2$ precisely when
\[
 \left(\frac{19\pi^2}{576}-\frac{44}{135}\right)
       +\left(1-\frac{3\pi^2}{32}\right)\varepsilon-K\varepsilon^2>0 .
\]
For $K=1.438224$ the quadratic attains its maximum at
$\varepsilon=(1-3\pi^2/32)/(2K)$, close to $1/38$. Using only the separate estimates of
$\Delta_0$ and $\Delta$ in Section~\ref{sec:order} gives
$K=40$, for which the quadratic is negative for every $\varepsilon$.

\subsection{Stability and the transition}
To describe the maximizing pairs, let $\norm{\cdot}_1$ denote
the $L^1(\sigma)$ norm and define the distance to the set of
aligned pairs by
\[
 \D(f,g)=\min_{e\in S^{d-1}}
      \big(\norm{f-H_e}_1+\norm{g-H_e}_1\big).
\]
The map $e\mapsto H_e$ is continuous in $L^1(\sigma)$ by dominated
convergence, since every equator has measure zero. Compactness of
$S^{d-1}$ therefore gives a minimum.

\begin{theorem}\label{thm:global}
Let $d\in\{3,4\}$. If $0\le c\le c_d$ and $\theta=c/c_d$, then
for all responses
\[
 \Delta_c\ge (1-\theta) A_d\,\D(f,g)^2+\theta B_d\,\D(f,g)^4,
\]
where $A_3=1/32$, $B_3=1/2560$, $A_4=1/48$ and $B_4=\pi^2/40960$.
In particular $\Cc_c=L_c$, and the only maximizing pairs are
$(H_e,H_e)$ up to changes on null sets.

For fixed $c\in[0,c_d]$, consider the exponents $p>0$ for which
there exists a constant $C=C(d,c,p)>0$ such that
$\Delta_c\ge C\D(f,g)^p$ for every pair of responses. The smallest
such $p$ is two if $c<c_d$ and four if $c=c_d$.
Above the threshold the classical optimum satisfies
\begin{equation}\label{eq:theta}
        \Cc_c-L_c\asymp_d (c-c_d)^2\qquad(c\downarrow c_d),
\end{equation}
where the comparison is by positive constants depending only on $d$.
\end{theorem}

The equality $\Cc_c=L_c$ proves the conjecture of Bene and Vértesi
for $d=3,4$. Evaluating $V_{c_d}/L_{c_d}$ gives the two lower
bounds reported conditionally in \cite[Table~I]{BV}. Their exact forms are
$\KG(3)\ge64/45$ by \cite[Eq.~(108)]{BV} and $\KG(4)\ge855\pi^2/5632$
by \cite[Eq.~(65), $d=4$]{BV}.
At $c=10\,000/7\,479$, an estimate for a variance on the equator yields
$V_c/\Cc_c>1.50436421645$ (Theorem~\ref{lowerfour:refinement}).
The covariance estimate in Theorem~\ref{lowerfour:covariance} improves
the lower bound at $c=7\,000/5\,211$. The same discretization gives
the finite-matrix bound in Corollary~\ref{lowerfour:finite-improved}.

\subsection{Finite constructions and Bell inequalities}
For a bipartite correlation Bell inequality with coefficient matrix
$A$, the local bound is $Q_1(A)$, since deterministic responses are
sign lists. By Tsirelson's theorem \cite{Tsirelson}, the products
$u_i\cdot v_j$ for unit vectors in $\R^4$ can be realized as
correlations of observables with outcomes $\pm1$ on a maximally
entangled state in $\mathbb C^4\otimes\mathbb C^4$
\cite[Theorem~3]{AGT}. Thus the integer matrix in
Theorem~\ref{thm:main} gives a Bell inequality for which such a
quantum strategy attains more than $1.501166$ times the local bound.

Table~\ref{tab:finite-four} compares four explicit matrices.
In the first three rows the reported quotient is obtained by dividing the score $S_A(u,v)$ of
specified four-dimensional vectors by the exact maximum $Q_1(A)$.
In the last row the reported denominator is the largest sign score found in a numerical
search. This denominator is at most $Q_1(A)$, so the last quotient
can exceed $S_A(u,v)/Q_1(A)$.

\begin{table}[htbp]
\caption{Four published comparisons of vector and sign scores in
dimension four. The reported quotients are approximate.}\label{tab:finite-four}
\centering
\small
\begin{tabular}{@{}lrrl@{}}
\hline
Source & Matrix size & $Q_1(A)$ & Reported quotient\\
\hline
\cite[Sec.~III.B]{DBV}    & $92\times92$   & $419\,810\,256$ & $1.48217$\\
\cite[Table~II(b)]{DVP}  & $60\times360$  & $33\,135\,128$  & $1.48579$\\
\cite[Table~4]{MBDV}     & $72\times360$  & $164\,850\,797$ & $1.486092$\\
\cite[Table~II(a)]{DVP}  & $300\times300$ & undetermined    & $1.49956$ (heuristic)\\
\hline
\end{tabular}
\end{table}

For the $92\times92$ matrix of Diviánszky, Bene and Vértesi
\cite[Sec.~III.B]{DBV}, Designolle, Vértesi and Pokutta give the
quotient $1.48217$ to five decimal places \cite[Table~II and caption]{DVP}. For the $60\times360$ matrix,
the vector score has an explicit algebraic expression
\cite[Sec.~III.C]{DVP}. 
Márton et al.\ evaluated the vector score numerically for the
$72\times360$ matrix supplied by Designolle \cite[Sec.~4.1]{MBDV}.
For our finite construction we partition $S^3$ into fourteen latitude
bands in Hopf coordinates and discretize the two phase circles in each
band. After antipodes are identified, the grid has $7\,984$
directions. We rotate two copies independently. For every pair of
rotations the resulting matrix has sign optimum at most $\Cc_c$, and
at $c=7\,000/5\,211$ the expected vector score exceeds $1.501166\,\Cc_c$.
Some pair of rotations therefore gives a real matrix with
$Q_4(A)>1.501166\,Q_1(A)$. Rational approximation of a rank factorization,
followed by clearing denominators, gives the integer matrix in
Theorem~\ref{thm:main}.

For a second matrix supplied by Designolle, the $80\times269$ matrix
denoted by $M_5$ in \cite{Pokutta}, Márton et al.\ computed
$Q_1(M_5)=919\,782\,264$ \cite[Table~4]{MBDV}. Using rational vector assignments for $M_5$, Pokutta obtains $\KG(5),\KG(6)>1.49936$
\cite[Remark~1]{Pokutta}. Since $\R^4$ embeds isometrically in $\R^d$
for $d\ge4$, the order-four lower bound in Theorem~\ref{thm:main} also applies to every $\KG(d)$ with $d\ge4$.

\subsection{Outline of the proofs}
Write $s$ and $w$ for the half-sum and half-difference of the odd
parts of the responses. At the threshold the score splits as
$\B_{c_d}(s,s)-\B_{c_d}(w,w)$. We compare the loss
$L_{c_d}-\B_{c_d}(s,s)$ with the contribution $-\B_{c_d}(w,w)$ of the half-difference.
Choose the last coordinate axis along the first moment of $s$,
or choose any axis if this moment vanishes. Let $q$ and $r$ be the
losses in the first and third moments along this axis relative
to the sign of the last coordinate. Equation~\eqref{eq:qr} defines both losses.

For the first order-four estimate, with $\tau=1/38$, a bound on the joint projection onto harmonics of
degrees one and three suffices whenever $q/\mu\ge23/100$ or
$r/\mu\ge1/25$ (Section~\ref{sec:spectral}). Inside the remaining
rectangle we use $|w|\le1-|s|$ to compare the responses along
opposite half-meridians. The term linear in $q$ in our upper
bound for $-\B_{c_d}(w,w)$ then cancels the corresponding term in
the lower bound for $L_{c_d}-\B_{c_d}(s,s)$
(Sections~\ref{sec:moments} and~\ref{sec:meridians}).
Two squared terms in the bound for $-\B_{c_d}(w,w)$ control the horizontal and
vertical components of the first moment of $w$ when we subtract
$\tau\Delta_0$ from $\Delta$. Section~\ref{sec:four} combines the
estimates in dimension four. Section~\ref{sec:refined-four} uses the
variance, over directions on the equator, of a weighted integral
along opposite half-meridians to improve the bound
for $V_c/\Cc_c$. Section~\ref{lowerfour:covariance-section} then uses the covariance of cubic harmonics on the equator to prove the order-four lower bound in Theorem~\ref{thm:main}. Section~\ref{sec:stability} proves stability in both
dimensions and uses the cubic deformation of Bene and Vértesi to
show that the exponents in Theorem~\ref{thm:global} are sharp.

Section~\ref{lowerthree:section} computes the exact sign maxima of three matrices,
each with $321$ columns. The $1\,202$-row matrix in
Proposition~\ref{strongthree:matrix} gives the largest of the three certified lower bounds.
Section~\ref{upper:section} derives upper bounds valid for all finite matrices
by isolating the degree-one component of a correlation of random
signs. Section~\ref{sec:final-bounds} proves the two upper bounds in Theorem~\ref{thm:main}.
Section~\ref{sec:degree-five} compares vector and sign scores for
odd zonal polynomials of degree at most five on $S^2$.
Section~\ref{five:section} bounds the quotient for matrices with
at most five columns, in every vector dimension.

A separate analytic supplement \cite{MarseilleTeamMaths} studies the principal-value kernel
$1/(x\cdot y)$ on $S^2$ and its relation to the proposed value $1/\log 2$
for $\KG(3)$. The proofs of Theorem~\ref{thm:main} are independent of the
supplement. Section~\ref{sec:questions} gives the relevant results and the
remaining question.

The certificate archive, \path{F_Grothendieck_article_certificates.zip}, is
available with this article at \href{https://doi.org/10.5281/zenodo.25087810}{Zenodo}.
Its README lists the programs, their input files and the commands for reproducing
the finite calculations. Paths below are relative to the \path{certificates/}
directory. We give paths within the baseline directory
\path{rounding/precedent/precedent/v08/} relative to that directory.

\section{Spherical scores and finite matrices}\label{sec:setup}

\subsection{Finite matrices from spherical scores}
Bene and Vértesi use a partition of the sphere for the Davie--Reeds kernel
\cite[Sec.~II.A]{BV}. Applying their partition argument to $k_c(t)=t-ct^3$
gives $\KG(d)\ge V_c/\Cc_c$ when $V_c>0$. We give an explicit lower
bound on the fraction of $V_c/\Cc_c$ attained by an $N\times N$ matrix.
On each side, we choose $N$ random diameters and round each point
of the sphere to the nearest of their $2N$ endpoints. Opposite
endpoints correspond to the same row or column with opposite signs.
The two lists of diameters are independent, so each contributes the
same factor to the expected vector score.
For a related use of a common random rotation to prove an upper
bound in dimension three, see \cite[Sec.~5]{Pokutta}.

\begin{proposition}\label{prop:finite}
Let $d\ge3$ and $N\ge1$ be integers, and let $c\ge0$ satisfy
$V_c>0$. There is a nonzero real
$N\times N$ matrix $A$ of rank at most $\binom{d+2}{3}$ satisfying
\begin{equation}\label{eq:finiteN}
 \frac{Q_d(A)}{Q_1(A)}\ge
       \big(1-(N+1)^{-2/(d-1)}\big)^2\,\frac{V_c}{\Cc_c}.
\end{equation}
\end{proposition}

\begin{proof}
Fix two lists $u=(u_i)_{i=1}^N$ and $v=(v_j)_{j=1}^N$ of unit
vectors in $\R^d$. For $\omega\in S^{d-1}$, let $i_u(\omega)$ be
the least index $i$ attaining $\max_{1\le k\le N}|\omega\cdot u_k|$
and set
\[
  s_u(\omega)=\sgn(\omega\cdot u_{i_u(\omega)}),\qquad
  R_u(\omega)=s_u(\omega)u_{i_u(\omega)} .
\]
Thus $R_u(\omega)$ is a nearest point to $\omega$ among the $2N$
endpoints $\{\pm u_i\}_{i=1}^N$. Define $i_v$, $s_v$ and
$R_v$ by the same rule for $v$. These maps are measurable since
the index is determined by finitely many comparisons of continuous
functions. For $1\le i,j\le N$, put
\[
 a_{ij}=\iint_{\{i_u(\omega)=i,\ i_v(\omega')=j\}}
       s_u(\omega)s_v(\omega') k_c(\omega\cdot\omega')
                    \dd\sigma(\omega)\dd\sigma(\omega').
\]
With $A=(a_{ij})$, any two sign lists $(\varepsilon_i)$ and
$(\varepsilon'_j)$ give the score $\sum_{i,j}a_{ij}\varepsilon_i\varepsilon'_j
=\B_c(f,g)$ for the responses
$f(\omega)=s_u(\omega)\varepsilon_{i_u(\omega)}$ and
$g(\omega')=s_v(\omega')\varepsilon'_{i_v(\omega')}$.
Thus $Q_1(A)\le\Cc_c$ for every choice of $u$ and $v$. Assigning
$u_i$ to row $i$ and $v_j$ to column $j$ gives
\[
 S_A(u,v)=\iint k_c(\omega\cdot\omega')\,
       R_u(\omega)\cdot R_v(\omega')\dd\sigma(\omega)\dd\sigma(\omega').
\]
On the sphere the kernel equals
$|\omega|^2|\omega'|^2(\omega\cdot\omega')-c(\omega\cdot\omega')^3$.
Grouping by the $\binom{d+2}{3}$ cubic monomials in $\omega$ gives
terms of the form $p(\omega)q(\omega')$. Integrating one such term
over the signed cells gives a rank-at-most-one matrix. The row factor
has entries $\int_{i_u=i}s_u p\,\dd\sigma$ and the column factor has
entries $\int_{i_v=j}s_v q\,\dd\sigma$. Summing over the cubic
monomials gives $\operatorname{rank}A\le\binom{d+2}{3}$.

Now sample $u_1,\ldots,u_N,v_1,\ldots,v_N$ independently from
$\sigma$, so that $A$ and $S_A(u,v)$ both depend on the sampled lists. For
any $D\in\mathrm{SO}(d)$, the inner products $(D\omega)\cdot(Du_i)$
equal $\omega\cdot u_i$ for every $i$. Thus the least maximizing
index and the selected sign are preserved, and
$R_{Du}(D\omega)=D R_u(\omega)$, where $Du=(Du_i)_{i=1}^N$.
The law of $Du$ is the law of $u$. If $D\omega=\omega$, then
\[
  \E R_u(\omega)=\E R_{Du}(D\omega)=D\,\E R_u(\omega).
\]
Since $d\ge3$, the only vectors fixed by every rotation that fixes
$\omega$ are the multiples of $\omega$. Taking the inner product with $\omega$
gives
\[
 \mathbb E R_u(\omega)=a_N\omega,\qquad
 a_N=\mathbb E\max_{1\le i\le N}|\omega\cdot u_i| .
\]
By rotation invariance $a_N$ is independent of $\omega$. Since
$\mathbb E R_v(\omega')=a_N\omega'$ as well, independence of the
two lists and Fubini's theorem give $\mathbb E S_A(u,v)=a_N^2V_c$.

To estimate $a_N$, fix $\omega$ and put $\ell_d=(d-1)/2\ge1$.
Each $\omega\cdot u_i$ has the distribution of a coordinate $Z$
of a uniform point, with density proportional to $(1-z^2)^{\ell_d-1}$
on $[-1,1]$. Write $F_d(t)=\Pr(1-|Z|\le t)$. By symmetry, $F_d(t)$ is twice the integral of the density over $[1-t,1]$. Substitution
of $z=1-t b$ and normalization by $F_d(1)=1$ give
\[
 F_d(t)=t^{\ell_d}\,
    \frac{\int_0^1(2b-tb^2)^{\ell_d-1}\dd b}
         {\int_0^1(2b-b^2)^{\ell_d-1}\dd b}
       \ge t^{\ell_d}\qquad(0\le t\le1).
\]
The rounding error $e_N=1-\omega\cdot R_u(\omega)$ is the minimum
of the $N$ independent variables $1-|\omega\cdot u_i|$.
Consequently
\[
 \Pr(e_N^{\ell_d}>t)
    =\big(1-F_d(t^{1/\ell_d})\big)^N\le(1-t)^N
    \qquad(0\le t\le1).
\]
Since $\mathbb E[e_N]=1-a_N$, Jensen's inequality and integration
of this tail yield
\[
 (1-a_N)^{\ell_d}\le\mathbb E[e_N^{\ell_d}]
      \le\int_0^1(1-t)^N\dd t=\frac1{N+1}.
\]
Some realization of the two lists attains $S_A(u,v)\ge a_N^2V_c$,
since the right-hand side is the expectation of the left-hand side.
The score is positive for these lists, so $A\ne0$ and $Q_d(A)\ge a_N^2V_c$.
Since sign vectors span $\R^N$, we also have $0<Q_1(A)\le\Cc_c$.
Together with $a_N\ge1-(N+1)^{-1/\ell_d}$, these inequalities prove
\eqref{eq:finiteN}.
\end{proof}

Taking the supremum over matrices and letting $N$ tend to infinity gives
\begin{equation}\label{eq:finite}
             \KG(d)\ge V_c/\Cc_c\qquad (d\ge3,\ V_c>0).
\end{equation}
In dimension four the rank bound in Proposition~\ref{prop:finite}
is twenty, independently of $N$.

\subsection{Harmonic projections}\label{sec:harmonicprojections}
On $S^{d-1}$ we decompose the cubic kernel into harmonics of degrees
one and three. Section~\ref{sec:moments} uses the corresponding
operators on the equator $S^{d-2}$ to compute the coefficients of
the horizontal moments.

For any integer $n\ge2$, use the uniform probability measure on
$S^{n-1}$ for all norms, inner products and integral operators.
For $j\ge0$ let $P_j$ be the orthogonal projection in $L^2$ onto
the restrictions of homogeneous harmonic polynomials of degree $j$.
For $i=1,2,3$ let $\mathsf T_i$ be the integral operator with
kernel $(\omega\cdot\omega')^i$. Then
\begin{equation}\label{eq:harmonics}
 \begin{aligned}
 \mathsf T_1&=\frac1nP_1,\qquad
 \mathsf T_2=\frac1nP_0+\frac{2}{n(n+2)}P_2,\\
 \mathsf T_3&=\frac{3}{n(n+2)}P_1+
               \frac{6}{n(n+2)(n+4)}P_3 .
 \end{aligned}
\end{equation}
These are instances of the Funk--Hecke formula
\cite[Theorem~1.2.9]{DX}. To check the normalization directly,
let $\Omega$ be uniform on $S^{n-1}$. For $j=1,2,3$,
\[
 \mathbb E\prod_{a=1}^{2j}\Omega_{i_a}
  =\frac{1}{n(n+2)\cdots(n+2j-2)}
        \sum_{\mathcal P}\ \prod_{\{a,b\}\in\mathcal P}\delta_{i_a i_b},
\]
where the sum is over pairings of $\{1,\ldots,2j\}$ and
$\delta_{kl}$ is the Kronecker delta. Indeed, the numerator is
the corresponding Gaussian moment, obtained by differentiating
$\exp(|t|^2/2)$ at $t=0$. A standard Gaussian vector has independent
radius and direction, and integration by parts gives the denominator
as the Gaussian radial moment $\mathbb E\|G\|^{2j}$ for $G\sim N(0,I_n)$.

A homogeneous harmonic polynomial of degree $j$ is represented by a symmetric
trace-free tensor. When $\mathsf T_j$ acts on such a polynomial,
a pairing between two tensor indices takes a trace and vanishes.
Each of the remaining $j!$ pairings matches the tensor indices with the
kernel indices, giving the coefficient of $P_j$ in \eqref{eq:harmonics}.
The same moment formula gives $\mathsf T_2 1=1/n$ and
$\mathsf T_3(\omega_i)=3\omega_i/(n(n+2))$. For $j=2,3$ the range of
$\mathsf T_j$ lies in the space of restrictions of homogeneous
polynomials of degree $j$. Every such polynomial is the sum of a harmonic polynomial
and $|\omega|^2$ times a homogeneous polynomial of degree $j-2$.
Self-adjointness now gives $\mathsf T_j=0$ on the orthogonal complement
of the harmonics of degrees $j$ and $j-2$, for $j=2,3$.

\subsection{Coordinates and moments}
To compute the hemisphere score $L_c$ and the identity vector
score $V_c$, put $m=d-1$ and write
\[
 \omega=(\rho\xi,z),\qquad \rho=\sqrt{1-z^2},\qquad \xi\in S^{m-1},
 \qquad \dd\sigma=\gamma\rho^{m-2}\dd z\dd\nu(\xi),
\]
where $\nu$ is the uniform probability measure on the equator.
The constant $\gamma$ makes the height density
$\gamma(1-z^2)^{(m-2)/2}$ integrate to one on $[-1,1]$.
Integrating $|z|$ and $|z|^3$ against this density gives
$\mu=2\gamma/m$ and $\int |z|^3\dd\sigma=2\mu/(m+2)$.
In particular $(\gamma,\mu)=(1/2,1/2)$ for $d=3$ and
$(\gamma,\mu)=(2/\pi,4/(3\pi))$ for $d=4$.

For a response $\varphi$ and $j=1,3$ write
$M_j(\varphi)=\int\omega^{\otimes j}\varphi(\omega)\dd\sigma(\omega)$.
Expanding the powers of $\omega\cdot\omega'$ gives
\begin{equation}\label{eq:tensor}
 \B_c(\varphi,\varphi)=|M_1(\varphi)|^2-c\norm{M_3(\varphi)}_{\mathrm F}^2 ,
\end{equation}
with the Frobenius norm. For $H=\sgn z$, the first moment is
$\mu e_d$. The nonzero entries of $M_3(H)$ are its vertical entry
$2\mu/(m+2)$ and the permutations of entries with indices $(i,i,d)$,
$i\le m$. By symmetry these latter entries are all equal, and
their common value is $\int |z|(1-z^2)\dd\sigma/m=\mu/(m+2)$.
Thus $\norm{M_3(H)}_{\mathrm F}^2=(4+3m)\mu^2/(m+2)^2$, which gives
$L_c$ in \eqref{eq:scores}. For fixed $\omega$, the inner product
$\omega\cdot\omega'$ has the same distribution as a single coordinate
of a uniform point. The second and fourth moments of $\omega\cdot\omega'$ are $1/d$ and
$3/[d(d+2)]$. Subtracting $c$ times the fourth moment from the
second gives $V_c$ in \eqref{eq:scores}.

\subsection{The common axis}
For the analysis of the cubic kernel we now take $d\in\{3,4\}$ unless another dimension is specified. For any
response $f$, write $f_o(\omega)=(f(\omega)-f(-\omega))/2$ for its
odd part. Since the kernel changes sign when either argument is
replaced by its antipode, $\B_c(f,g)=\B_c(f_o,g_o)$. For every $e$,
taking the odd part also preserves $\norm{f-H_e}_1$. Indeed,
$\norm{f-H_e}_1=1-\int fH_e\dd\sigma$, and the even part of $f$
integrates to zero against $H_e$. Set
\begin{equation}\label{eq:sw}
 s=\frac{f_o+g_o}{2},\qquad w=\frac{f_o-g_o}{2},\qquad
 |s|+|w|\le1,\qquad
 \B_c(f,g)=\B_c(s,s)-\B_c(w,w).
\end{equation}
The pointwise constraint follows from
$|s|+|w|=\max(|f_o|,|g_o|)$, and the score identity from symmetry.
Choose the last coordinate vector $e_d$ so that
$M_1(s)=|M_1(s)|e_d$. When $M_1(s)=0$, fix any unit vector as the last coordinate vector.
On the northern hemisphere use the expectation $\E$ for
$\dd\nu(\xi)\dd\kappa(z)$, where
$\dd\kappa(z)=2\gamma\rho^{m-2}\dd z$ on $[0,1]$. For antipodally
even integrands this gives the integral on the whole sphere. Define
\begin{equation}\label{eq:qr}
 \begin{aligned}
 U&=1-s,\qquad q=\E[zU],\qquad r=\E[z^3U],\\
 M&=\E[zs]=\mu-q=|M_1(s)|,\qquad
 R=\E[z^3s]=\frac{2\mu}{m+2}-r .
 \end{aligned}
\end{equation}
Here $U$ measures the loss of $s$ relative to the northern sign $+1$.
We have $|w|\le U\le2$, $|w|\le1$ and $0\le r\le q\le\mu$.
The factor $z^3$ in $r$ gives greater relative weight to loss
far from the equator than the factor $z$ in $q$. Taking
$e=e_d$ in the minimum defining $\D(f,g)$ gives
\[
 \D(f,g)\le\norm{f_o-H}_1+\norm{g_o-H}_1
          =2\int(1-sH)\dd\sigma=2\E U .
\]

We use the following elementary estimate here and in
Section~\ref{sec:four}. If a measure on $[0,1]$ has density
$0\le\varpi\le b$ with $b>0$ and total mass $a$, then its first moment
is at least $a^2/(2b)$. Indeed $a/b\le1$, and the extremal density $b\ind_{[0,a/b]}$ has mass $a$
and first moment $a^2/(2b)$. Integrate the pointwise inequality $(z-a/b)(\varpi(z)-b\ind_{[0,a/b]}(z))\ge0$.
The image of $U\dd\kappa\dd\nu$ under $(\xi,z)\mapsto z$ has density
$2\gamma\rho^{m-2}\int U\dd\nu\le4\gamma$, mass $\E U$ and first
moment $q$, so the density bound gives $q\ge(\E U)^2/(8\gamma)$.
For the linear deficit, \eqref{eq:sw} and \eqref{eq:tensor} give
$\Delta_0=\mu^2-M^2+|M_1(w)|^2$. Using $M=\mu-q$ and $q\le\mu$ yields
\begin{equation}\label{eq:mass}
 q\ge\frac{(\E U)^2}{8\gamma}\ge\frac{\D(f,g)^2}{32\gamma},
 \qquad
 \Delta_0=2\mu q-q^2+|M_1(w)|^2\ge\mu q .
\end{equation}

\section{A spectral bound from great circles}\label{sec:spectral}

At $c=c_d$ the kernel has a negative eigenvalue in degree three, so
the degree-three component of $w$ contributes positively to the score
in \eqref{eq:sw}. For a response $\varphi$, orthogonality gives
$\norm{P_1\varphi}_2^2+\norm{P_3\varphi}_2^2\le\norm{\varphi}_2^2\le1$.
To sharpen this bound, we restrict $P_1\varphi+P_3\varphi$ to great
circles. Each restriction is a trigonometric polynomial with
frequencies in $\{\pm1,\pm3\}$.

\begin{lemma}\label{lem:circle}
For $n\ge2$ and every real measurable function $\varphi$ on $S^{n-1}$
with $|\varphi|\le1$, we have
\begin{equation}\label{eq:circle}
       \norm{P_1\varphi}_2^2+\norm{P_3\varphi}_2^2\le\frac{80}{9\pi^2}.
\end{equation}
For $n=2$, equality holds for $\varphi(\phi)=\sgn(\cos\phi)$.
\end{lemma}

\begin{proof}
We first compare the $L^1$ and $L^2$ norms on the circle
with measure $\dd\phi/(2\pi)$. Write $\mathcal P_j$ for the
orthogonal projection onto frequencies $\pm j$. Let $h$ be a
nonzero real trigonometric polynomial with frequencies in
$\{\pm1,\pm3\}$ and set $s_h=\sgn h$. Since $e^{3\mathrm i\phi}h(\phi)$
is a polynomial of degree at most six in $e^{\mathrm i\phi}$, $h$
has at most six zeros on the circle, counted with multiplicity.
Only zeros of odd multiplicity change the sign. On a half-turn
starting away from the zeros, the number of sign changes is odd
because $h(\phi+\pi)=-h(\phi)$. The changes repeat on the second
half-turn, so there are either two or six in all.

If there are two changes, they are antipodal. Thus $s_h$ equals $1$
on one semicircle and $-1$ on the other, up to null sets, and
$\norm{\mathcal P_j s_h}_2^2=8/(\pi^2j^2)$ for $j=1,3$.
If there are six changes, let $\vartheta_1,\vartheta_2,\vartheta_3$
be the successive angular gaps on a half-turn starting at a change.
These angles are positive and sum to $\pi$. By a rotation and a
change of sign we may take the first change at zero and the sign
on the first arc to be positive. For $j=1,3$, integrating over the
three alternating arcs gives
\[
  \int_0^\pi s_h(\phi)e^{\mathrm i j\phi}\dd\phi
  =-\frac{2}{\mathrm i j}
     \left(1-e^{\mathrm i j\vartheta_1}
                 +e^{\mathrm i j(\vartheta_1+\vartheta_2)}\right).
\]
The integrand is $\pi$-periodic almost everywhere and the two conjugate Fourier
coefficients have equal modulus. Taking the squared modulus and
using $\cos(j(\vartheta_1+\vartheta_2))=-\cos(j\vartheta_3)$ yields
\[
 \norm{\mathcal P_j s_h}_2^2=\frac8{\pi^2j^2}
       \left(3-2\sum_{i=1}^3\cos(j\vartheta_i)\right).
\]
To compare the two frequencies, put
\[
 \mathcal S=\prod_{i=1}^3\sin(\vartheta_i/2),\qquad
 \mathcal R=\prod_{i=1}^3(1+2\cos\vartheta_i).
\]
The addition formulas give
\[
 \sum_{i=1}^3\cos\vartheta_i=1+4\mathcal S,\qquad
 \sum_{i=1}^3\cos(3\vartheta_i)=1-4\mathcal S\mathcal R .
\]
Indeed, the three angles in the second sum add up to $3\pi$,
and $\sin(3\vartheta_i/2)=\sin(\vartheta_i/2)(1+2\cos\vartheta_i)$.

We claim that $\mathcal R\le8$. If $\mathcal R>0$, all three factors
are positive since at most one angle can exceed $2\pi/3$. On
$(0,2\pi/3)$ the function $\log(1+2\cos t)$ has second derivative
$-2(2+\cos t)/(1+2\cos t)^2<0$. Jensen's inequality at the mean
angle $\pi/3$ gives $\mathcal R\le(1+2\cos(\pi/3))^3=8$.
Thus in the case of six changes we obtain
\[
 \norm{\mathcal P_1s_h}_2^2+\norm{\mathcal P_3s_h}_2^2
   =\frac8{\pi^2}\left(\frac{10}{9}
              +8\mathcal S\left(\frac{\mathcal R}{9}-1\right)\right)
   \le\frac{80}{9\pi^2}.
\]
The same bound holds with equality in the case of two changes.
Since $h$ belongs to the range of $\mathcal P_1+\mathcal P_3$,
Cauchy--Schwarz now gives
\[
 \norm{h}_1=\ip{h}{s_h}=\ip{h}{(\mathcal P_1+\mathcal P_3)s_h}
                 \le\sqrt{\frac{80}{9\pi^2}}\,\norm{h}_2 .
\]

On the sphere take $h=(P_1+P_3)\varphi$. The circle inequality
applies to the restriction of $h$ to every great circle, including circles where the restriction is identically zero. Rotate a fixed great circle according
to Haar probability on $\mathrm{SO}(n)$. Each point of this circle
becomes uniformly distributed on the sphere, so the averages of
the $L^1$ norm and the squared $L^2$ norm of the restrictions are
$\norm{h}_1$ and $\norm{h}_2^2$, respectively. Averaging the
inequality and applying Cauchy--Schwarz in the rotation variable
therefore gives $\norm{h}_1\le\sqrt{80/(9\pi^2)}\,\norm{h}_2$
on the sphere. As $|\varphi|\le1$, we conclude that
\[
 \norm{h}_2^2=\ip{h}{\varphi}\le\norm{h}_1
             \le\sqrt{\frac{80}{9\pi^2}}\,\norm{h}_2 ,
\]
which proves \eqref{eq:circle}.
\end{proof}

Returning to $S^{d-1}$, write $B=\B_{c_d}$ and $L=L_{c_d}$.
By \eqref{eq:harmonics} the integral operator associated with $B$
is $\alpha P_1-\beta P_3$, where
\begin{equation}\label{eq:eigen}
 \begin{array}{c|ccc}
 d&\alpha&\beta&L/\mu^2\\ \hline
 3&2/15&2/35&3/8\\
 4&19/216&35/864&44/135
 \end{array}
\end{equation}
Applying Lemma~\ref{lem:circle} to $f_o$ and $g_o$ and using the
parallelogram identity gives
\[
 \sum_{j\in\{1,3\}}(\norm{P_js}_2^2+\norm{P_jw}_2^2)
       \le\frac{80}{9\pi^2}.
\]
In the expression for $B(f,g)$ in \eqref{eq:sw}, the term
$\beta\norm{P_3w}_2^2$ can therefore be bounded in terms of the
other three squared norms. By \eqref{eq:harmonics} and the choice of
axis, $P_1s(\omega)=d\,\omega\cdot M_1(s)=dMz$, so
$\norm{P_1s}_2^2=dM^2$. Substituting these estimates into
\eqref{eq:sw} gives
\begin{equation}\label{eq:specbase}
 \begin{split}
 B(f,g)\le{}&\frac{80\beta}{9\pi^2}
       +d(\alpha-\beta)M^2\\
       &-2\beta\norm{P_3s}_2^2-(\alpha+\beta)\norm{P_1w}_2^2 .
 \end{split}
\end{equation}

\subsection{The spectral estimate in dimension four}
We first treat the endpoint $\eta=1$ of Theorem~\ref{thm:comparison}.
Retaining the dependence on the first moment will allow us to
extend the estimate to the full interval in Section~\ref{sec:four}.
Put
\begin{equation}\label{eq:xy}
 x=q/\mu,\qquad y=r/\mu,\qquad 0\le y\le x\le1,\qquad
 G=\frac{\Delta-\tau\Delta_0}{\mu^2}.
\end{equation}
In dimension four the right-hand side of \eqref{eq:circle} is
$5\mu^2$. To retain information about $y$, we project $s$ onto
$z^3-z/2$, the restriction of the harmonic polynomial
$z^3-z|\omega|^2/2$ in four variables. The moments of $z$ of orders
two, four and six are $1/4,1/8,5/64$, so $\norm{z^3-z/2}_2^2=1/64$.
Orthogonal projection onto the span of $z^3-z/2$ and the identity
$\ip{s}{z^3-z/2}=R-M/2$ give
\[
  \norm{P_3s}_2^2\ge64(R-M/2)^2
                  =64\mu^2(x/2-1/10-y)^2 .
\]
By \eqref{eq:mass} we also have
$\Delta_0=\mu^2(2x-x^2)+\norm{P_1w}_2^2/4$.
Consequently the lower bound for $\Delta-\tau\Delta_0$ obtained
from \eqref{eq:specbase} contains the nonnegative term
$(\alpha+\beta-\tau/4)\norm{P_1w}_2^2$. Omitting that nonnegative term and substituting
\eqref{eq:eigen} gives
\begin{equation}\label{eq:spectral}
 \begin{aligned}
 G&\ge H_\tau(x)+\frac{140}{27}\left(\frac x2-\frac1{10}-y\right)^2,\\
 H_\tau(x)&=\frac{44}{135}-\frac{175}{864}
       -\frac{41}{216}(1-x)^2-\tau(2x-x^2).
 \end{aligned}
\end{equation}
Section~\ref{sec:four} applies \eqref{eq:spectral} whenever
$x\ge23/100$ or $y\ge1/25$. At $x=y=0$, however, \eqref{eq:mass} forces the responses
to be aligned hemispheres up to null sets, so $G=0$, whereas the right-hand side
of \eqref{eq:spectral} is $-7/480$. We next derive a bound that is
exact at the origin.

\section{Moments of the average and the difference}\label{sec:moments}

In both dimensions, \eqref{eq:sw} gives
$\Delta=L-B(s,s)+B(w,w)$. We estimate the loss $L-B(s,s)$ for
the average $s$ and the possible gain $-B(w,w)$ due to the
half-difference $w$. To compare these terms
near $q=r=0$, we need the two nonzero eigenvalues of the threshold
kernel on the equator. By \eqref{eq:harmonics} with $m=d-1$, they
are $\lambda$ in degree one and $-\lambda$ in degree three, where
\[
       \lambda=\frac{2}{m(m+6)}
             =\frac1m\left(1-\frac{3c_d}{m+2}\right)
             =\frac{6c_d}{m(m+2)(m+4)} .
\]
The degree-one eigenvalue gives the term $4\gamma\lambda q$ in
the lower bound for $L-B(s,s)$. The absolute value of the degree-three
eigenvalue gives the same coefficient of $q$ in the upper bound for
$-B(w,w)$ obtained from Lemma~\ref{lem:meridians}.

\subsection{The average response}
The estimate for $-B(w,w)$ will involve the largest eigenvalue of
the matrix
\[
  T=\E[z\rho^2\xi\xi^{\mathsf T}U],\qquad
  T_0=T-\frac{q-r}{m}I_m,\qquad t=\norm{T_0}_{\mathrm F}.
\]
The matrix $T$ is positive semidefinite and has trace $q-r$.
The trace alone gives $\lambda_{\max}(T)\le q-r$, with equality
when $T$ has rank one. We retain the trace-free part $T_0$ because
$\|T_0\|_{\mathrm F}^2$ also occurs in the lower bound for $L-B(s,s)$.
For every unit vector $e\in\R^m$, $e^{\mathsf T}T_0 e$ is the
Frobenius inner product of $T_0$ with $ee^{\mathsf T}-I_m/m$.
Since the latter matrix has Frobenius norm $\sqrt{1-1/m}$,
\begin{equation}\label{eq:anisotropy}
 \lambda_{\max}(T)\le\frac{q-r}{m}+\sqrt{1-1/m}\,t .
\end{equation}

The entry of $M_3(s)$ with three vertical indices is $R$. Each
of the three blocks with exactly one vertical index equals
\[
  \E[z\rho^2\xi\xi^{\mathsf T}s]
       =\frac{\E[z\rho^2]}{m}I_m-T=\frac{M-R}{m}I_m-T_0 ,
\]
by isotropy of $\nu$ and the identity $s=1-U$ in the north.
The scalar and trace-free parts are orthogonal in the Frobenius
inner product. Keeping just these entries in \eqref{eq:tensor}
therefore gives
\[
   B(s,s)\le M^2-c_d\left(R^2+\frac3m(M-R)^2+3t^2\right).
\]
Substituting \eqref{eq:qr} and using
$2\mu(1-3c_d/(m+2))=4\gamma\lambda$, we obtain
\begin{equation}\label{eq:average}
 \begin{aligned}
 L-B(s,s)\ge{}&
 4\gamma\lambda q+\frac{2c_d\mu}{m+2}r
       +\left(\frac{3c_d}{m}-1\right)q^2\\
 &-\frac{6c_d}{m}qr+c_d\left(1+\frac3m\right)r^2+3c_dt^2 .
 \end{aligned}
\end{equation}
The term $3c_dt^2$ will absorb the term linear in $t$ arising
from \eqref{eq:anisotropy}. Equality holds in \eqref{eq:average}
whenever $s$ is unchanged by $\xi\mapsto-\xi$ at fixed height,
since every omitted entry then contains an odd number of horizontal
factors and vanishes by symmetry.

\subsection{The difference of the responses}
We separate the entries of $M_3(w)$ according to the number of
vertical indices. The entries with two or three vertical indices
and the components of $M_1(w)$ can be expressed in terms of the
vectors $a,b\in\R^m$ and the scalar moments $w_{12},w_{30}$ defined by
\[
 a=\E[\rho\xi w],\quad b=\E[z^2\rho\xi w],\qquad
 w_{12}=\E[z\rho^2w],\quad w_{30}=\E[z^3w].
\]
The subscripts in $w_{ij}$ record the weight $z^i\rho^j$.
Since $\rho^2+z^2=1$ and $|w|\le U$, we have
\begin{equation}\label{eq:linear}
  M_1(w)=(a,w_{12}+w_{30}),\qquad
  |w_{30}|\le r,\qquad |b|^2\le r\lambda_{\max}(T).
\end{equation}
For the last inequality, Cauchy--Schwarz gives, for every unit
vector $e\in\R^m$,
\[
 |e\cdot b|^2\le\E[z^3U]\E[z\rho^2(e\cdot\xi)^2U]
                  =r e^{\mathsf T}Te .
\]

For the remaining entries we integrate in height first, keeping
the dependence on the horizontal direction. For almost every $\xi$
on the equator set
\[
 F(\xi)=\int_0^1\rho^3w\dd\kappa,\qquad
 V(\xi)=\int_0^1 z\rho^2w\dd\kappa,\qquad
 Z(\xi)=\int_0^1 z\rho^2|w|\dd\kappa ,
\]
where $w=w(\rho\xi,z)$. Denote by $O$ the odd part of $F$ under
$\xi\mapsto-\xi$, and by $E,J$ the even parts of $V,Z$, respectively.
Thus $J(\xi)$ is the average of $Z(\xi)$ and $Z(-\xi)$ on a pair
of opposite half-meridians. Lemma~\ref{lem:meridians} will bound
$O(\xi)^2+(m+4)E(\xi)^2$ in terms of $J(\xi)$. Integrating $J$ over the equator gives
$\int J\dd\nu=\E[z\rho^2|w|]\le q-r$.

Let $\Pi_j$ be the harmonic projection of degree $j$ on the equator.
Expanding $(zz'+\rho\rho'\xi\cdot\xi')^3$ and using
\eqref{eq:harmonics} in $m$ variables gives the exact identity
\begin{equation}\label{eq:exactw}
 \begin{aligned}
 -B(w,w)={}&-|a|^2-(w_{12}+w_{30})^2+c_d w_{30}^2+3c_d|b|^2\\
 &+\frac{3c_d}{m+2}|a-b|^2+\lambda\norm{\Pi_3O}_2^2
   +\frac{3c_d}{m}w_{12}^2+(m+4)\lambda\norm{\Pi_2E}_2^2 .
 \end{aligned}
\end{equation}
Indeed, the purely horizontal cube acts on $O$, with
$\norm{\Pi_1O}_2^2=m|a-b|^2$ because
$\int \xi O\dd\nu=\E[\rho^3\xi w]=a-b$. The term containing one
factor $zz'$ acts on $E$, whose mean is $w_{12}$. The terms with two
and three factors $zz'$ contribute $3c_d|b|^2$ and $c_d w_{30}^2$,
respectively.

To estimate \eqref{eq:exactw} in terms of $O$ and $E$, we must
avoid counting the first harmonic of $O$ and the mean of $E$
twice. Orthogonality gives
\[
 \norm{\Pi_3O}_2^2\le\norm{O}_2^2-m|a-b|^2,\qquad
 \norm{\Pi_2E}_2^2\le\norm{E}_2^2-w_{12}^2 .
\]
After substitution and expansion of $-(w_{12}+w_{30})^2$, the coefficients
of $|a-b|^2$ and $w_{12}^2$ are $(m+2)/(m+6)$ and $-2/(m+6)$,
respectively. Completing the squares in $a$ and $w_{12}$ gives
\begin{equation}\label{eq:difference}
 \begin{aligned}
 -B(w,w)\le{}&\lambda\int\big(O^2+(m+4)E^2\big)\dd\nu\\
 &-\frac4{m+6}\left|a+\frac{m+2}{4}b\right|^2
       +\left(3c_d+\frac{m+2}{4}\right)|b|^2\\
 &-\frac2{m+6}\left(w_{12}+\frac{m+6}{2}w_{30}\right)^2
       +\left(c_d-1+\frac{m+6}{2}\right)w_{30}^2 .
 \end{aligned}
\end{equation}
In dimension four we keep both negative squares to offset the
contribution of $|a|^2+(w_{12}+w_{30})^2$ when we subtract $\tau\Delta_0$
from $\Delta$. In both dimensions, Lemma~\ref{lem:meridians}
bounds the integral in the first line of \eqref{eq:difference} by
$4\gamma\lambda(q-r)$. Subtracting this bound from the linear term
$4\gamma\lambda q$ in \eqref{eq:average} leaves $4\gamma\lambda r$.
Thus even when the gain cancels the entire term linear in $q$,
we retain a positive coefficient of $r$ in the deficit.

\section{An inequality on two opposite half-meridians}\label{sec:meridians}

\begin{lemma}\label{lem:meridians}
For $m=2,3$ the functions $O,E,J$ defined in
Section~\ref{sec:moments} satisfy
\begin{equation}\label{eq:meridians}
         O^2+(m+4)E^2+\frac m2 J^2\le4\gamma J
          \qquad\text{for }\nu\text{-almost every }\xi\in S^{m-1}.
\end{equation}
\end{lemma}

Integrating \eqref{eq:meridians} and using $\int J\dd\nu\le q-r$ gives
\[
 \lambda\int\big(O^2+(m+4)E^2\big)\dd\nu
 \le 4\gamma\lambda(q-r)-\tfrac m2\lambda\int J^2\dd\nu .
\]
Thus the term $4\gamma\lambda q$ in the lower bound for $L-B(s,s)$
in \eqref{eq:average} dominates the equatorial integral in the upper
bound for $-B(w,w)$ in \eqref{eq:difference}. Section~\ref{sec:four}
also uses the term involving $J^2$.

\begin{proof}
For almost every equatorial direction $\xi$, the restrictions of
$w$ to the two half-meridians from $\xi$ and $-\xi$ to the north
pole give the following measurable profiles, with $\rho=\sqrt{1-z^2}$,
\[
 w_+(z)=w(\rho\xi,z),\qquad w_-(z)=w(-\rho\xi,z),\qquad 0\le z\le1 .
\]
We prove the inequality for any two measurable profiles with values
in $[-1,1]$. For a profile $\varphi$ on $[0,1]$, define
\[
 \mathcal X(\varphi)=\int_0^1 z\rho^m\varphi(z)\dd z,\qquad
 \mathcal Y(\varphi)=\int_0^1 \rho^{m+1}\varphi(z)\dd z .
\]
On $0<z<1$ the ratio $\rho/z$ of the weight in $\mathcal Y$ to
the weight in $\mathcal X$ decreases with height. In the maximization of the linear functional below,
this monotonicity makes each threshold set for $\rho/z$ an interval starting
at the equator.

Write $X_{\max}=\mathcal X(1)=1/(m+2)$ and $k=m+4$.
Since $\dd\kappa=2\gamma\rho^{m-2}\dd z$, dividing $O,E,J$ by
$2\gamma$ gives the respective moments
\[
 O_0=\tfrac12\mathcal Y(w_+-w_-),\quad
 E_0=\tfrac12\mathcal X(w_++w_-),\quad
 J_0=\tfrac12\mathcal X(|w_+|+|w_-|).
\]
We must show that $\Phi(O_0,E_0,J_0)\le0$, where
\[
              \Phi(o,e,\ell)=o^2+ke^2+\frac m2\ell^2-2\ell .
\]

\smallskip\noindent\textit{Reduction to two intervals.}
Changing both signs if necessary makes $E_0\ge0$. Interchanging
the profiles then allows us to assume $O_0\ge0$ as well.
At the given triple $\mathcal M=(O_0,E_0,J_0)$ we maximize
the linear functional $\nabla\Phi(\mathcal M)\cdot\mathcal M'$
over all triples $\mathcal M'$ arising from pairs of profiles.
Any maximizing triple $\mathcal M_*$ satisfies
\[
 \Phi(\mathcal M_*)-\Phi(\mathcal M)
   \ge\nabla\Phi(\mathcal M)\cdot(\mathcal M_*-\mathcal M)\ge0
\]
by convexity of $\Phi$ and maximality of the linear functional.
A nonpositive upper bound for $\Phi(\mathcal M_*)$ will therefore imply
$\Phi(\mathcal M)\le0$ for the original profiles.

To construct such a maximizer, put $\Lambda=1-mJ_0/2$, which is
positive since $J_0\le X_{\max}$, and let $\psi(z)=O_0\rho/z$ for
$0<z<1$. Substituting the moments of a new pair $w'_+,w'_-$ into
the linear functional and dividing the integrand by $z\rho^m$
leaves
\[
 (kE_0+\psi)w'_++(kE_0-\psi)w'_--\Lambda(|w'_+|+|w'_-|).
\]
For each profile and at each height, the expression is affine on
$[-1,0]$ and $[0,1]$ separately. For a coefficient $b'=kE_0\pm\psi$
we therefore choose $\sgn(b')$ if $|b'|>\Lambda$ and zero otherwise.
These measurable choices maximize the integral.

Since $\psi$ is nonincreasing, its upper level sets are initial
intervals, possibly empty. In each case below we use the indicators
$I_1,I_2$ of two such intervals, ignoring endpoints, and write
\[
 X_i=\mathcal X(I_i),\quad Y_i=\mathcal Y(I_i),\qquad
 \ell=\frac{X_1+X_2}{2},\quad e=\frac{|X_1-X_2|}{2},\quad
 o=\frac{Y_1+Y_2}{2}.
\]
If $kE_0\le\Lambda$, our rule gives
\[
 (w'_+,w'_-)=(I_1,-I_2),\qquad
 I_1=\ind_{\{\psi>\Lambda-kE_0\}},\quad
 I_2=\ind_{\{\psi>\Lambda+kE_0\}} .
\]
Since $I_1\ge I_2$, the resulting triple is $\mathcal M_*=(o,e,\ell)$.

If $kE_0>\Lambda$, the first profile is identically one. Since
$kE_0-\psi$ is nondecreasing, the second takes the successive
values $-1,0,1$, with possibly empty intervals. Thus
\[
 (w'_+,w'_-)=(1,1-I_1-I_2),\qquad
 I_1=\ind_{\{\psi>kE_0+\Lambda\}},\quad
 I_2=\ind_{\{\psi\ge kE_0-\Lambda\}} .
\]
Here $I_1\le I_2$, so $|w'_-|=1+I_1-I_2$. Substitution gives
$\mathcal M_*=(o,X_{\max}-\ell,X_{\max}-e)$ and
\[
 \Phi(\mathcal M_*)-\Phi(o,e,\ell)
  =-(X_{\max}-X_2)
    \left(\frac{mX_{\max}}2+\left(\frac m2+4\right)X_1\right)\le0 .
\]
Consequently a proof of $\Phi(o,e,\ell)\le0$ for arbitrary initial
intervals covers both types of maximizing profile.

\smallskip\noindent\textit{A single interval.}
For an interval ending at height $z$, let
$X=\mathcal X(\ind_{[0,z]})$ and $Y=\mathcal Y(\ind_{[0,z]})$.
We claim that
\begin{equation}\label{eq:interval}
                         Y^2\le 2X-a_*X^2,\qquad a_*=k/3 .
\end{equation}
The coefficient $a_*$ makes the two sides agree through order four
at the equator. Indeed, expanding the integrands at zero gives
$2X-Y^2=(m+4)z^4/12+\mathcal O(z^6)$ and
$X^2=z^4/4+\mathcal O(z^6)$.

With $\rho=\sqrt{1-z^2}$ we have $X=(1-\rho^{m+2})/(m+2)$, so for
$0<z<1$,
\[
 \frac{\mathrm d}{\mathrm dz}(2X-a_*X^2-Y^2)
  =2\rho^{m+1}\left(\frac{z(1-a_*X)}{\rho}-Y\right).
\]
The expression in parentheses vanishes at $z=0$. Differentiation
of that expression with respect to $z$ and multiplication by $\rho^3$ give
\[
 \Psi(\rho)=1-\frac{a_*}{m+2}
        -\frac{a_*(m+1)}{m+2}\rho^{m+2}+(a_*-1)\rho^{m+4}.
\]
Since $\Psi(1)=0$ and
$\Psi'(\rho)=-a_*(m+1)\rho^{m+1}(1-\rho^2)\le0$ on $[0,1]$,
we have $\Psi(\rho)\ge0$. Thus $2X-a_*X^2-Y^2$ is
nondecreasing from zero, which proves \eqref{eq:interval} up to
$z=1$ by continuity.

\smallskip\noindent\textit{Combining the intervals.}
If $\ell=0$, both intervals have length zero and $o=e=0$.
Otherwise put $\zeta=e/\ell\in[0,1]$ and $\chi=1/\ell$.
Relabel the two intervals so that $X_1\ge X_2$. Then
$X_1=(1+\zeta)/\chi$ and $X_2=(1-\zeta)/\chi$.
Since $X_1\le X_{\max}$, we have $\chi\ge(m+2)(1+\zeta)$.
Applying \eqref{eq:interval} to each interval gives
\[
 2\chi o\le\sqrt{g_+}+\sqrt{g_-},\qquad
 g_\pm=(1\pm\zeta)\big(2\chi-a_*(1\pm\zeta)\big).
\]
Put $v_*=\sqrt{1-\zeta^2}$. The second factors in $g_\pm$ are
positive and have arithmetic mean $2\chi-a_*$. Hence
$\sqrt{g_+g_-}\le v_*(2\chi-a_*)$ by the arithmetic--geometric
mean inequality. Squaring the estimate for $2\chi o$ and using
$g_++g_-=4\chi-2a_*(1+\zeta^2)$ and $k=3a_*$ gives
\[
 -2\chi^2\Phi(o,e,\ell)
    \ge 2\chi(1-v_*)+a_*(1+v_*)-m-5a_*\zeta^2 .
\]
Since $1-v_*\ge0$, the right-hand side is smallest at
$\chi=(m+2)(1+\zeta)$ for fixed $\zeta$. At this value we remove
the square root by putting $u_*=\zeta/(1+v_*)$, so that
$\zeta=2u_* /(1+u_*^2)$ and $v_*=(1-u_*^2)/(1+u_*^2)$.
Multiplication by $(1+u_*^2)^2$ transforms the lower bound into
\[
 \frac{8-m}{3}-4(m+4)u_*^2+8(m+2)u_*^3+(3m+8)u_*^4 .
\]
To cover the negative quadratic term, split the constant term into
$3/2$ and a remainder of at least $1/6$. Two applications of the
arithmetic--geometric mean inequality give
\begin{align*}
 \tfrac16+14u_*^4&\ge3u_*^2,\\
 \tfrac32+4(m+2)u_*^3+4(m+2)u_*^3
      &\ge3\sqrt[3]{24(m+2)^2}\,u_*^2\ge(4m+13)u_*^2.
\end{align*}
The last step uses $648(m+2)^2\ge(4m+13)^3$ for $m=2,3$.
Since $3m+8\ge14$, the two bounds together supply
$4(m+4)u_*^2$. The polynomial is therefore nonnegative, which
proves $\Phi(o,e,\ell)\le0$ and hence \eqref{eq:meridians}.
\end{proof}

\section{The bound above three halves}\label{sec:four}

Throughout this section $d=4$, $\tau=1/38$ and $\delta=249/250\,000$
as in \eqref{eq:params}. For each pair of responses, write
$x=q/\mu$, $y=r/\mu$ and $G=(\Delta-\tau\Delta_0)/\mu^2$ as in
\eqref{eq:xy}. We first prove $G\ge-\delta$.
Near $(x,y)=(0,0)$ the right-hand side of \eqref{eq:spectral} can fall
below $-\delta$. In this region we use the moment estimates of Sections~\ref{sec:moments}
and~\ref{sec:meridians}. Let $U=1-s$ on the northern hemisphere. When $|w|=U$ almost
everywhere there, the bound $|w|\le1$ forces $y\ge x^2/3$. For general
responses, a weighted integral of $U-|w|$ bounds the shortfall
$x^2/3-y$ and contributes a positive multiple of that same integral
to the lower bound for $G$.

\begin{lemma}\label{lem:spatial}
Let $j=\E[z\rho^2(U-|w|)]/\mu$, with expectation under the uniform
probability measure on the northern hemisphere. Then
\begin{equation}\label{eq:cap}
               j\ge0,\qquad x^2\le3y+2xj ,
\end{equation}
and
\begin{equation}\label{eq:spatial}
 \begin{aligned}
 G&\ge P_\tau(x,y)+\frac{4-2x}{9}\,j,\\
 P_\tau(x,y)&=\left(\frac{11}{27}+\tau\right)x^2-2\tau x
     +\left(\frac{26}{27}-\frac{91}{20}x\right)y-\frac{19}{10}y^2.
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Put $x_w=\E[z|w|]/\mu$ and $y_w=\E[z^3|w|]/\mu$.
Since $|w|\le U$, we have $x_w\le x$, $y_w\le y$ and
$j=x-y-x_w+y_w\ge0$. To relate $x_w$ and $y_w$, take the image of
$z|w|\dd\kappa\dd\nu/\mu$ under $(\xi,z)\mapsto \upsilon=z^2$.
This measure on $[0,1]$ has mass $x_w$ and first moment $y_w$.
Since $\dd \upsilon=2z\dd z$, its density is given for almost every $\upsilon$ by
\[
  \frac{\gamma}{\mu}\sqrt{1-\upsilon}
     \int |w(\sqrt{1-\upsilon}\,\xi,\sqrt \upsilon)|\dd\nu(\xi)
       \le\frac{\gamma}{\mu}=\frac32 .
\]
The density estimate preceding
\eqref{eq:mass} gives $y_w\ge x_w^2/3$ (the extremal interval has
length $2x_w/3\le1$). Thus
\[
 x^2\le x_w^2+2x(x-x_w)
       \le3y_w+2x(j+y-y_w)\le3y+2xj ,
\]
where the last step uses $2x\le3$. This proves \eqref{eq:cap}.

Now $\lambda=2/27$ and $\int J\dd\nu=\mu(x-y-j)$.
Lemma~\ref{lem:meridians} and Cauchy--Schwarz give
\[
 \lambda\int (O^2+7E^2)\dd\nu
    \le\frac{4\mu}{9}\int J\dd\nu
      -\frac19\left(\int J\dd\nu\right)^2 .
\]
Replacing $\int J\dd\nu$ by $q-r$ in the first term and dropping
the negative square gives the upper bound $4\mu(q-r)/9$.
Subtracting the full right-hand side from $4\mu(q-r)/9$ and dividing
by $\mu^2$ gives
\begin{equation}\label{eq:remainder}
    \frac49 j+\frac19(x-y-j)^2
    \ge\frac19(x-y)^2+\frac{4-2x}{9}j ,
\end{equation}
since the difference between the two sides is $(2yj+j^2)/9\ge0$.

We now account for the subtraction of $\tau\Delta_0$. By
\eqref{eq:mass} and \eqref{eq:linear}, the $w$-dependent term to be
subtracted is $\tau(|a|^2+(w_{12}+w_{30})^2)$. Since
$\Delta=L-B(s,s)+B(w,w)$, the two negative squares in the upper
bound \eqref{eq:difference} for $-B(w,w)$ enter the lower bound
for $\Delta$ with positive signs. We complete each square after
subtracting the corresponding term of $\tau\Delta_0$.
For $\chi_0>\tau$ and vectors $\mathbf{p},\mathbf{p}'$ in the same Euclidean
space, including the scalar case,
\[
 \chi_0|\mathbf{p}+\mathbf{p}'|^2-\tau |\mathbf{p}|^2
  =(\chi_0-\tau)\left|\mathbf{p}+\frac{\chi_0}{\chi_0-\tau}\mathbf{p}'\right|^2
           -\frac{\chi_0\tau}{\chi_0-\tau}|\mathbf{p}'|^2 .
\]
Use $(\chi_0,\mathbf{p},\mathbf{p}')=(4/9,a,5b/4)$ for the horizontal component
and $(2/9,w_{12}+w_{30},7w_{30}/2)$ for the vertical one. Before estimating
$|b|^2$ and $w_{30}^2$, we bound the coefficients of the resulting
losses by $C$ and $D$, respectively, using
\[
 \frac{185}{36}+\frac{25}{16}\frac{(4/9)\tau}{4/9-\tau}
      \le C:=\frac{26}{5},\qquad
 \frac{259}{54}+\frac{49}{4}\frac{(2/9)\tau}{2/9-\tau}
      \le D:=\frac{31}{6}.
\]
By \eqref{eq:anisotropy} and \eqref{eq:linear},
$|b|^2\le r((q-r)/3+\sqrt{2/3}\,t)$ and $|w_{30}|\le r$.
The term $3c_dt^2$ in \eqref{eq:average} controls the contribution
linear in $t$, since
\[
           \frac{35}9t^2-C\sqrt{2/3}\,rt
                         \ge-\frac{3C^2}{70}r^2 .
\]
Combining \eqref{eq:average}, \eqref{eq:difference} and
\eqref{eq:remainder}, and dividing by $\mu^2$, we obtain
\begin{align*}
 G\ge{}&\frac8{27}x^2+\frac{26}{27}y-\frac{70}{27}xy
          +\frac{70}{27}y^2-\tau(2x-x^2)\\
       &-\frac C3 y(x-y)-\left(D+\frac{3C^2}{70}\right)y^2
           +\frac19(x-y)^2+\frac{4-2x}{9}j .
\end{align*}
Since $3C^2/70<7/6$, the two bounds needed for \eqref{eq:spatial} are
\[
 \frac{70}{27}+\frac C3+\frac29=\frac{614}{135}<\frac{91}{20},
 \quad
 D+\frac76-\frac C3-\frac{70}{27}-\frac19
       =\frac{256}{135}<\frac{19}{10}.\qedhere
\]
\end{proof}

\subsection{Combining the two bounds}
Fix the cutoffs
\[
           X_0=23/100,\qquad Y_0=1/25.
\]
We divide the triangle $0\le y\le x\le1$ as in
Figure~\ref{fig:regions}. The cutoffs allow us to prove $G>0$ by
\eqref{eq:spectral} if $x\ge X_0$ or $y\ge Y_0$. In the remaining
region we use \eqref{eq:spatial}. For fixed $x$, the polynomial
$P_\tau(x,y)$ is concave in $y$, but using $y=0$ as its lower
endpoint would lose the positive contribution of order $x^2$
from $26y/27$. Inequality~\eqref{eq:cap} will let us use $x^2/3$
as the lower endpoint instead.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,line cap=round,line join=round,
                     ax/.style={->,black!85,thin},guide/.style={thin,densely dashed,black!65}]
\begin{scope}[x=5.2cm,y=3.85cm]
 \fill[ink!10] (.23,0)--(1,0)--(1,1)--(.23,.23)--cycle;
 \fill[pine!38] (.04,.04)--(.23,.04)--(.23,.23)--cycle;
 \fill[ochre!24] (0,0)--(.23,0)--(.23,.04)--(.04,.04)--cycle;
 \draw[ink,semithick] (0,0)--(1,1)--(1,0);
 \draw[guide] (.23,0)--(.23,.23);
 \draw[guide] (0,.04)--(.23,.04);
 \draw[ochre,thick] (.04,.04)--(.23,.04)--(.23,0);
 \draw[ax] (-.015,0)--(1.09,0) node[right] {$x$};
 \draw[ax] (0,-.015)--(0,1.10) node[above] {$y$};
 \node[below=3pt] at (0,0) {$0$};
 \draw (0,.04)--++(-.016,0) node[left] {$Y_0$};
 \draw (.23,0)--++(0,-.022) node[below] {$X_0$};
 \draw (1,0)--++(0,-.022) node[below] {$1$};
 \draw (0,1)--++(-.016,0) node[left] {$1$};
 \node[text=ink] at (.71,.29) {I};
 \node[above left,text=ink] at (.60,.60) {$y=x$};
 \draw[pine,thin] (.19,.11)--(.105,.47) node[above] {II};
 \fill[pine] (.19,.11) circle[radius=1pt];
 \node[text=ochre] (third) at (.43,.15) {III};
 \draw[ochre,thin] (third.south west)--(.16,.019);
 \fill[ochre] (.16,.019) circle[radius=1pt];
\end{scope}
\begin{scope}[shift={(7.75cm,0)},x=5.55cm,y=3.85cm]
 \fill[ochre!10] (0,0)--(1,0)--(1,1)--({4/23},1)--cycle;
 \fill[ochre!24] (0,0) parabola (1,{529/1200})--(1,0)--cycle;
 \draw[ink,semithick] (0,0)--({4/23},1);
 \draw[ochre,semithick] ({4/23},1)--(1,1)--(1,0);
 \draw[guide] (0,1)--({4/23},1);
 \draw[ochre,thick] (0,0) parabola (1,{529/1200});
 \draw[ax] (-.015,0)--(1.07,0) node[right] {$x$};
 \draw[ax] (0,-.015)--(0,1.10) node[above] {$y$};
 \node[below left] at (0,0) {$0$};
 \draw (1,0)--++(0,-.022) node[below] {$X_0$};
 \draw (0,1)--++(-.016,0) node[left] {$Y_0$};
 \node[align=center,text=ochre] at (.554,.695) {III\\[-1pt]$x^2/3\le y\le Y_0$};
 \node[text=ochre,scale=.9] at (.806,.119) {$y<x^2/3$};
 \draw[ochre,thin] (.58,{529*.58*.58/1200})--(.43,.335)
       node[above,scale=.9] {$y=x^2/3$};
\end{scope}
\end{tikzpicture}
\caption{The triangle $0\le y\le x\le1$ (left) and an
enlargement of region III (right). The spectral estimate handles
regions I and II. Below the parabola in region III, the term
in $j$ in \eqref{eq:spatial} compensates for replacing $y$ by $x^2/3$.}
\label{fig:regions}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:comparison}]
First take $\eta=1$, so that \eqref{eq:target} is equivalent to
$G\ge-\delta$.

\smallskip\noindent\textit{Region I, $x\ge X_0$.}
The function $H_\tau$ in \eqref{eq:spectral} is increasing on $[0,1]$
since $41/216>\tau$. The spectral bound then gives
\[
            G\ge H_\tau(X_0)=\frac{5141}{41\,040\,000}>0 .
\]

\noindent\textit{Region II, $x\le X_0$ and $y\ge Y_0$.}
Here $x/2-1/10\le Y_0\le y$, so replacing $y$ by $Y_0$ can
only decrease the square in \eqref{eq:spectral}. We obtain
\[
 G\ge\frac{4649}{4104}x^2-\frac{4093}{10260}x+\frac{1267}{36000}
   \ge\frac{693\,151}{9\,539\,748\,000}>0 ,
\]
where the last number is the minimum over all real $x$ of the displayed quadratic.

\noindent\textit{Region III, $x\le X_0$ and $y\le Y_0$.}
Let $y_*=x^2/3\le Y_0$. If $y<y_*$, then by \eqref{eq:cap}
\[
 y_*-y\le \frac{2x}{3}j\le\frac{4-2x}{9}j
\]
since $x\le1/2$. As $\partial_y P_\tau\le26/27<1$ on the
nonnegative quadrant, we have
\[
 P_\tau(x,y_*)-P_\tau(x,y)\le y_*-y\le\frac{4-2x}{9}j .
\]
For $y<y_*$, inequality \eqref{eq:spatial} therefore gives
$G\ge P_\tau(x,y_*)$. If $y\in[y_*,Y_0]$, concavity in $y$ gives
$G\ge\min\{P_\tau(x,y_*),P_\tau(x,Y_0)\}$. We may use the entire
interval $[y_*,Y_0]$ for the polynomial even when $x<Y_0$, since
enlarging the interval can only lower its minimum.

At the upper endpoint $y=Y_0$, the function $x\mapsto P_\tau(x,Y_0)$
is convex. Its derivative at $X_0$ equals $-2252/64125$, so the
derivative is negative throughout $[0,X_0]$. Consequently
\begin{equation}\label{eq:upper}
      P_\tau(x,Y_0)\ge P_\tau(X_0,Y_0)
                     =\frac{45\,731}{10\,260\,000}>0 .
\end{equation}

The lower endpoint $y=y_*$ gives the quartic polynomial
\[
 P_*(x)=P_\tau(x,x^2/3)=a_2 x^2-\frac{x}{19}
                         -\frac{91}{60}x^3-\frac{19}{90}x^4,
 \qquad a_2=\frac{59}{81}+\tau.
\]
On $[0,X_0]$ we compare $P_*$ with the tangent line at $a_0=1/25$.
The difference factors as
\[
 P_*(x)-P_*(a_0)-P_*'(a_0)(x-a_0)=(x-a_0)^2
 \left[a_2-\frac{91}{60}(x+2a_0)
       -\frac{19}{90}(x^2+2a_0x+3a_0^2)\right].
\]
The expression in brackets decreases on $[0,X_0]$ to
$41\,318\,861/153\,900\,000>1/4$. Direct substitution gives
\[
 P_*(a_0)+\delta=\frac{32\,083}{48\,093\,750\,000}>\frac1{2\,000\,000},
 \qquad
 0<P_*'(a_0)=\frac{197\,783}{480\,937\,500}<\frac1{2000}.
\]
Completing the square in $x-a_0$ now yields
\[
 P_*(x)+\delta\ge P_*(a_0)+\delta-P_*'(a_0)^2>\frac1{4\,000\,000}.
\]
Thus $G\ge0$ in regions I and II and
$G\ge\min\{0,P_*(x)\}\ge-\delta$ in region III.

\smallskip\noindent\textit{From the endpoint to the whole interval.}
To obtain the factor $\eta^2$ in \eqref{eq:target}, we use the
bound $G\ge P_*(x)$ just proved for every pair of responses with
$G<0$. For $0<\eta\le1$, put
\[
 G_\eta=\frac{\Delta-\eta\tau\Delta_0}{\mu^2},\qquad
 b_*(x)=\frac{59}{81}-\frac{91}{60}x-\frac{19}{90}x^2 .
\]
Since $\Delta_0/\mu^2\ge 2x-x^2$ by \eqref{eq:mass}, we have
\[
 G_\eta\ge G+(1-\eta)\tau(2x-x^2).
\]
If $G\ge0$, then $G_\eta\ge0\ge-\delta\eta^2$. Otherwise
$x\le X_0$ and $G\ge P_*(x)=x^2 b_*(x)-\tau(2x-x^2)$. Hence
\[
 \frac{G_\eta}{\eta^2}\ge
     \left(\frac{x}{\eta}\right)^2 b_*(x)
                -\tau\frac{x}{\eta}(2-x).
\]
Write $x_*=x/\eta$. Then $0\le x\le\min\{x_*,X_0\}$, and for fixed
$x_*$ the polynomial $x_*^2 b_*(x)-\tau x_*(2-x)$ is concave in
$x$. At the endpoint $x=0$ its value is
$(59/81)x_*^2-2\tau x_*\ge-81\tau^2/59>-\delta$.
If $x_*\le X_0$, the other endpoint gives $P_*(x_*)\ge-\delta$.
If $x_*>X_0$, the value at $X_0$ is positive since
$b_*(X_0)>1/3$ and $x_*/3>X_0/3>2\tau$.
This proves \eqref{eq:target} for $\eta>0$. For each fixed pair
of responses the estimate extends to $\eta=0$ by continuity.

\smallskip\noindent\textit{Comparison with $3/2$.}
By \eqref{eq:scores} and \eqref{eq:excess},
\[
 (1-\eta\tau)V_{c(\eta)}=\frac{19-54\eta\tau}{216},\quad
 (1-\eta\tau)\Cc_{c(\eta)}
         \le\mu^2(44/135-\eta\tau+\delta\eta^2).
\]
The first expression is positive for $0\le\eta\le1$, and
$\Cc_{c(\eta)}\ge L_{c(\eta)}>0$.
This gives \eqref{eq:ratio}. To compare with $3/2$, use
$\pi>314159/100000$. The concave quadratic
\[
 (19-54\eta\tau)(314159/100000)^2
                  -576(44/135-\eta\tau+\delta\eta^2)
\]
exceeds $1/30$ at $\eta=1/4$ and $1/3$ at $\eta=1$.
Concavity gives positivity of the quadratic throughout $[1/4,1]$.
\end{proof}

At $c=c(1)=1330/999$, substituting $\eta=1$ into \eqref{eq:ratio} gives
\[
 \frac{V_{c(1)}}{\Cc_{c(1)}}\ge
 \frac{(19-54\tau)\pi^2}{384(44/135-\tau+\delta)}
     =\bound>1.50301 ,
\]
where the last inequality uses $\pi>3.14159$.

\section{A refined lower bound in dimension four}\label{sec:refined-four}

\begin{theorem}\label{lowerfour:refinement}
For $c=10\,000/7\,479$, the kernel $k_c(u)=u-cu^3$ on $S^3$ gives
\[
  \KG(4)\ \ge\ \frac{V_c}{\Cc_c}
     \ \ge\ \frac{97\,610\,625}{640\,388\,972}\,\pi^2
     \ >\ 1.50436421645 .
\]
\end{theorem}

Set $\tau_*=61/2000$, so that $c=c_4/(1-\tau_*)$, and write
$G_*=(\Delta-\tau_*\Delta_0)/\mu^2$. Set $\delta_*=1051/10^6$.
The polynomials used to bound $G_*+\delta_*$ from below in
Section~\ref{ref:parameters} have Bernstein coefficients at least
$55/10^8$ on each subinterval in the two tables. We therefore use
the smaller deficit bound
\[
 \delta_{\rm f}=\delta_*-\frac{55}{10^8}
                =\frac{21\,009}{20\,000\,000}.
\]
By \eqref{eq:excess}, a bound $G_*\ge-\delta_{\rm f}$ for all
response pairs implies $(1-\tau_*)(\Cc_c-L_c)\le\mu^2\delta_{\rm f}$. We use $x=q/\mu$ and $y=r/\mu$ from
\eqref{eq:xy}. At fixed $x$, the moment $J$ can still vary with the equatorial
direction. The variance of $J/(2\gamma)$ enters both the lower bound
for $y$ in Lemma~\ref{ref:mass} and the estimate for the error of
projecting $O/(2\gamma)$ onto the degree-three harmonics on $S^2$
in Lemma~\ref{ref:projection}.

\subsection{The mass distribution on opposite half-meridians}
Write $o=O/(2\gamma)$, $e=E/(2\gamma)$, $\ell=J/(2\gamma)$, where
$O,E,J$ are the moments in Lemma~\ref{lem:meridians}.
In this section equatorial norms and integrals use the uniform probability measure
$\nu$ on $S^2$. Define
\[
 \theta=\int\ell\,\dd\nu,\qquad v_J=\int(\ell-\theta)^2\dd\nu,\qquad
 j=\E[z(1-z^2)(1-s-|w|)]/\mu .
\]
Here $\E$ is the expectation on the northern hemisphere.
We have $|e|\le\ell\le1/5$, $j\ge0$, and $3\theta=x-y-j$.
In particular $\theta\le x/3$.

\begin{lemma}\label{ref:mass}
With $\varphi(u)=u^2/3+u^3/27$, one has
\[
 y-\varphi(x)+\varphi'(x)j\ \ge\ 3(1-\varphi'(x))v_J.
\]
\end{lemma}
\begin{proof}
Fix opposite equatorial directions $\xi,-\xi$, and let $w_+,w_-$
be the two profiles in the proof of Lemma~\ref{lem:meridians}.
Push the measure $z(|w_+|+|w_-|)\dd\kappa/(2\mu)$ forward under
$u=z^2$. Denote its mass by $m_0$ and its first moment by $m_1$.
Then $m_0-m_1=3\ell$. The inequality $|w_\pm|\le1$ bounds the density
of the image measure by $(3/2)\sqrt{1-u}$. Among densities with this bound and mass $m_0$,
the first moment is smallest when the density equals the bound on
$[0,1-(1-m_0)^{2/3}]$ and vanishes elsewhere. Integration yields
\[
 m_1\ge m_0-\tfrac35+\tfrac35(1-m_0)^{5/3}\ge\varphi(m_0).
\]
The binomial expansion has positive coefficients in each degree at
least two, and the inequality extends to $m_0=1$ by continuity.
The function $F(u)=u-\varphi(u)$ is strictly increasing on $[0,1]$
since $\varphi'(u)\le7/9$. Since $F(0)=0$ and $F(1)=17/27$, the range of $F$ contains $[0,3/5]$.
As $F(m_0)\ge m_0-m_1=3\ell$ and $\varphi$ is increasing,
$m_1\ge\varphi(m_0)\ge\psi(3\ell)$, where $\psi=\varphi\circ F^{-1}$.
Differentiation gives
$\psi''(F(u))=\varphi''(u)/(1-\varphi'(u))^3\ge2/3$.
Applying Jensen's inequality to the convex function $t\mapsto\psi(t)-t^2/3$ and using
$y\ge\int m_1\dd\nu$ gives $y\ge\psi(3\theta)+3v_J$.

Put $y'=y-3v_J$. Then $y'\ge\psi(3\theta)$ and
$y'+3\theta=x-j-3v_J\le1$. On $[\psi(3\theta),y']$ the function
$t\mapsto t-\varphi(3\theta+t)$ is increasing because
$\varphi'\le7/9$ on $[0,1]$. At the left endpoint, $\psi(3\theta)=\varphi(3\theta+\psi(3\theta))$
by the definition of $F$ and $\psi$. Monotonicity then gives
$y'\ge\varphi(3\theta+y')$. Applying the tangent-line inequality
for the convex function $\varphi$ at $x$ yields
$y-3v_J\ge\varphi(x)-\varphi'(x)(j+3v_J)$, as claimed.
\end{proof}

We next sharpen the two-interval estimate in the proof of
Lemma~\ref{lem:meridians}. Put $B_* =7/3$.
\begin{lemma}\label{ref:tangent}
Let $0\le A<B_*$ and $0\le\theta\le T_*$. Suppose that
$\rho_*=77T_*/6\le1$ and
\begin{align*}
 A+(B_*-A)(2\rho_*-\rho_*^2)&\le201/100,\\
 (7+A)/5+2(B_*-A)T_*&\le2,\qquad
 A/5+(B_*-A)T_*<1 .
\end{align*}
Then for almost every $\xi\in S^2$ one has $s_*\ge0$, where
\begin{equation}\label{ref:surplus}
 s_* =2\ell-o^2-7e^2-A\ell^2-(B_*-A)(2\theta\ell-\theta^2).
\end{equation}
\end{lemma}
\begin{proof}
Keep $\theta$ fixed and regard $-s_*$ in \eqref{ref:surplus} as a
convex function of $(o,e,\ell)$. The differential of $-s_*$
has the form used in the two-interval reduction of Lemma~\ref{lem:meridians}, with
threshold $\Lambda=1-A\ell-(B_*-A)\theta>0$. Maximizing the
differential over the two profiles therefore produces the same two
types of interval pairs. For northern intervals $I_1,I_2$ starting at
height zero, let $X_i=\int_{I_i}z(1-z^2)^{3/2}\dd z$,
$Y_i=\int_{I_i}(1-z^2)^2\dd z$, and put
\[
 m=(X_1+X_2)/2,\qquad b=(Y_1+Y_2)/2,\qquad d_0=|X_1-X_2|/2 .
\]
For the first type of pair the triple is $(b,d_0,m)$. For the second,
number the intervals so that $X_1\le X_2$ and set $M_*=1/5$.
The triple is $(b,M_*-m,M_*-d_0)$. Subtracting the value of $-s_*$
at the first triple from its value at the second gives
\[
 (M_*-X_2)\,[7(M_*-X_1)+A(M_*+X_1)-2+2(B_*-A)\theta].
\]
The bracket is nonpositive since $(7+A)/5+2(B_*-A)T_*\le2$ and $A<7$.
Since $X_2\le M_*$, nonnegativity of $s_*$ at $(b,d_0,m)$ implies
nonnegativity for the second triple as well.

For $0<m\le6/77$, set $\chi=1/m$ and $v=\sqrt{1-(d_0/m)^2}$.
Applying \eqref{eq:interval} to both intervals and estimating the
cross term by the arithmetic--geometric mean, as in the proof of
Lemma~\ref{lem:meridians}, gives
\[
 2\chi^2(2m-b^2-7d_0^2-B_*m^2)
 \ge (1-v)[2\chi-B_*-5B_*(1+v)]\ge0 .
\]
At $m=0$ both $b$ and $d_0$ vanish. Since $2\theta m-\theta^2\le m^2$,
these estimates give the assertion for $m\le6/77$.

To handle $6/77\le m\le1/5$, we prove that every pair of initial
intervals satisfies
\begin{equation}\label{ref:intervals}
                  b^2+7d_0^2+(201/100)m^2\le2m.
\end{equation}
We prove \eqref{ref:intervals} by an exact polynomial computation. Parametrize each upper endpoint by
$z=2s/(1+s^2)$, $0\le s\le1$, and write
\begin{align*}
 D(s)&=(1+s^2)^5,\qquad E(s)=3[D(s)-(1-s^2)^5],\\
 N(s)&=30s(1+s^2)^4-80s^3(1+s^2)^2+96s^5 .
\end{align*}
Direct integration gives $X=E/(15D)$ and $Y=N/(15D)$.
Order the two endpoint parameters and write them as $uv,v$ with
$u,v\in[0,1]$. This covers all pairs by symmetry. Write
$D_*=D(uv)D(v)$, $E_\pm=E(uv)D(v)\pm E(v)D(uv)$ and
$N_+=N(uv)D(v)+N(v)D(uv)$. After denominators are cleared,
\eqref{ref:intervals} reduces to nonnegativity of the polynomial
\[
 H(u,v)=
 (6000D_*E_+-700E_-^2-100N_+^2-201E_+^2)/v^2
\]
of bidegree $(20,38)$. The numerator is divisible by $v^2$.
The last column bounds every coefficient of $H$ from below in the
Bernstein basis of bidegree $(20,38)$ on the indicated rectangle.
\[
\begin{array}{c|c|r}
 u&v&\text{lower bound}\\ \hline
 {}[1/2,1]&[0,1]&0\\
 {}[0,1/2]&[0,1/2]&7236\\
 {}[0,1/4]&[1/2,1]&12970\\
 {}[1/4,1/2]&[1/2,1]&9956
\end{array}
\]
To obtain the bounds, map the unit square affinely onto the indicated
rectangle. For the resulting polynomial $\sum h_{rs}u^rv^s$, the
$(i,j)$ coefficient is
$\sum_{r\le i,s\le j} h_{rs}\binom ir\binom js/
[\binom{20}r\binom{38}s]$. The four rectangles cover $[0,1]^2$.
On each rectangle all Bernstein coefficients are nonnegative, and all
Bernstein basis functions are nonnegative throughout that rectangle, proving \eqref{ref:intervals}. Finally, if $m\ge6/77$, then
$\theta/m\le\rho_*\le1$ and
$A+(B_*-A)(2\theta/m-(\theta/m)^2)\le201/100$, since $t\mapsto2t-t^2$
is increasing on $[0,1]$. Multiplying by $m^2$ shows that
\eqref{ref:intervals} implies $s_*\ge0$ for $(b,d_0,m)$.
\end{proof}

\subsection{The cubic harmonic on the equator}
Write $\operatorname{sd}_\nu(g)=\|g-\int g\,\dd\nu\|_2$ for the
standard deviation on $S^2$. For every real spherical harmonic $h$
of degree three on $S^2$, we have
\begin{equation}\label{ref:quartic}
 \int h^4\,\dd\nu\ge\frac{315}{143}
       \left(\int h^2\,\dd\nu\right)^2,\qquad
 \operatorname{sd}_\nu(h^2)\ge\sqrt{172/143}\,\norm{h}_2^2 .
\end{equation}
For a proof write $h(\xi)=\sum T_{ijk}\xi_i\xi_j\xi_k$ with $T$ symmetric
and trace free. Set $L_{ij}=\sum_{p,q}T_{ipq}T_{jpq}$. Then
\[
 \int h^2\dd\nu=\frac2{35}\tr L,\qquad
 \int h^4\dd\nu=\frac4{715}(\tr L)^2+\frac{24}{5005}\tr(L^2).
\]
For an explicit verification, index $T$ by $0,1,2$ and take
$T_{000},T_{001},T_{002},T_{011},T_{012},T_{111},T_{112}$ as free
coordinates. The three trace equations determine $T_{022},T_{122},T_{222}$,
and symmetry determines the remaining entries. Polarize each side of the
two identities. A symmetric bilinear or four-linear form is determined by
its values on unordered tuples of the seven basis tensors. This gives
$28$ pairs and $210$ quadruples, both counted with repetition.
Each integral is evaluated by expanding into monomials and using
$\int\xi^{2\alpha}\dd\nu=\prod_i(2\alpha_i-1)!!/(2|\alpha|+1)!!$,
with odd moments zero. For a quadruple the polarization of each quadratic
product is the average over the three pairings. The function
\texttt{quartic\_identity} in \texttt{verify\_lower4\_variance.py} performs all
these rational comparisons. Multilinearity now gives both identities.
Since $\tr(L^2)\ge(\tr L)^2/3$, the asserted bounds follow. Equality
holds for $h(\xi)=\xi_0\xi_1\xi_2$, for which $L$ is scalar.

For $A,T_*$ satisfying the hypotheses of Lemma~\ref{ref:tangent},
let $S_*=\int s_*\dd\nu$ and let $h=\Pi_3 o$ be the orthogonal projection
of $o$ onto the degree-three harmonics on $S^2$. Write
$U_3=\norm{o-h}_2^2$ for the squared projection error.
\begin{lemma}\label{ref:projection}
Suppose also that $2-2(B_*-A)T_*-2(A+7)/5\ge-2$. Let $p\ge0$,
$A+p>0$, $k>0$, $R_*=\max(1,(A+7)/(A+p))$ and
$\sigma_*=2/5+(B_*-A)T_*^2$. If
\begin{equation}\label{ref:kcondition}
 \frac{1096}{1000}[2-(B_*+7+R_*k)T_*]-\frac72T_*
   >\sqrt{k\big[(\sqrt{14T_*}+8/15)^2+4/(A+p)+\sigma_*\big]},
\end{equation}
then $S_*+(A+p)v_J+U_3\ge k\theta^2$.
\end{lemma}
\begin{proof}
Integration of \eqref{ref:surplus} yields
$\int o^2\dd\nu=2\theta-B_*\theta^2-Av_J-S_*-7\int e^2\dd\nu$.
Since $|e|\le\ell$,
\[
  2\theta-(B_*+7)\theta^2-(A+7)v_J-S_*-U_3
       \le\norm{h}_2^2\le2\theta .
\]
Let $D_*=B_*-A$, let $b_*^2=2\theta-(B_*+7/2)\theta^2$, and write
$g(u)=(2-2D_*\theta)u-Au^2+D_*\theta^2$, $f(u)=g(u)-7u^2$.
The hypotheses imply $|f'|,|g'|\le2$ on $[0,1/5]$.
The values $f(\theta),g(\theta)$ differ from $b_*^2$ by
$-7\theta^2/2,7\theta^2/2$, respectively. Since
$f(\ell)-s_*\le o^2\le g(\ell)$ and $0\le s_*\le\sigma_*$,
\[
  \norm{o^2-b_*^2}_2
       \le2\sqrt{v_J}+(7/2)\theta^2+\sqrt{\sigma_* S_*}.
\]
Moreover $\norm{o}_\infty\le\int_0^1(1-z^2)^2\dd z=8/15$ and the
addition formula gives $\norm{h}_\infty\le\sqrt7\norm{h}_2$. Using
$\operatorname{sd}_\nu(h^2)\le\|h^2-b_*^2\|_2$ and
$h^2-o^2=(h-o)(h+o)$ gives
\[
 \operatorname{sd}_\nu(h^2)
 \le(\sqrt{14T_*}+8/15)\sqrt{U_3}
       +2\sqrt{v_J}+(7/2)\theta^2+\sqrt{\sigma_* S_*}.
\]
If $S_*+(A+p)v_J+U_3<k\theta^2$ then $\theta>0$, and the lower bound
for $\norm{h}_2^2$ above becomes $\norm{h}_2^2\ge 2\theta-(B_*+7+R_*k)\theta^2$.
Apply Cauchy--Schwarz to the three square-root terms in the last display
and use \eqref{ref:quartic} with $1096/1000<\sqrt{172/143}$.
Division by $\theta$ contradicts \eqref{ref:kcondition}.
\end{proof}

\subsection{Comparison of the deficits}
We derive two lower bounds for $G_*$. The first keeps the full
degree-three projection of $O$ in \eqref{eq:exactw} and uses the
coefficient $C_1$ to bound the term in $|b|^2$. The second uses
\eqref{eq:difference} and the coefficient $C_0$. Both use $D_v$
for the term in $w_{30}^2$, where
\begin{align*}
 C_0&=\frac{185}{36}+\frac{25}{16}
             \frac{(4/9)\tau_*}{4/9-\tau_*}=\frac{348040}{67059},
 &C_1&=\frac{42}{9}+
             \frac{(7/9)^2}{2/9-\tau_*}=\frac{34706}{4437},\\
 D_v&=\frac{259}{54}+\frac{49}{4}
             \frac{(2/9)\tau_*}{2/9-\tau_*}=\frac{69608}{13311}.
\end{align*}
For $K>0$ put $\eta_K=2K/27$ and define
\begin{equation}\label{ref:spatialpoly}
\begin{aligned}
 P_{K,C}(x,y)={}&(8/27+\tau_*+\eta_K)x^2-2\tau_*x+(26/27)y\\
   &-(70/27+C/3+2\eta_K)xy\\
   &+(70/27+C/3-D_v-3C^2/70+\eta_K)y^2.
\end{aligned}
\end{equation}
Under the hypotheses of Lemma~\ref{ref:tangent}, we claim
\begin{equation}\label{ref:spatialfine}
\begin{aligned}
 G_* \ge{}& P_{K,C_1}(x,y)+(4/9-2\eta_K x)j\\
           &+\tfrac23\,[S_*+A v_J+U_3-(K-B_*)\theta^2].
\end{aligned}
\end{equation}
To see this, retain $\norm{\Pi_3O}_2^2=(2\gamma)^2(\int o^2\dd\nu-U_3)$
in \eqref{eq:exactw}, and use $\norm{\Pi_2E}_2^2\le\norm{E}_2^2-w_{12}^2$.
The remaining horizontal terms in $-B(w,w)+\tau_*\norm{M_1(w)}^2$ satisfy
\[
 (-1+\tau_*)|a|^2+(7/9)|a-b|^2+(35/9)|b|^2\le C_1|b|^2
\]
by completing the square in $a$. Completing the square in $w_{12}+w_{30}$
as in \eqref{eq:difference} gives the upper bound $D_v w_{30}^2$ for the
vertical terms. Equations \eqref{eq:anisotropy} and \eqref{eq:linear} give
\[
 |w_{30}|\le r,\qquad
 |b|^2\le r\big[(q-r)/3+\sqrt{2/3}\,t\big].
\]
The term $(35/9)t^2$ in \eqref{eq:average} absorbs the part linear in $t$
at a cost of at most $3C_1^2r^2/70$.
Finally $\int(o^2+7e^2)\dd\nu=2\theta-B_*\theta^2-Av_J-S_*$ and
$\lambda(2\gamma)^2/\mu^2=2/3$. Substitute these expressions in
$\Delta=L-B(s,s)+B(w,w)$, subtract $\tau_*\Delta_0$ using
\eqref{eq:mass}, and use $3\theta=x-y-j$ together with
\[
 4j/9+\eta_K(x-y-j)^2
 \ge \eta_K(x-y)^2+(4/9-2\eta_Kx)j .
\]
This gives \eqref{ref:spatialfine}.

The second estimate is
\begin{equation}\label{ref:spatialcoarse}
 G_* \ge P_{K,C_0}(x,y)+(4/9-2\eta_Kx)j .
\end{equation}
For $K=3/2$, inequality \eqref{ref:spatialcoarse} holds for every pair of responses. Indeed, \eqref{eq:meridians}
and Jensen's inequality give
$\int(o^2+7e^2)\dd\nu\le2\theta-(3/2)\theta^2$.
For $K=B_*$, inequality \eqref{ref:spatialcoarse} holds when $x\le9/100$, since then $\theta\le3/100$
and Lemma~\ref{ref:tangent} with $A=0$, $T_*=3/100$ gives
$\int(o^2+7e^2)\dd\nu\le2\theta-B_*\theta^2$.
In both cases we start from \eqref{eq:difference}, where the first
harmonic of $O$ has already been subtracted. Completing the horizontal
square in $a$ gives $C_0|b|^2$, and the terms involving $t$ and
$w_{30}$ are bounded using $35t^2/9-C_0\sqrt{2/3}\,rt\ge-3C_0^2r^2/70$
and $|w_{30}|\le r$.

\subsection{Rational certificates for the parameter ranges}\label{ref:parameters}
Put $X=6/25$, $Y=21/500$ and $Y_0=3/1000$. Since
$\alpha+\beta>\tau_*/4$ in \eqref{eq:eigen}, \eqref{eq:spectral}
holds at $\tau=\tau_*$. The function $H_{\tau_*}$ increases on $[0,1]$
and $H_{\tau_*}(X)=58009/67500000>0$. If $x\le X$ and $y\ge Y$, then
$x/2-1/10\le Y$ and
\[
 G_*\ge H_{\tau_*}(x)+(140/27)(x/2-1/10-Y)^2
 \ge-1501/6300000>-\delta_{\rm f}.
\]
The second inequality follows by minimizing the quadratic in $x$ on
the real line. These estimates cover every pair of responses with
$x\ge X$ or $y\ge Y$. We now treat the rectangle
$(x,y)\in[0,X]\times[0,Y]$.

First let $[l,u]\subset[0,X]$ and $0\le y\le Y_0$, and put
$T_*=u/3$, $K=B_*+k$. Suppose the hypotheses of
Lemma~\ref{ref:projection} hold for $A,p,k,T_*$, that
$\varphi(u)\le Y_0$, and that throughout this rectangle
\[
 0<\beta\le\partial_yP_{K,C_1}\le1,\qquad
 4/9-2\eta_Ku\ge\varphi'(u),\qquad
 p\le(9/2)\beta(1-\varphi'(u)).
\]
Write $d_*=y-\varphi(x)$ and $a_*=4/9-2\eta_Kx$. If $d_*\ge0$ the
change in $P_{K,C_1}$ from $\varphi(x)$ to $y$ is at least $\beta d_*$.
If $d_*<0$ the change is at least $d_*$. In this case
$d_*+a_*j\ge\beta[d_*+\varphi'(x)j]$, since
$d_*+\varphi'(x)j\ge0$ by Lemma~\ref{ref:mass} and $a_*\ge\varphi'(x)$.
If $d_*\ge0$, then $a_*j\ge\beta\varphi'(x)j$ as well.
For both signs of $d_*$, the difference
$P_{K,C_1}(x,y)+a_*j-P_{K,C_1}(x,\varphi(x))$ is at least
$\beta[d_*+\varphi'(x)j]$.
Lemma~\ref{ref:mass} bounds the latter expression below by
$3\beta(1-\varphi'(x))v_J\ge(2/3)p v_J$, giving
\[
 P_{K,C_1}(x,y)+a_*j
 \ \ge\ P_{K,C_1}(x,\varphi(x))+\tfrac23 p v_J .
\]
By Lemma~\ref{ref:projection} and \eqref{ref:spatialfine} we conclude
that $G_*\ge P_{K,C_1}(x,\varphi(x))$.

In the table below, $l=0$ in the first row and equals the preceding
row's $u$ thereafter. Each decimal represents an exact rational number.
Write $m_{\rm proj}$ for the left side minus the right side of
\eqref{ref:kcondition}, and $m_{\rm B}$ for the least Bernstein
coefficient of $P_{K,C_1}(x,\varphi(x))+\delta_*$ among the sixteen
equal subintervals of $[l,u]$. The last two columns bound the scaled
quantities $10^4m_{\rm proj}$ and $10^8m_{\rm B}$ from below.
\[
\begin{array}{c|c|c|c|c|r|r}
 u&A&p&k&\beta&10^4m_{\rm proj}&10^8m_{\rm B}\\ \hline
 .030&1.895&3.39&2.04&.771&70&4350\\
 .035&1.875&3.25&1.91&.743&62&1209\\
 .040&1.855&3.11&1.79&.714&61&85\\
 .045&1.825&2.98&1.68&.686&59&55\\
 .050&1.805&2.85&1.58&.657&54&3049\\
 .055&1.775&2.71&1.48&.629&78&8789\\
 .060&1.735&2.58&1.39&.601&80&17241\\
 .065&1.705&2.45&1.31&.573&58&28279
\end{array}
\]
To reproduce the projection margins by rational arithmetic, bound
$\sqrt z$ from above by
$U(z)=(1+\lfloor\sqrt{\lfloor 10^{10}z\rfloor}\rfloor)/10^5$.
Let $L_*$ be the left side of \eqref{ref:kcondition} and let $q_*$
be the squared right side with $\sqrt{14T_*}$ replaced by $U(14T_*)$.
Then $L_*>0$, $L_*^2>q_*$ and
$(L_*^2-q_*)/[L_*+U(q_*)]$ is a lower bound for $m_{\rm proj}$.
In each row the coefficients of $xy$ and $y^2$ in $P_{K,C_1}$ are
negative. Thus $\partial_yP_{K,C_1}$ attains its minimum on the
rectangle at $(u,Y_0)$ and is at most $26/27$ throughout.

For the rest of the domain take $K$ from the following table and use
\eqref{ref:spatialcoarse}. The polynomial $P_{K,C_0}$ is concave in $y$
with $\partial_y P_{K,C_0}\le1$, and $4/9-2\eta_K X\ge\varphi'(X)$.
In the first row the remaining values of $y$ lie in $[Y_0,Y]$.
In the last two rows, $\varphi(x)\le\varphi(X)\le Y$. For
$y<\varphi(x)$ the derivative bound and Lemma~\ref{ref:mass} give
$P_{K,C_0}(x,y)+(4/9-2\eta_Kx)j\ge P_{K,C_0}(x,\varphi(x))$.
For $y\in[y_{\rm low},Y]$, concavity bounds $P_{K,C_0}(x,y)$ from
below by the smaller of its values at $y_{\rm low}$ and $Y$. The last two columns give lower bounds
for $10^6$ times the least Bernstein coefficients of
$P_{K,C_0}(x,y)+\delta_*$ on the same sixteen-part subdivision,
with $y$ taking the indicated endpoint values.
\[
\begin{array}{c|c|c|r|r}
 x&K&y_{\rm low}&y=y_{\rm low}&y=Y\\ \hline
 {}[0,13/200]&3/2&Y_0&921&23533\\
 {}[13/200,9/100]&7/3&\varphi(x)&128&19075\\
 {}[9/100,6/25]&3/2&\varphi(x)&604&2827
\end{array}
\]
For either table, expand the polynomial on each subinterval $[a,b]$
as $p(a+(b-a)z)=\sum_{j=0}^d p_j z^j$. Its $i$th Bernstein coefficient
is $\sum_{j=0}^i p_j\binom ij/\binom dj$. In the baseline directory, \path{ordre4_min/check_lower4_tables.py} checks the hypotheses in each row and all tabulated lower bounds by rational arithmetic.
The first table certifies a Bernstein margin of at least $55/10^8$ in
every row. The smallest bound occurs in the row ending at $u=0.045$.
Every margin in the second table is at least
$128/10^6$. Since the Bernstein basis functions on each subinterval
are nonnegative and sum to one, these coefficient bounds give
$G_*+\delta_*\ge55/10^8$ for every pair with $(x,y)\in[0,X]\times[0,Y]$.
Together with the spectral estimates for $x\ge X$ or $y\ge Y$, this
proves $G_*\ge-\delta_{\rm f}$ for every pair of responses.

Finally \eqref{eq:excess} and \eqref{eq:scores} give
\[
 \frac{V_c}{\Cc_c}\ge
 \frac{(19-54\tau_*)\pi^2}{384(44/135-\tau_*+\delta_{\rm f})}
 =\frac{97\,610\,625}{640\,388\,972}\pi^2 .
\]
Letting $N\to\infty$ in Proposition~\ref{prop:finite} gives
$\KG(4)\ge V_c/\Cc_c$. The lower estimate $\pi>3.14159265358$
gives the strict decimal comparison in Theorem~\ref{lowerfour:refinement}.

\begin{corollary}\label{cor:finite-four}
There exists an integer matrix $A$ with $7\,984$ rows, $7\,984$ columns
and rank at most $20$ such that $Q_4(A)>\tfrac32 Q_1(A)$.
\end{corollary}
\begin{proof}
Write a point of $S^3\subset\mathbb C^2$ as
$(\cos\zeta\,e^{i\alpha},\sin\zeta\,e^{i\beta})$. Under the uniform probability measure on $S^3$,
$\zeta\in[0,\pi/2]$ has density $\sin(2\zeta)$, and
$\alpha,\beta$ are independent uniform angles, independent of $\zeta$.
Let $h_{\rm H}=\pi/28$ be the band width. For $0\le j<14$ set $\zeta_j=(j+1/2)h_{\rm H}$ and take
\[
 (M_j)_{j=0}^{13}=(56,58,58,56,52,50,44,40,34,30,22,16,10,4),
 \qquad N_j=M_{13-j}.
\]
At $\zeta_j$ take the grid of $M_j$ equally spaced phases in $\alpha$
and $N_j$ in $\beta$, each starting at zero. Both phase counts are
even, so the grid contains the antipode of each point. Choose a unit
representative $u_i$ on each of the
$\tfrac12\sum_j M_jN_j=7\,984$ resulting lines.

For $\zeta\in[jh_{\rm H},(j+1)h_{\rm H}]$, choose the grid at $\zeta_j$
and round each phase to its nearest grid phase. The mean cosine of the
rounding error in $\alpha$ is $\operatorname{sinc}(\pi/M_j)$, where
$\operatorname{sinc}(t)=\sin(t)/t$, and the corresponding mean for $\beta$ is $\operatorname{sinc}(\pi/N_j)$.
The mean scalar product between the original point and the rounded point is
\[
 a_{\rm grid}=\frac43\sum_{j=0}^{13}
 \cos\zeta_j\big[\cos^3(jh_{\rm H})-\cos^3((j+1)h_{\rm H})\big]\,
 \operatorname{sinc}(\pi/M_j).
\]
Indeed, the first complex coordinate contributes
$\cos\zeta_j\,\operatorname{sinc}(\pi/M_j)$ times the integral of
$\cos\zeta\sin(2\zeta)$ on the $j$th interval, which is two thirds
of the bracketed difference. Reflection about $\pi/4$ shows that the
second coordinate contributes the same total.

We bound this finite sum by rational arithmetic. Replace $\pi$ by
$\widehat\pi=3.141592654$. At each argument $t$, approximate $\cos t$
by $\sum_{k=0}^{7}(-1)^kt^{2k}/(2k)!$ and $\operatorname{sinc}(t)$
by $\sum_{k=0}^{7}(-1)^kt^{2k}/(2k+1)!$. The baseline program \path{ordre4_min/verify_finite_hopf.py} evaluates the resulting rational sum $\widehat a_{\rm grid}$ and gives
$\lfloor10^9\widehat a_{\rm grid}\rfloor=998\,550\,806$. Each factor approximation
has error at most $\epsilon_{\rm T}=10^{-9}$, since both functions have derivative
bounded by one and
$|\widehat\pi-\pi|+(\widehat\pi/2)^{16}/16!<\epsilon_{\rm T}$.
The error in a cube is less than $4\epsilon_{\rm T}$, and the bracketed
difference lies in $[0,1]$ before approximation. Thus the product
in each summand changes by at most
$8\epsilon_{\rm T}(1+\epsilon_{\rm T})^2+(2+\epsilon_{\rm T})\epsilon_{\rm T}<11\epsilon_{\rm T}$.
Multiplying the error per summand by $(4/3)\cdot14$ gives
$a_{\rm grid}\ge\widehat a_{\rm grid}-(616/3)\epsilon_{\rm T}>0.9985506$.

Use two independent uniform rotations in $\mathrm{SO}(4)$ of the
list $(u_i)_{i=1}^{7\,984}$ as the row and column directions in
Proposition~\ref{prop:finite}. For any
fixed $\omega$, the mean of the nearest signed vector in a rotated
list is $a_{\rm near}\omega$ by rotation invariance. Taking the scalar product with $\omega$ gives
$a_{\rm near}=\int_{S^3}\max_i|x\cdot u_i|\,\dd\sigma(x)$.
For each $x$, the scalar product with its phase-rounded grid point is
at most $\max_i|x\cdot u_i|$, so $a_{\rm near}\ge a_{\rm grid}$. Independence therefore gives mean vector
score $a_{\rm near}^2V_c$. For $c=10\,000/7\,479$, Theorem~\ref{lowerfour:refinement} gives
$a_{\rm near}^2V_c/\Cc_c>(0.9985506)^2\cdot1.50436421645>3/2$. Thus some pair of rotations gives a vector score greater than
$3\Cc_c/2$. Since $Q_1(A)\le\Cc_c$ for every pair of rotations,
the matrix $A$ constructed for these rotations satisfies
$Q_4(A)>\tfrac32 Q_1(A)$. The rank of $A$ is at most $\binom63=20$ by the cubic
factorization in Proposition~\ref{prop:finite}.

Factor this real matrix as $A=BC$, with $B$ of size $7\,984\times20$
and $C$ of size $20\times7\,984$. Perturbing the entries of $A$ by
$h_{ik}$ changes each of $Q_1(A)$ and $Q_4(A)$ by at most
$\sum_{i,k}|h_{ik}|$. Choose rational matrices $B',C'$ sufficiently close to $B,C$ that
$Q_4(B'C')>3Q_1(B'C')/2$. The product $B'C'$ has rank at most $20$
because the inner dimension is $20$. Multiplying $B'C'$ by a common
positive denominator gives the asserted integer matrix.
\end{proof}

\subsection{A covariance estimate for cubic harmonics}\label{lowerfour:covariance-section}

\begin{theorem}\label{lowerfour:covariance}
For the kernel $k_c(t)=t-ct^3$ on $S^3$ at $c=7000/5211$, the score $V_c$ of the identity vector assignment and the maximum sign score $\Cc_c$ satisfy
\[
 \KG(4)\ge \frac{V_c}{\Cc_c}\ge
 \frac{9\,624\,375}{63\,093\,368}\,\pi^2>1.5055270762 .
\]
\end{theorem}

\begin{proof}
Set $\tau=7/200$, so that $c=c_4/(1-\tau)$, and put $\delta=1173/10^6$.
By \eqref{eq:excess}, the required upper bound on the sign score follows
if every response pair satisfies $G=(\Delta-\tau\Delta_0)/\mu^2\ge-\delta$.
The estimate below bounds the three terms $S_*,v_J$ and
$U_3=\|o-\Pi_3 o\|_2^2$ jointly in the fine-region inequality \eqref{ref:spatialfine}.
Throughout the proof, equatorial integrals use probability measure $\nu$ on
$S^2$, and $\Pi_j$ denotes orthogonal projection onto the harmonics of degree $j$ on $S^2$.

\smallskip\noindent\emph{Two identities for cubic harmonics.}
For a real harmonic $h$ of degree three put
\[
 N=\int h^2\,\dd\nu,\qquad V=\int h^4\,\dd\nu-N^2,\qquad
 Q=\Pi_3(h\Pi_2(h^2)),\qquad D_3=(I-\Pi_3)h^3.
\]
The identities needed below are
\[
 \|D_3\|_2^2=a_0N^3+a_1NV+a_2\|Q\|_2^2,\qquad
 \langle Q,h\rangle=b_0N^2+b_1 V ,
\]
where
\[
 (a_0,a_1,a_2)=
 \left(-\frac{349326320}{6605027},\frac{2073785}{46189},
              -\frac{228308787}{6605027}\right),\qquad
 (b_0,b_1)=\left(-\frac{172}{63},\frac{143}{63}\right).
\]
To verify the identities, consider the homogeneous rotation invariants of degree
six in the coefficients of $h$. In the complexified sixth symmetric power of
the degree-three representation of $\mathrm{SO}(3)$, each nontrivial
irreducible summand contributes once to weight zero and once to weight one.
The trivial summands therefore have multiplicity equal to the difference of the
two weight multiplicities. The coefficients of $z^6t^0$ and $z^6t^1$ in
$\prod_{m=-3}^3(1-zt^m)^{-1}$ are $58$ and $55$, respectively.
Consequently the invariant space has dimension three.
Evaluate $N^3,NV,\|Q\|_2^2$, in that order, on the restrictions of
$5z^3-3z$, $(x^2-y^2)z$ and $x^3-3xy^2$ to $S^2$.
The resulting three-by-three matrix has determinant
$-33554432/15650083589765625$.
Solving in this basis for $\|D_3\|_2^2$ and
$N\langle Q,h\rangle=N\|\Pi_2(h^2)\|_2^2$ gives the displayed coefficients.
The projections in these evaluations have kernels $5P_2(\xi\cdot\eta)$ and
$7P_3(\xi\cdot\eta)$, with $P_j(1)=1$.
For a multi-index $\alpha$, the even moment is
$\int_{S^2}\xi^{2\alpha}\dd\nu
=\prod_{i=1}^{3}(2\alpha_i-1)!!/(2|\alpha|+1)!!$,
with $(-1)!!=1$. A monomial with an odd exponent in any coordinate has mean zero.

When $N>0$, set $\chi=\sqrt V/N$. The nonnegativity of
$\langle Q,h\rangle=\|\Pi_2(h^2)\|_2^2$ gives $\chi^2\ge172/143$.
Since $\|Q\|_2^2\ge\langle Q,h\rangle^2/N$ and $a_2<0$,
\[
 0\le \Gamma:=\frac{\|D_3\|_2^2}{\chi^2N^3}
 \le g_0(\chi^2),\qquad
 g_0(t)=\frac{a_0+a_1t+a_2(b_0+b_1t)^2}{t}.
\]
The coefficient $a_0+a_2 b_0^2$ of $1/t$ is negative. Thus $g_0$ is
concave on $(0,\infty)$. Direct substitution gives $g_0(3/2)<0$ and
$g_0'(3/2)<0$, so $\chi^2<3/2$.

\smallskip\noindent\emph{The covariance estimate.}
Take $h=\Pi_3o$, and retain $o,e,\ell,\theta,v_J$ and $s_*$ from
Lemma~\ref{ref:tangent} and \eqref{ref:surplus}. In particular
$|e|\le\ell\le1/5$, $\theta=\int\ell\,\dd\nu$, and
$v_J=\int(\ell-\theta)^2\dd\nu$. Write $B_*=7/3$,
$S_*=\int s_*\dd\nu$, and let $A,p,k,T$ be constants on a parameter
interval, with $0\le\theta\le T$. We shall verify the hypotheses of
Lemma~\ref{ref:tangent} on each such interval.
Integrating \eqref{ref:surplus} and subtracting the projection error gives
\[
 N=2\theta-B_*\theta^2-A v_J-S_*-U_3-7\int e^2\,\dd\nu.
\]
We seek to prove
\begin{equation}\label{lowerfour:covineq}
 S_*+(A+p)v_J+U_3\ge k\theta^2 .
\end{equation}
Suppose the inequality fails. Write $q_*=A+p>0$ and
$R=\max(1,(A+7)/q_*)$. Then $\theta>0$ and
$N\ge2\theta-(B_*+7+Rk)\theta^2$, since
$\int e^2\dd\nu\le\theta^2+v_J$. We shall check $(B_*+7+Rk)T<2$,
so $N>0$.

The function $Z=(h^2-N)/(\chi N)$ has mean zero, variance one and
$Z\ge-1/\chi$. From $h-o\perp\operatorname{ran}\Pi_3$ we obtain
\[
 \langle Zh,h-o\rangle=
 \frac{\langle D_3,h-o\rangle}{\chi N}\le\sqrt{\Gamma N U_3}.
\]
Put $b=\ell-\theta$ and $W=(\chi-Z)_+$, where $t_+=\max(t,0)$.
Insert \eqref{ref:surplus} in
$\chi N=\langle Z,o^2\rangle+2\langle Zh,h-o\rangle-
\langle Z,(h-o)^2\rangle$, and use the exact expression for $N$ above.
The result is
\begin{align*}
 2\chi\theta-\chi B_*\theta^2\le {}&
 2\sqrt{\Gamma N U_3}+2(1-B_*\theta)\langle Z,b\rangle\\
 &+\int (\chi-Z)\big[A b^2+s_*+(h-o)^2+7e^2\big]\dd\nu .
\end{align*}
For the first three summands in brackets we use $\chi-Z\le \chi+1/\chi$.
For the fourth we use $(\chi-Z)e^2\le W(\theta+b)^2$.
Cauchy--Schwarz gives
$\int W\dd\nu=(\chi+\int|\chi-Z|\dd\nu)/2\le M(\chi):=(\chi+\sqrt{1+\chi^2})/2$.
The terms linear in $b$ therefore have sum $\langle c_1 Z+c_2W,b\rangle$,
where $c_1=2(1-B_*\theta)$ and $c_2=14\theta$.

The addition formula gives $h^2\le7N$ and hence $Z\le6/\chi$.
Consequently $Z(Z-\chi)_+\le (1-\chi^2/6)Z^2$ and
\[
 \operatorname{Cov}(Z,W)=-1+\int Z(Z-\chi)_+\dd\nu
 \le-\chi^2/6\le-1/5.
\]
For $w(t)=(\chi-t)_+$ one has
$(w(s)-w(t))^2\le-(s-t)(w(s)-w(t))$. Integration over two independent
copies of $Z$ gives $\operatorname{Var}(W)\le-\operatorname{Cov}(Z,W)$.
For $5c_2\le c_1$ and $c_1>0$, the variance bound is
\[
 \operatorname{Var}(c_1Z+c_2W)\le c_1^2-(2c_1c_2-c_2^2)/5.
\]
The tangent bound for the square root now gives standard deviation at most
$c_1-9c_2/50\le 2(1-B_{+}\theta)$, where $B_{+}=B_*+5/4$.
Since $b$ has mean zero and variance $v_J$, the terms linear in $b$ are at
most $2(1-B_{+}\theta)\sqrt{v_J}$.

Under the assumed failure of \eqref{lowerfour:covineq}, the numbers
\[
 z_1=\sqrt{q_* v_J}/\theta,\qquad
 z_2=\sqrt{U_3}/\theta,\qquad z_3=\sqrt{S_*}/\theta
\]
satisfy $\sum_{i=1}^3 z_i^2<k$. Using $W\le \chi+1/\chi$ and
$N\le\theta(2-B_*\theta)$ in the last integral estimate, then dividing by
$\theta$, gives
\begin{align*}
 2\chi\le {}&[\chi B_*+7M(\chi)]\theta+
         2(1-B_{+}\theta)z_1/\sqrt{q_*}+
         2\sqrt{\Gamma\theta(2-B_*\theta)}\,z_2\\
 &+(\chi+1/\chi)\theta\big[(A+7)z_1^2/q_*+z_2^2+z_3^2\big].
\end{align*}
Consider a parameter cell with $\chi_-\le \chi\le \chi_+$ and $\Gamma\le g$.
We verify $\chi_-(B_*+7)>2B_{+}\sqrt{k/q_*}$ in the cell. Since $M(\chi)\ge \chi$,
the sum of the first two terms on the right is increasing in $\theta$.
The other terms are bounded above at $\theta=T$, since $B_* T<1$.
Set
\[
 w_1=(1-B_{+}T)^2/q_*,\qquad w_2=gT(2-B_* T),\qquad
 d\ge (\chi_++1/\chi_-)T.
\]
Adding and subtracting $\lambda\sum_i z_i^2$ and completing the squares
in $z_1,z_2$ yields a contradiction as soon as $\lambda>dR$ and
\begin{equation}\label{lowerfour:box}
 2\chi_--[\chi_+ B_*+7M(\chi_+)]T>
 \lambda k+\frac{w_1}{\lambda-dR}+\frac{w_2}{\lambda-d}.
\end{equation}
The negative coefficient of $z_3^2$ only decreases the right-hand side
before the completion of squares.

\smallskip\noindent\emph{Parameter ranges and rational comparisons.}
Use $X=6/25$, $Y=11/250$, $Y_0=3/1000$. The formulas preceding
\eqref{ref:spatialpoly} at the present $\tau$ give
\[
 C_0=34480/6633,\qquad C_1=23954/3033,\qquad D_v=48272/9099 .
\]
In \eqref{ref:spatialpoly}--\eqref{ref:spatialcoarse}, replace $\tau_*$
by $\tau$. The square completions giving these bounds hold because
$\tau<2/9<4/9$. Equation~\eqref{eq:spectral} also holds, since the
coefficient $\alpha+\beta-\tau/4$ in its proof is positive.
For $x\ge X$, $H_\tau(x)\ge H_\tau(X)>-\delta$ since $\tau<41/216$.
For $x\le X$ and $y\ge Y$, we have $x/2-1/10\le Y$. The minimum over real
$x$ of $H_\tau(x)+(140/27)(x/2-1/10-Y)^2$ is greater than $-\delta$.
The last comparison follows by completing the square with the stated rational
values of $\tau$ and $Y$.

In the rectangle $0\le x\le2/25$, $0\le y\le Y_0$, take the 400 intervals
$u-1/5000\le x\le u$, with $u=i/5000$, $1\le i\le400$. Write
$\varphi(x)=x^2/3+x^3/27$ as in Lemma~\ref{ref:mass}. Set
\begin{align*}
 T&=(u-\varphi(u))/3, &\rho&=77T/6,\\
 A&=B_*-\frac{B_*-201/100}{(1-\rho)^2}, & k&=303/50-59u,\\
 K&=B_*+k, &p&=\tfrac92\,\partial_yP_{K,C_1}(u,Y_0)(1-\varphi'(u)).
\end{align*}
Lemma~\ref{ref:mass} gives $y+j\ge\varphi(x)$ since $\varphi'\le1$.
As $3\theta=x-y-j$ and $x-\varphi(x)$ increases with $x$, we have $\theta\le T$.
Partition $[172/143,3/2]$ at every interior multiple of $1/400$.
On each interval $[t_l,t_h]$, concavity bounds $g_0(t)$ by its tangent
at the midpoint. The larger endpoint value of the tangent is an upper
bound for $\Gamma$. A negative upper bound excludes the entire interval.
For the remaining intervals take $\chi_-$ by rounding $\sqrt{t_l}$ down
and $\chi_+$ by rounding $\sqrt{t_h}$ up to multiples of $10^{-6}$.
Round the bound $g$ for $\Gamma$ and the choice $d=(\chi_++1/\chi_-)T$
up to the same precision. One admissible choice of $\lambda$ is the
upward rounding to a multiple of $10^{-6}$ of
\[
 d\left(1+\frac{(R-1)w_1}{w_1+w_2}\right)
       +\frac{\lfloor 10^6\sqrt{(w_1+w_2)/k}\rfloor+1}{10^6}.
\]
Here an upper rounding of a square root may use its lower grid
approximation plus one grid step, including at a grid point.
The rational comparisons verify the hypotheses of Lemma~\ref{ref:tangent},
$(B_*+7+Rk)T<2$, $2(1-B_* T)\ge70T$, and \eqref{lowerfour:box} on all
remaining cells. They also give
$0<\partial_yP_{K,C_1}(u,Y_0)\le\partial_yP_{K,C_1}(x,y)\le1$ and
$4/9-2\eta_Ku\ge\varphi'(u)$, with $\eta_K=2K/27$.
The comparison with $y=\varphi(x)$ in Section~\ref{ref:parameters} uses
Lemma~\ref{ref:mass} to gain $(2/3)p v_J$ in
$P_{K,C_1}(x,y)+(4/9-2\eta_Kx)j$. By \eqref{lowerfour:covineq}
and \eqref{ref:spatialfine}, the resulting bound is
$G\ge P_{K,C_1}(x,\varphi(x))$ on the entire fine rectangle.

The rest of $[0,X]\times[0,Y]$ uses \eqref{ref:spatialcoarse}.
For $0\le x\le2/25$ use $K=3/2$ and $y_{\rm low}=Y_0$.
For $2/25\le x\le11/100$ use $K=B_*$ and $y_{\rm low}=\varphi(x)$.
For $11/100\le x\le X$ use $K=3/2$ and $y_{\rm low}=\varphi(x)$.
In the middle interval $\theta\le x/3\le11/300$;
Lemma~\ref{ref:tangent} applies with $A=0$, $T=11/300$ and supplies
\eqref{ref:spatialcoarse} with $K=B_*$. For all three intervals the
quadratic $y\mapsto P_{K,C_0}(x,y)$ is concave, has derivative at most one,
and $4/9-2\eta_K X\ge\varphi'(X)$. The endpoint comparison proved in
Section~\ref{ref:parameters} therefore reduces the lower bound for $G$ to
the smaller of $P_{K,C_0}(x,y_{\rm low})$ and $P_{K,C_0}(x,Y)$.

For each of the 400 fine intervals, divide the $x$ interval into sixteen
equal pieces. All Bernstein coefficients of $P_{K,C_1}(x,\varphi(x))+\delta$
on those pieces exceed $29848/10^{12}$. With the same sixteen-part
subdivision of each of the three remaining intervals, all Bernstein
coefficients of the two endpoint polynomials plus $\delta$ exceed
$58673/10^9$. In \path{rounding/precedent/}, the programs \texttt{harmonic.py} and
\texttt{verify\_strict.py} compute the invariant coefficients and check the
rational comparisons, using the Bernstein formula in Section~\ref{ref:parameters}.
Positivity of the Bernstein coefficients gives $G\ge-\delta$ throughout
the rectangle. The spectral estimates give the same conclusion outside
the rectangle. Equations \eqref{eq:scores} and \eqref{eq:excess} now give
\[
 \frac{V_c}{\Cc_c}\ge\frac{(19-54\tau)\pi^2}{384(44/135-\tau+\delta)}
       =\frac{9\,624\,375\pi^2}{63\,093\,368}.
\]
Proposition~\ref{prop:finite} gives $\KG(4)\ge V_c/\Cc_c$ by finite
discretization. Substituting $\pi>3.14159265358$ proves the decimal inequality.
\end{proof}

\begin{corollary}\label{lowerfour:finite-improved}
There exists a $7\,984\times7\,984$ integer matrix $A$ of rank at most twenty
such that $Q_4(A)>1.501166\,Q_1(A)$.
\end{corollary}
\begin{proof}
Use the two independently rotated grids in the proof of
Corollary~\ref{cor:finite-four} at $c=7000/5211$. The mean vector score
is $a_{\rm near}^2V_c$, every sign score is at most $\Cc_c$, and the
rounding factor satisfies $a_{\rm near}>0.9985506$ on this grid.
By Theorem~\ref{lowerfour:covariance}, the mean vector score divided by
$\Cc_c$ is strictly greater than
$(0.9985506)^2\cdot1.5055270762>1.501166$.
At least one pair of rotations therefore gives a real matrix with the stated
strict inequality. The cubic factorization in Proposition~\ref{prop:finite}
bounds its rank by twenty. Sufficiently accurate rational approximations of the $7\,984\times20$ and $20\times7\,984$ factors
preserve the strict inequality by continuity of $Q_1$ and $Q_4$.
Clearing denominators gives the required integer matrix.
\end{proof}

\section{Global stability and the order of the transition}\label{sec:stability}

The distance $\D(f,g)$ to the aligned hemispherical pairs satisfies
$\D(f,g)^2\le32\gamma q$ by \eqref{eq:mass}. Thus a lower bound
for the threshold deficit $\Delta=\Delta_{c_d}$ proportional to
$q^2$ yields the quartic stability estimate in Theorem~\ref{thm:global}.
In dimension four we combine the spectral and moment bounds from
Section~\ref{sec:four}. In dimension three we use the spectral bound
for $q\ge1/10$ and the moment bound for $q\le1/10$.

\subsection{A common lower bound for the deficit}
\begin{lemma}\label{lem:common}
For all responses in dimensions three and four,
\begin{equation}\label{eq:common}
                   \Delta\ge \frac{q^2}{10}.
\end{equation}
\end{lemma}

\begin{proof}
\textit{Dimension four.}
Use the parameters $\tau=1/38$, $X_0=23/100$ and $Y_0=1/25$ of
Section~\ref{sec:four}, with $x=q/\mu$ and $y=r/\mu$.
By \eqref{eq:mass} and \eqref{eq:xy},
\begin{equation}\label{eq:restore}
             \frac{\Delta}{\mu^2}\ge G+\tau(2x-x^2).
\end{equation}
For $0\le x\le X_0$ we have $\tau(2x-x^2)\ge x^2/10$, since
$\tau(2-X_0)/X_0=177/874>1/10$. If also $y\ge Y_0$, then
$G\ge0$ by the estimate in region II in the proof of
Theorem~\ref{thm:comparison}. If $y\le Y_0$, then
\eqref{eq:spatial} gives $G\ge P_\tau(x,y)$ because $j\ge0$ and $x\le1$.
The polynomial
$P_\tau(x,y)+\tau(2x-x^2)$ is concave in $y$. The value at $y=0$
equals $11x^2/27$. The value at $y=Y_0$ is at least $\tau(2x-x^2)$ by
\eqref{eq:upper}. Both endpoint values are at least $x^2/10$, so
\eqref{eq:restore} gives $\Delta/\mu^2\ge x^2/10$ for $x\le X_0$.

For $X_0\le x\le1$, \eqref{eq:spectral} and \eqref{eq:restore}
give $\Delta/\mu^2\ge H_\tau(x)+\tau(2x-x^2)=H_0(x)$.
The function $x\mapsto H_0(x)-x^2/10$ is concave.
At $X_0$ the difference is at least $H_\tau(X_0)>0$ because
$\tau(2X_0-X_0^2)\ge X_0^2/10$. At $x=1$ the difference is also positive, since
$H_0(1)=533/4320>1/10$. This proves \eqref{eq:common} in dimension four.

\smallskip\noindent\textit{Dimension three.}
Now $c_3=1$, $\mu=\gamma=1/2$ and $\lambda=1/8$.
For $q\ge1/10$, discard the last two terms of \eqref{eq:specbase}
and use $80/(9\pi^2)<15/16$ to obtain
\[
 \Delta\ge\frac3{32}-\frac2{35}\cdot\frac{15}{16}
                      -\frac8{35}(1/2-q)^2 .
\]
Subtracting $q^2/10$ from the right-hand side gives a concave
quadratic with values $73/28000$ and $17/1120$ at $1/10$ and
$\mu=1/2$, respectively. Concavity gives positivity throughout $1/10\le q\le\mu$.

Now suppose that $q\le1/10$. In dimension three the coefficients of
$|b|^2$ and $w_{30}^2$ in \eqref{eq:difference} both equal four. As $\lambda_{\max}(T)\le\tr T=q-r$,
\eqref{eq:linear} gives $|b|^2+w_{30}^2\le r(q-r)+r^2=qr$.
Dropping the two negative squares and using
Lemma~\ref{lem:meridians}, we find
\[
 -B(w,w)\le\frac18\int (O^2+6E^2)\dd\nu+4qr
                  \le\frac{q-r}{4}+4qr .
\]
Combining this with \eqref{eq:average} gives
\begin{align*}
 \Delta&\ge\frac{q^2}{2}+\left(\frac12-7q\right)r+\frac52 r^2\\
       &\ge\frac{q^2}{2}-2qr+\frac52 r^2
          =\frac{q^2}{10}+\frac52\left(r-\frac{2q}{5}\right)^2 ,
\end{align*}
where the second inequality uses $q\le1/10$. This proves
\eqref{eq:common}.
\end{proof}

\begin{proof}[Proof of the stability bound in Theorem~\ref{thm:global}]
Combining the two inequalities in \eqref{eq:mass} with $\mu=2\gamma/m$
gives the first bound below. Applying Lemma~\ref{lem:common} to
$q\ge\D(f,g)^2/(32\gamma)$ gives the second.
\[
      \Delta_0\ge\frac{\D(f,g)^2}{16m},\qquad
      \Delta\ge\frac{\D(f,g)^4}{10(32\gamma)^2}.
\]
Both $L_c$ and $\B_c(f,g)$ are affine in $c$, so
$\Delta_c=(1-\theta)\Delta_0+\theta\Delta$ for $\theta=c/c_d$.
Substituting the values of $m$ and $\gamma$ gives the asserted
constants. In particular every pair satisfies $\B_c(f,g)\le L_c$,
and aligned hemispheres attain equality. Conversely, equality forces
$\D(f,g)=0$, so both original responses agree almost everywhere
with the same $H_e$.
\end{proof}

\subsection{Sharpness and the gain above the threshold}\label{sec:order}

\begin{proof}[Proof of the remaining assertions of Theorem~\ref{thm:global}]
We first bound $\Cc_c-L_c$ for $c>c_d$ by estimating the two
deficits in \eqref{eq:excess} separately. For any response
$\varphi$ and unit vector $e$,
$|e\cdot M_1(\varphi)|\le\int|e\cdot\omega|\dd\sigma=\mu$.
Since taking odd parts preserves first moments, the parallelogram
identity gives
\[
 |M_1(w)|^2+(\mu-q)^2
    =\tfrac12\big(|M_1(f)|^2+|M_1(g)|^2\big)\le\mu^2 .
\]
Inserting $|M_1(w)|^2\le2\mu q-q^2$ into \eqref{eq:mass} gives
$\Delta_0\le4\mu q-2q^2\le4\mu q$. For $0<\varepsilon<1$
and $c=c_d/(1-\varepsilon)$, \eqref{eq:excess} and \eqref{eq:common}
yield
\begin{equation}\label{eq:uppergain}
 (1-\varepsilon)(\Cc_c-L_c)
 \le\max_{q\ge0}\left(4\varepsilon\mu q-\frac{q^2}{10}\right)
 =40\mu^2\varepsilon^2 .
\end{equation}

For a lower bound proportional to $\varepsilon^2$ we use the cubic
perturbations of Bene and Vértesi \cite[Eqs.~(57)--(59)]{BV}, with
opposite signs for the two responses. Their moments also determine
the smallest admissible exponents in the stability estimate. Let $h(\xi)=\xi_1^3-3\xi_1\xi_2^2$, a nonzero spherical
harmonic of degree three on the equator. For $\ell>0$ small put
\[
 f_\ell=\sgn(z+\ell\rho^3 h(\xi)),\qquad
 g_\ell=\sgn(z-\ell\rho^3 h(\xi)).
\]
These signs are odd up to null sets. In the north they disagree
precisely, up to endpoints, on the strip $0<z<a_\ell(\xi)$, where
\[
 a_\ell=\ell(1-a_\ell^2)^{3/2}|h|=\ell|h|+\mathcal O(\ell^3)
\]
uniformly in $\xi$. Indeed, $a\mapsto\ell(1-a^2)^{3/2}|h(\xi)|$ is
nonincreasing on $[0,1]$ and $0\le a_\ell(\xi)\le\ell|h(\xi)|$.
The sign $H=\sgn z$ lies pointwise between the two signs almost
everywhere. Hence the triangle inequality is attained at $H$ and
\[
 \D(f_\ell,g_\ell)=\norm{f_\ell-g_\ell}_1
         =4\gamma\ell\int |h|\dd\nu+\mathcal O(\ell^3).
\]

In the northern hemisphere the average $s=(f_\ell+g_\ell)/2$
vanishes on the strip and equals one elsewhere. The half-difference
$w=(f_\ell-g_\ell)/2$ equals $\sgn h$ on the strip and zero elsewhere.
Since $s$ is even in $\xi$, its first moment points along the
last axis and equality holds in \eqref{eq:average}.
In particular,
$q=2\gamma\int\int_0^{a_\ell(\xi)} z(1-z^2)^{(m-2)/2}\dd z\dd\nu(\xi)$.
Expanding the integrands defining $q$, $r$ and $O$ at $z=0$ gives
\[
 q=\gamma\ell^2\norm{h}_2^2+\mathcal O(\ell^4),\quad r=\mathcal O(\ell^4),\quad
 t=\mathcal O(\ell^2),\qquad O=2\gamma\ell h+\mathcal O(\ell^3),
\]
where the expansion of $O$ (the odd part of $F$) is uniform in $\xi$. Here
$t\le\norm{T}_{\mathrm F}\le\tr T=q-r$ since $T$ is positive
semidefinite. The parity of $w$ in $\xi$ gives $E=0$ and
$w_{12}=w_{30}=0$. The integral defining $b$ contains $z^2$ and is supported on the
strip $0\le z\le a_\ell(\xi)$, so $b=\mathcal O(\ell^3)$. Moreover,
$a-b=\int \xi O\dd\nu=\mathcal O(\ell^3)$ by orthogonality of $h$ to the
linear harmonics. Substitution in the equality case of \eqref{eq:average}
gives the first expansion below. Substitution in \eqref{eq:exactw},
using $\Pi_3 h=h$, gives the second.
\begin{align*}
 L-B(s,s)&=4\gamma^2\lambda\ell^2\norm{h}_2^2+\mathcal O(\ell^4),\\
 -B(w,w)&=4\gamma^2\lambda\ell^2\norm{h}_2^2+\mathcal O(\ell^4).
\end{align*}
Since $\Delta=L-B(s,s)+B(w,w)$, the terms of order $\ell^2$ cancel. By \eqref{eq:mass},
\[
 \Delta=\mathcal O(\ell^4),\qquad
 \Delta_0=\kappa_0\ell^2+\mathcal O(\ell^4),\qquad
 \kappa_0=2\mu\gamma\norm{h}_2^2 .
\]
The spherical moment formula in Section~\ref{sec:harmonicprojections} gives
$\norm{h}_2^2=(15-6\cdot3+9\cdot3)/[m(m+2)(m+4)]$.
Since $2\gamma=m\mu$, we recover
$\kappa_0=24\mu^2/[(d+1)(d+3)]>0$, the coefficient
in \cite[Eq.~(59)]{BV}.

Since $\D(f_\ell,g_\ell)$ has order $\ell$, the identity
$\Delta_c=(1-\theta)\Delta_0+\theta\Delta$ shows that
$\Delta_c/\D(f_\ell,g_\ell)^p$ tends to zero for
$p<2$ when $c<c_d$, and for $p<4$ when $c=c_d$.
Thus neither exponent in the theorem can be decreased.

Finally choose $M_*>0$ such that $\Delta\le M_*\ell^4$ and
$\Delta_0\ge\kappa_0\ell^2/2$ for all sufficiently small $\ell$.
For $\varepsilon>0$ small enough, the choice
$\ell^2=\kappa_0\varepsilon/(4M_*)$ lies in this range. Testing
\eqref{eq:excess} on the pair $(f_\ell,g_\ell)$ then yields
\[
        (1-\varepsilon)(\Cc_c-L_c)
              \ge\frac{\kappa_0^2}{16M_*}\varepsilon^2 .
\]
Together with \eqref{eq:uppergain} and $\varepsilon=(c-c_d)/c$
this proves \eqref{eq:theta}.
\end{proof}

In both dimensions $\Cc_{c_d}=L_{c_d}>0$, so \eqref{eq:theta} gives
$V_c/\Cc_c=V_c/L_c+\mathcal O((c-c_d)^2)$ as $c\downarrow c_d$.
Since $V_c/L_c$ has positive derivative at $c_d$ by \eqref{eq:scores},
$V_c/\Cc_c>V_{c_d}/\Cc_{c_d}$ for all sufficiently small $c-c_d>0$.

\section{A finite lower bound in dimension three}\label{lowerthree:section}

This section gives three matrices with 321 columns derived from Pokutta's
witness \cite[Sec.~2.3]{Pokutta}. Proposition~\ref{lowerthree:matrix}
records an earlier rational witness with $1\,264$ rows, and
Section~\ref{sec:final-witness} shows how reweighting and adding sixty rows
improves its certified quotient. Proposition~\ref{strongthree:matrix} gives
the strongest lower bound from a separate $1\,202$-row integer matrix.
Its proof starts directly from Pokutta's data and establishes the order-three
lower bound of Theorem~\ref{thm:main} independently of the two earlier matrices.

For a real matrix $A$ with $321$ columns and a fixed column signing
$b\in\{-1,1\}^{321}$, maximizing the score over the row signs gives
$\|Ab\|_1$. Hence $Q_1(A)=\max_b\|Ab\|_1$. For the first rational witness, we compute this maximum
exactly. To bound $Q_3(A)$ from below, we fix one vector in the unit
ball of $\mathbb R^3$ for each column and optimize over the row vectors.

\begin{proposition}\label{lowerthree:matrix}
There is a rational $1\,264\times321$ matrix $A$ for which
\[
  Q_1(A)=\frac{9\,629\,379\,119\,062\,543\,601}{2500},
  \qquad
  \frac{Q_3(A)}{Q_1(A)}>1.44063580632196 .
\]
\end{proposition}

\begin{proof}
\emph{The rows of the matrix.}
Let $M$ be the $601\times321$ integer matrix recorded in
\texttt{witness/matrix.txt} in Pokutta's reference data
\cite[Sec.~2.3]{Pokutta}, and let $V$ be the integer matrix of
row displacements of the same size \cite[Sec.~2.1]{Pokutta}.
We retain the scale of these entries and index rows from $0$ to $600$
and columns from $0$ to $320$. Five terms in the decomposition of $M$
are weighted rounded averages of signed embeddings.
For each such term let $T_\ell$ be the entrywise sum of its 60
signed images and let $w_\ell$ be its integer weight. Define the
weighted sum of the five rounding errors by
\[
 E=\sum_\ell w_\ell\bigl(60\,\operatorname{round}(T_\ell/60)-T_\ell\bigr),
 \qquad P_0=M-E/20000 .
\]
Rounding is entrywise to the nearest integer, with ties rounded away
from zero. The factor $1/20000$ is the product of $1/60$, which
converts each sum to an average, and $3/1000$, the scale of the
embeddings in $M$. The new parent is $P=P_0+G/20000$, where the integer
matrix $G$ is specified by one entry on each of $3\,305$ orbits in the baseline file
\path{ordre3_min/charge_orbites.json}. The signed permutations in the reference data
recover every entry of $G$ from the orbit representatives.

For $i\ne231$ take the two rows $P_i+V_i$ and $P_i-V_i$. For $i=231$
take the four rows
\[
  \frac{51}{100}(P_i\pm V_i),\qquad
  \frac{49}{100}(P_i\pm D),\qquad
  D=2\,818\,983\,046(e_{107}-e_{277}),
\]
where $e_j$ is the row vector with a one in column $j$ and zeros elsewhere.
Denote the resulting $1\,204\times321$ matrix by $W$.
Apply the 60 signed column permutations to the integer row specified in the
baseline file \path{essai_60_lignes/orbit4.json}, and form the $60\times321$ matrix $H$ from the resulting rows.
Set
\[
     \eta=\frac{22\,713}{446\,215\,538\,132\,600},
     \qquad A=\begin{pmatrix}W\\ \eta H\end{pmatrix}.
\]

\emph{Signings covered by the comparison inequalities.}
Let $K$ be Pokutta's $141\times321$ reference matrix. A column
signing $b$ is in the low region if $\|Kb\|_1\le639\,751\,292$ and
in the high region otherwise. Since $\|Ab\|_1=\|A(-b)\|_1$ for
every $A$, we represent each pair $\{b,-b\}$ by the signing with
$b_0=1$. Let $\mathcal R$ be the set of high-region representatives
obtained by applying the 60 signed column permutations to Pokutta's
161 retained sign masks and restoring $b_0=1$ after each permutation.

For $601\times321$ matrices $X,V'$, splitting each row $X_i$ into
$X_i+V'_i$ and $X_i-V'_i$ gives the following score at fixed $b$
after maximization over the row signs.
\[
 S(X,V';b)=\sum_i\bigl(|X_i b+V'_i b|+|X_i b-V'_i b|\bigr)
           =2\sum_i\max\{|X_i b|,|V'_i b|\}.
\]
We use the following two bounds from Pokutta's certificate
\cite[Secs.~2 and 2.3]{Pokutta}.
\begin{itemize}
\item In the low region the row-budget bound gives
$S(P_0,V';b)\le2L_{\rm ref}-p$ for every $V'$ whose row
$\ell^1$ norms are at most the respective published allowances.
Here
\[
 L_{\rm ref}=
 \frac{6\,018\,296\,314\,275\,782\,856\,219\,630\,687\,661}
      {3\,125\,000\,000\,000\,000},\qquad
 p=26\,387\,373\,688.56 .
\]
The bound $2L_{\rm ref}$ includes $p$ for the entrywise rounding of
the averages in the two copies of $M$. Subtracting $E/20000$ from $M$
removes this rounding term.
\item Suppose $b$ lies in the high region and $b\notin\mathcal R$.
For the original split, Pokutta's exhaustive search over $983\,450$ records gives
\[
 S(M,V;b)\le s_0,\qquad s_0=3\,851\,669\,641\,415\,792 .
\]
The improved estimate of the
rounding errors in \cite[Sec.~2.3]{Pokutta} gives
$S(P_0,V;b)\le s_0+p-c$ with $c=18\,366\,749\,681.0069$.
\end{itemize}
The baseline program \path{lower3-data/verify_order3_lower.py} reconstructs the rounding corrections, checks
the row allowances and expands the retained masks. For the assertion
that every high signing outside $\mathcal R$ satisfies the bound
$S(M,V;b)\le s_0$, we rely on Pokutta's exhaustive search \cite{Pokutta}.

To account for $G$ in either region, use the positive integer
vectors $u\in\mathbb Z^{601}$ and $v\in\mathbb Z^{321}$ from
Pokutta's comparison certificate. The data give
\[
 \begin{pmatrix}\operatorname{diag}(u)&G\\G^{\mathsf T}&\operatorname{diag}(v)\end{pmatrix}
 \succeq 0,\qquad
 a=\frac{\sum_i u_i+\sum_j v_j}{20000}=68\,391\,690\,195.7652 .
\]
To verify positive semidefiniteness for $G$, the certificate computes
lower bounds on successive Schur complements in integer arithmetic. Set $B=2^{180}$ and replace $B/u_i$ by $\lceil B/u_i\rceil$ in
$B\operatorname{diag}(v)-G^{\mathsf T}\operatorname{diag}(B/u_i)G$.
The replacement increases the diagonal matrix between $G^{\mathsf T}$ and $G$,
so the resulting Schur complement is a lower bound in the positive semidefinite order. At each
subsequent elimination step, round the entries of the remaining Schur
complement down to integers and subtract its dimension from each
diagonal entry. The rounding error has operator norm at most that dimension,
so the resulting matrix is again a lower bound. All 321 pivots in
this calculation are positive.

Apply the block inequality to $(x,b)$, choosing the row signs $x$
so that $x^{\mathsf T}Gb=-\|Gb\|_1$. Then
$2\|Gb\|_1\le\sum_i u_i+\sum_j v_j$. For every displacement $V'$,
the formula for $S$ gives
\[
 |S(P,V';b)-S(P_0,V';b)|\le2\|(P-P_0)b\|_1
                 =2\|Gb\|_1/20000\le a .
\]
Form $V^{(D)}$ by replacing row 231 of $V$ by $D$.
By construction,
\[
 \|Wb\|_1=\tfrac{51}{100}S(P,V;b)+\tfrac{49}{100}S(P,V^{(D)};b).
\]
Both displacements satisfy the published row allowances. In particular,
$\|D\|_1=5\,637\,966\,092$ is the integer part of the allowance for
row 231. Thus in the low region both terms before weighting are at most
$2L_{\rm ref}-p+a$. For the high signings outside $\mathcal R$, we
start from $S(P,V;b)\le s_0+p-c+a$. Row $V_{231}$ has a single
nonzero entry, of absolute value $30\,194$, so $|V_{231}b|=30\,194$.
Replacing $V_{231}$ by $D$ increases the weighted score by at most
$(98/100)(\|D\|_1-30\,194)$. We obtain the bounds $\|Wb\|_1\le L$
in the low region and $\|Wb\|_1\le U$ in the high region outside
$\mathcal R$, where
\begin{align*}
 L&=2L_{\rm ref}-p+a
     =3\,851\,751\,645\,453\,008.23318056364010304,\\
 U&=s_0+p-c+a+(98/100)(\|D\|_1-30\,194)
     =3\,851\,751\,578\,907\,175.3583 .
\end{align*}

\emph{The maximum over all signings.}
The 161 masks generate $4\,360$ distinct representatives in
$\mathcal R$. For each such $b$ we evaluate $\|Wb\|_1$ by the split
formula and add $\eta\|Hb\|_1$ to obtain $\|Ab\|_1$.
The maxima of these two scores over $\mathcal R$ are respectively
\[
        C=\frac{9\,629\,379\,119\,061\,407\,951}{2500}
        \quad\text{and}\quad C+454.26 .
\]
Exactly the same 60 elements of $\mathcal R$ attain both maxima.
For comparison, $C-L>2\,171\,554.94$ and $C-U>68\,717\,387.82$.
For every signing, including those outside the list,
\[
 \|Hb\|_1
 \le\sqrt{60\cdot321\max_i\sum_j |(HH^{\mathsf T})_{ij}|}.
\]
Indeed $\|Hb\|_1\le\sqrt{60}\|Hb\|_2$,
$\|b\|_2=\sqrt{321}$ and the displayed absolute row sum bounds
$\|HH^{\mathsf T}\|_{2\to2}$. Multiplying the integer ceiling of
the square root by $\eta$ gives a bound for $\eta\|Hb\|_1$ of
\[
       \frac{966\,001\,454\,656\,251\,733\,311}
            {446\,215\,538\,132\,600}<2\,164\,877 .
\]
Adding the bound for $\eta\|Hb\|_1$ to $L$ gives an upper bound
for the low region more than $7\,132$ below $C+454.26$.
The bound $U+2\,164\,877$ for the high region outside
$\mathcal R$ is more than $66\,552\,965$ below $C+454.26$.
Thus the global maximum $Q_1(A)=C+454.26$ is attained by exactly 60
pairs $\{b,-b\}$ of column signings.

\emph{The three-dimensional score.}
Let $Y_j\in\mathbb Z^3$ be the 321 column triples from
\cite[Sec.~2.3]{Pokutta}, with $\|Y_j\|\le10^{60}$. Fix the column
vectors $y_j=Y_j/10^{60}$ in the Euclidean unit ball. For each row
choose a unit vector in the direction of $\sum_j A_{ij}y_j$, or any
unit vector if this sum vanishes. The maximum row score for these
fixed columns is $\sum_i\|\sum_j A_{ij}y_j\|$. The row-optimized score for these ball-valued columns is at most $Q_3(A)$. Indeed,
maximizing a linear function over each Euclidean ball in turn permits a
unit vector in every coordinate. For a row of the form $\lambda z$, with $z$ integral and
$\lambda>0$ rational, a lower bound for its contribution is
\[
     \frac{\lambda}{10^{60}}
       \left\lfloor\sqrt{\sum_{k=1}^3
              \left(\sum_{j=0}^{320}z_j(Y_j)_k\right)^2}\right\rfloor .
\]
For each split row, take $z=20000(P_i\pm V_i)$ or
$z=20000(P_{231}\pm D)$, with prefactor $1/20000$ times the row's
weight in $W$. For each appended row take $z=H_i$ and $\lambda=\eta$.
The sum of these lower bounds exceeds $5\,548\,971\,340\,628\,207.36$.
Dividing this last number by the exact value $Q_1(A)=C+454.26$ gives
the stated strict lower bound on $Q_3(A)/Q_1(A)$.
\end{proof}

\subsection{An order-three witness with sixty additional rows}
\label{sec:final-witness}
We use the matrices $P,V,H$, the displacement $D$ in row $231$, and the
set $\mathcal R$ of $4\,360$ column signings from the proof of
Proposition~\ref{lowerthree:matrix}. We use the same two estimates from
Pokutta's certificate on the complement of $\mathcal R$.
Set $b=4959/10000$ and form $W_b$ by assigning weights $1-b$ and $b$
to the two pairs $(P_{231}\pm V_{231})$ and $(P_{231}\pm D)$,
respectively. All other rows of $W_b$ are $P_i\pm V_i$.
Append to $W_b$ the rows of $\alpha H$, where
$\alpha=497965649/10^{19}$, and sixty further rows $w_iJ_i$.
Each $J_i$ has four nonzero entries in $\{-1,1\}$.
Thirty weights equal $559$ and thirty equal $2927$.
The file \path{rounding/certificats/sparse_rows.json} specifies the signed column
indices. Write $A_*$ for this rational $1324\times321$ matrix.

To compute $Q_1(A_*)$, put $B=HH^{\mathsf T}$
and $M_H=35\,216\,319\,910\,024\,442$. Six successive squarings give
$(60\cdot321)^{64}\max_i\sum_j |(B^{64})_{ij}|\le M_H^{128}$.
Consequently $\|Hs\|_1\le M_H$ for every column sign vector $s$,
by the spectral-radius bound and Cauchy--Schwarz. For $\alpha_0=6059/10^{14}$
the maximum of $\|W_b s\|_1+\alpha_0\|Hs\|_1$ on $\mathcal R$ is
\[
 C_0=96\,293\,791\,190\,627\,597\,609\,727\,727\,117/
                   25\,000\,000\,000\,000 .
\]
The two bounds for $\|W_bs\|_1$ on the complement are the low-region
bound $2L_{\rm ref}-p+a$ and the high-region bound
$s_0+p-c+a+2b(\|D\|_1-30\,194)$, in the notation of
Proposition~\ref{lowerthree:matrix}. Adding $\alpha_0 M_H$ to either
bound gives a number less than $C_0-38\,338$. For $A_*$ the corresponding
complementary bound is therefore
$C_0-38\,338+(\alpha-\alpha_0)M_H+4\sum_iw_i$.
On $\mathcal R$, exact evaluation gives
\[
 C_* = \max_{s\in\mathcal R}\|A_*s\|_1
 = \frac{9629379119062518951050200422035287}{2500000000000000000}.
\]
The complementary bound is smaller than $C_*-26$, so $Q_1(A_*)=C_*$.
For the column vectors $Y_j/10^{60}$ of Proposition~\ref{lowerthree:matrix},
the three-dimensional row score is the sum of the Euclidean norms of
the corresponding row combinations. The integer square-root formula in
Proposition~\ref{lowerthree:matrix} gives a lower bound for each norm. Equivalently, one can start
with the certified score for the matrix with orbit weight $\alpha_0$,
subtract an upper bound for the score lost on replacing $\alpha_0$ by
$\alpha$, and add lower bounds for the sixty new rows. For the upper
bound, increase each integer square root by one before dividing by its
scale. The resulting score divided by $C_*$ exceeds
$1.440635806328817238959580$. The witness data and the two comparisons
are reproduced by \path{rounding/precedent/precedent/verify_lower_three.py}
and \path{rounding/certificats/verify_rows.py}.

\subsection{An integer witness with 1,202 rows}\label{strongthree:section}

\begin{proposition}\label{strongthree:matrix}
There is an integer matrix $W$ with $1\,202$ rows and $321$ columns for which
\[
 Q_1(W)=77\,035\,055\,712\,547\,798\,526,\qquad
 \frac{Q_3(W)}{Q_1(W)}>1.44063581809885864056 .
\]
\end{proposition}

\begin{proof}
Set $n=601$, $m=321$ and $d_0=20\,000$.
Use the integer parent $M$, the refitted displacements $V$, and the
$141\times321$ reference matrix $K$ from \cite[Secs.~2--2.3]{Pokutta}.
For each of the five weighted comparison terms of $M$, let $T_j$ be the
sum of the 60 signed embeddings before rounding and $w_j$ its integer weight.
The parent before rounding is $P_0=M-E/d_0$, where
\[
 E=\sum_{j=1}^5 w_j\bigl(60\operatorname{round}(T_j/60)-T_j\bigr).
\]
The rounding acts on individual entries and sends half-integers away from zero.
For an $n\times m$ matrix $P$ and column signs $b$, put
\[
 F_b(P)=\|(P+V)b\|_1+\|(P-V)b\|_1
       =2\sum_{i=1}^{n}\max\{|(Pb)_i|,|(Vb)_i|\}.
\]
In particular $|F_b(P+D)-F_b(P)|\le2\|Db\|_1$.

We use two parts of Pokutta's classical certificate.
On $\|Kb\|_1\le639\,751\,292$, the row allowances for the refitted $V$
and the estimate for the parent before rounding give $F_b(P_0)\le L_0$,
where
\[
 L_0=\frac{6\,018\,255\,084\,004\,394\,481\,219\,630\,687\,661}
              {1\,562\,500\,000\,000\,000}.
\]
In detail, twice the bound in \cite[Eq.~(6)]{Pokutta} covers the two
split rows per parent row. Since $P_0$ uses exact averages, the
rounding allowance $659\,684\,342\,214/25$ in the doubled bound
can be removed \cite[Secs.~2.1 and 2.3]{Pokutta}.
On $\|Kb\|_1>639\,751\,292$, Pokutta's exhaustive search
\cite[Sec.~2.3]{Pokutta} lists 161 masks whose signed
images and global reversals cover every $b$ with
$F_b(M)>s_0=3\,851\,669\,641\,415\,792$.
For the remaining signs in this region we bound $F_b(P_0)$ directly.
The largest absolute row sum of $E^{\mathsf T}E$ is
$g=49\,520\,820\,583\,330\,460\,373\,260$.
Thus $\|Eb\|_1^2\le n\|Eb\|_2^2\le nmg$. Integer comparison gives
$L_0>s_0$ and $4nmg<d_0^2(L_0-s_0)^2$. Hence
$F_b(P_0)\le s_0+2\sqrt{nmg}/d_0<L_0$.
Together the two regions give $F_b(P_0)\le L_0$ outside the listed orbits.

The new data are an integer matrix $B$ of size $n\times m$, positive
integer vectors $u,v$ of lengths $n,m$, and integer triples for the
two vector assignments. Set
\[
 P=d_0M-E+B,\qquad W=\begin{pmatrix}P+d_0V\\P-d_0V\end{pmatrix}.
\]
The diagonal certificate gives
\[
 \begin{pmatrix}\operatorname{diag}(u)&B\\B^{\mathsf T}&\operatorname{diag}(v)\end{pmatrix}
 \succ0,\qquad D_0:=\sum_i u_i+\sum_j v_j=1\,390\,637\,291\,545\,373 .
\]
For completeness, eliminate $\operatorname{diag}(u)$ and multiply the
Schur complement by $2^{180}$. Replacing $2^{180}/u_i$ by its ceiling
in the subtracted outer product of row $i$ gives a lower bound in the
positive semidefinite order. After each further scalar pivot, round the
entries of the symmetric trailing block down and subtract $rI_r$, where
$r$ is the block size. The rounding error has operator norm at most $r$.
The integer calculation gives a positive pivot at every step, proving
positive definiteness by successive Schur complementation.
Evaluating the block form at $(-\operatorname{sgn}(Bb),b)$, with
arbitrary signs at zero entries, gives $2\|Bb\|_1\le D_0$.
Consequently every signing outside the listed orbits satisfies
\[
 \|Wb\|_1=d_0 F_b(P_0+B/d_0)
 \le \lfloor d_0L_0\rfloor+D_0
 =77\,035\,055\,712\,547\,794\,732 .
\]
Here the floor uses the integrality of $\|Wb\|_1$ and $D_0$.

The signed permutations preserve the summed absolute row scores of $W$.
Indeed the row and column actions carry $M,E,B$ to themselves, and the
absolute displacement fields $|(Vb)_i|$ permute with the parent rows.
A displacement supported on one column has constant absolute field.
Direct evaluation on the 161 masks gives the maximum
$77\,035\,055\,712\,547\,798\,526$, attained at mask 73 in the archived
ordering starting at one. This value exceeds the complementary bound by
$3\,794$, proving the formula for $Q_1(W)$.

Let $X_i,Y_j$ be the integer triples in the certificate. Every triple has
squared norm at most $10^{72}$. The normalized vector assignment gives
\[
 10^{-72}\sum_{i,j}W_{ij}\,X_i\cdot Y_j
 >110\,979\,460\,508\,737\,451\,476.81065 .
\]
Maximization over unit vectors attains at least this score, since
a linear functional on the closed unit ball attains its maximum on the
sphere. Dividing by $Q_1(W)$ gives the asserted strict inequality.
The certificate archive contains the integer inputs in
\path{order_three_integer/data.zip}. In the same directory, \texttt{verify.py}
rebuilds $W$, checks the positivity certificate and calculates the sign maximum
and vector score. The program \texttt{verify\_shared\_inputs.py} compares the
imported inputs with the reference data, generates all $4\,360$ distinct column
signings from the 161 masks up to global reversal, and independently evaluates
both scores. Coverage of the omitted signings uses \cite[Sec.~2.3]{Pokutta}.
\end{proof}

\section{Upper bounds from random sign functions}\label{upper:section}
We first give bounds obtained by estimating each unwanted harmonic degree
separately. These estimates also fix the spherical normalizations.
The bounds in Theorem~\ref{thm:main} use a second-variation inequality
at a maximizing vector assignment and, in order four, a correction of the
harmonic coefficients by correlated Gaussian signs.

\begin{theorem}\label{upper:theorem}
The real Grothendieck constants of orders three and four satisfy
\[
 K_{\mathrm G}(3)<1.4452209445,\qquad K_{\mathrm G}(4)<1.5190062845.
\]
\end{theorem}
For each $d\in\{3,4\}$ we construct random sign functions on $S^{d-1}$
whose correlation has a positive degree-one coefficient. This coefficient
multiplies $Q_d(A)$ when we evaluate the correlation on vectors attaining
$Q_d(A)$. We bound the contribution of every higher degree by an explicit
multiple of $Q_1(A)$. The certificate archive specifies the sign functions
and the rotation laws.

\subsection{From a sign correlation to a bound for every matrix}
Fix $d\in\{3,4\}$ and give $S^{d-1}$ its probability surface measure
$\sigma$. Let $\Pi_n$ be the orthogonal projection in $L^2(\sigma)$ onto
the real spherical harmonics of degree $n$, and let $Z_n$ be the zonal
polynomial of that degree with $Z_n(1)=1$. Thus $Z_1(t)=t$. For bounded
measurable real functions $f,g$ on the sphere, $x,y\in S^{d-1}$ and $R$
distributed according to Haar probability on $\mathrm{SO}(d)$, the
addition formula gives
\begin{equation}\label{upper:haar}
 \mathbb E_R[f(Rx)g(Ry)]
   =\sum_{n\ge0}\langle\Pi_n f,\Pi_n g\rangle Z_n(x\cdot y).
\end{equation}
Indeed, for a pair of harmonics the rotation average vanishes unless the
degrees agree. In degree $n$ the average is a multiple of
$Z_n(x\cdot y)$, and evaluation at $x=y$ gives the $L^2(\sigma)$ inner
product as the multiplier. Approximation by finite harmonic sums gives
\eqref{upper:haar} for all $x,y$. The approximation error is uniform by
Cauchy--Schwarz on the rotation group, and the series converges absolutely
since $|Z_n|\le1$ and the squared projection norms sum to the squared
$L^2$ norm.

Suppose that, for every real matrix $A=(a_{ij})$ and every two lists of
directions in $S^{d-1}$, the score of $Z_n$ satisfies
\[
 \left|\sum_{ij}a_{ij}Z_n(x_i\cdot y_j)\right|\le k_n Q_1(A).
\]
Call $k_n$ a bound for degree $n$. Suppose a random pair of sign functions
$f,g$ on $S^{d-1}$ satisfies
$\mathbb E[f(x)g(y)]=\sum_{n\ {\rm odd}}a_nZ_n(x\cdot y)$ with $a_1>0$.
Then
\begin{equation}\label{upper:isolate}
 K_{\mathrm G}(d)\le
 \frac{1+\sum_{n\ge3,\ n\ {\rm odd}}k_n|a_n|}{a_1}.
\end{equation}
In fact, for directions attaining $Q_d(A)$, the score of the full
correlation lies between $-Q_1(A)$ and $Q_1(A)$ by averaging its sign
realizations. Isolating $a_1Q_d(A)$ proves the assertion. Both correlations
constructed below have finite harmonic expansions after averaging.

\subsection{Bounds for individual degrees}\label{upper:costs}
If a map $F:S^{d-1}\to S^{m-1}$ has coordinates that are spherical
harmonics of degree $n$, then
\[
 \mathbb E_R[F(Rx)\cdot F(Ry)]=Z_n(x\cdot y).
\]
Indeed, \eqref{upper:haar} applied to each coordinate gives a scalar
multiple of $Z_n(x\cdot y)$, and evaluation at $y=x$ gives multiplier one. Thus any
upper bound on $K_{\mathrm G}(m)$ gives a bound for degree $n$.
On $S^2$ take a real orthonormal basis $Y_1,\dots,Y_{2n+1}$ of degree
$n$. The addition formula gives $\sum_j Y_j(x)^2=2n+1$, so
$F=(Y_1,\dots,Y_{2n+1})/\sqrt{2n+1}$ takes values in $S^{2n}$.

For $S^3$ and odd $n\ge3$, we use
\[
 m=\begin{cases}n+3,&n=3,5,7,\\ n+1,&n\ge9.\end{cases}
\]
To construct the map into $S^{m-1}$, identify $S^3$ with the unit sphere in $\mathbb C^2$. The
holomorphic monomials $V_j=\binom nj^{1/2}z^{n-j}w^j$, $0\le j\le n$,
satisfy $\sum_j|V_j|^2=1$. Pair $j$ with $n-j$ and use one complex
coordinate $V_j+\eta_j\overline{V_{n-j}}$ per pair, with $|\eta_j|=1$.
Summing the squared moduli of these coordinates gives $1$ plus the cross term
$2\operatorname{Re}((zw)^n\sum_{j<n/2}\binom nj\overline{\eta_j})$.
At $n=9$ the largest weight is $\binom94=126$, out of a total of $256$.
For odd $n$, the fraction $\binom n{(n-1)/2}/2^{n-1}$
decreases by the factor $(n+2)/(n+3)$ when $n$ increases by two. Thus for odd $n\ge9$ the largest weight is at most the sum
of the others. The weights can be the side lengths of a closed polygon,
whose side directions give phases $\overline{\eta_j}$ with weighted sum zero.
For $n=3,5,7$ write $M$ for the largest weight and $s$ for the sum of
the others, and put $\rho=s/M$. Take $\eta_j=-1$ in all other pairs.
Use $V_j+\rho\overline{V_{n-j}}$ and
$\sqrt{1-\rho^2}\,\overline{V_{n-j}}$ for the largest pair. This
preserves the diagonal terms and cancels all cross terms. Taking real
and imaginary parts gives the asserted number of real harmonic
coordinates. For cubic eigenmaps of $S^3$ into $S^5$, see also
Toth \cite[p.~320]{Toth}.

To compute the degree bounds, fix a target dimension $m$ and let
$W_i$ denote the normalized zonal polynomials of $S^{m-1}$. The recurrence
\[
 tW_i=\frac{i+m-2}{2i+m-2}W_{i+1}+\frac{i}{2i+m-2}W_{i-1}
\]
shows that each $t^j$ has nonnegative coefficients of sum one in this
basis (omit the second term for $i=0$). Let $L_m(c)$ be the sum of the
absolute values of the zonal coefficients of the polynomial
\[
 P_c(t)=\sum_{j=0}^5\frac{(-1)^j(ct)^{2j+1}}{(2j+1)!}.
\]
For $0<c\le1.1$, the test
\begin{equation}\label{upper:sinetest}
 L_m(c)+\frac{c^{13}}{13!\bigl(1-c^2/(14\cdot15)\bigr)}\le1
\end{equation}
bounds the sum of the absolute zonal coefficients of $\sin(ct)$ by one,
because the ratios of consecutive omitted absolute Taylor terms are at
most $c^2/(14\cdot15)$. Each $W_i(x\cdot y)$ is an inner product of two
unit vectors by the addition formula. Taking the direct sum of these
realizations, weighted by the square roots of the absolute coefficients
and with the coefficient signs on the second side, realizes $\sin(cx\cdot y)$
by vectors of norm at most one. Two mutually orthogonal extra coordinates,
one for each side, complete the vectors to norm one without changing the
cross inner products. For a finite matrix, take one standard Gaussian
vector in the span of all transformed row and column vectors and round
each vector to the sign of its inner product with that Gaussian. For an
original row and column vector with inner product $t$, the expected sign
product is $(2/\pi)\arcsin(\sin(ct))=2ct/\pi$, since $c\le1.1<\pi/2$.
Applying this rounding to vectors attaining $Q_m(A)$ gives
$(2c/\pi)Q_m(A)\le Q_1(A)$, hence $K_{\mathrm G}(m)\le\pi/(2c)$.

For each target dimension $m$ used below, bisect the integer interval
$[0,11\cdot10^9]$, rounding the midpoint down to an integer. Retain
that midpoint as the lower endpoint when
\eqref{upper:sinetest} holds for $c$ equal to the midpoint divided by
$10^{10}$, and as upper endpoint otherwise. Stop at consecutive endpoints
and use the lower endpoint divided by $10^{10}$. Only the resulting
positive rational $c=c(m)$ and its test \eqref{upper:sinetest} are needed.
For degree $n$ take $m=2n+1$ on $S^2$ and the real dimensions of the
harmonic maps constructed in this subsection on $S^3$. We use
\[
 k_n=\min\{1.782214,\;3.141592653589794/(2c)\}.
\]
Krivine's dimension-free bound \cite{Krivine} is $\pi/[2\log(1+\sqrt2)]$.
The Gaussian rounding above also proves Krivine's bound by expanding the sine in tensor
powers and using $\sinh(\log(1+\sqrt2))=1$. For the directed decimal
comparison, put $r_2=1.414213562373095<\sqrt2$. Then
\[
 \log(1+\sqrt2)=2\operatorname{arctanh}(\sqrt2-1)>
 2\sum_{j=0}^{19}\frac{(r_2-1)^{2j+1}}{2j+1}.
\]
The right side exceeds $3.141592653589794/(2\cdot1.782214)$ by rational
arithmetic. The upper endpoint for $\pi$ follows from the alternating
arctangent series in Machin's formula.

\subsection{The correlation on \texorpdfstring{$S^2$}{the two-sphere}}\label{upper:s2}
Use height $z=x_3$ and longitude $\phi$, with probability measure
$dz\,d\phi/(4\pi)$. Partition the longitude circle into $N=1024$
equal sectors centered at $\phi_j=2\pi j/N$. For each of 87 pairs, indexed
by $p$, the baseline file \path{ordre3_maj/modele.json} gives two lists
of 512 integers in $[-128,128]$. Divide the entries by 128 to obtain the
heights $h^f_{pj},h^g_{pj}$ for $0\le j<512$, and set
$h^s_{p,j+512}=-h^s_{pj}$ for $s=f,g$. In sector $j$ the responses are
$f_p(x)=\operatorname{sgn}(z-h^f_{pj})$ and
$g_p(x)=\operatorname{sgn}(z-h^g_{pj})$. Both signs are odd almost
everywhere. Choices on sector boundaries, the poles and the graphs of
the heights disappear under the common Haar rotation.

A row $(p,e,w)$ in the profile table assigns probability
$\mu_p=w/\sum w$ to pair $p$, where the sum runs over the 87 rows.
Conditional on $p$, rotate the second response about a uniformly
distributed axis through the angle $\arccos(\tau_p)$, where $\tau_p=1-e/10^6$. Averaging these rotations on the harmonics of degree $n$ multiplies each harmonic by
$C_n(\tau_p)/(2n+1)$, where $C_n(\cos\theta)=1+2\sum_{j=1}^n\cos(j\theta)$
is the character of the degree-$n$ representation of $\mathrm{SO}(3)$.
Indeed the conjugacy average commutes with the irreducible
representation and has trace $C_n$. The resulting coefficients before
the two further rotation averages are
\[
 u_n=\sum_p\mu_p\frac{C_n(\tau_p)}{2n+1}
                   \langle\Pi_n f_p,\Pi_n g_p\rangle .
\]

Independently apply to the second response a rotation of density
$(\sum_{i=0}^{4000} b_i C_i)^2/\sum_i b_i^2$ relative to Haar
probability on $\mathrm{SO}(3)$. For the next independent rotation,
choose one of 26 indices $j$ with probability $q_j$ and rotate through
$\arccos(t_j)$ about a uniformly distributed axis.
Here characters in a group density are evaluated at the cosine of the
rotation angle. The $b_i$ are nonnegative integers and $t_j,q_j$ are
rational. Finally rotate both input directions by a common Haar rotation
before evaluating these responses. Character orthogonality normalizes
the density. The character identity $C_i C_j=\sum_{n=|i-j|}^{i+j}C_n$
then gives
\begin{equation}\label{upper:so3filter}
 a_n=v_nu_n,\qquad
 v_n=
 \frac{\sum_{|i-j|\le n\le i+j} b_i b_j}{(2n+1)\sum_i b_i^2}
       \sum_j q_j\,\frac{C_n(t_j)}{2n+1}.
\end{equation}
Only odd degrees at most 7999 occur. The exact character values at
rational $t$ obey $C_0=1$, $C_1=1+2t$, $C_{n+1}=2tC_n-C_{n-1}$.
Alternatively, successive roundings in this recurrence at mesh $10^{-22}$
produce an error in $C_n$ at most $n(n+1)10^{-22}/2$. An error introduced
at step $k$ is multiplied by the Chebyshev polynomial $U_{n-k}(t)$,
whose absolute value on $[-1,1]$ is at most $n-k+1$.

Appendix~\ref{upper:s2integrals} gives the integration formulas and
error bounds for the $220$ intervals enclosing $u_n$ in odd degrees
$1\le n\le439$. Write $T_3$ for the certified upper bound on
\[
 \sum_p\mu_p\left[1-\tfrac12\sum_{n\le439}
       \big(\|\Pi_n f_p\|_2^2+\|\Pi_n g_p\|_2^2\big)\right].
\]
Cauchy--Schwarz followed by the arithmetic--geometric mean inequality
gives $\sum_{n>439}|u_n|\le T_3$ because $|C_n(t)|\le2n+1$ and both
signs have squared $L^2$ norm one. The certified value is
$T_3=22598086031921524/10^{19}$. The high-degree cost in
\eqref{upper:isolate} is at most
\[
 T_3\max_{441\le n\le7999,\ n\ {\rm odd}} k_n |v_n|.
\]

\subsection{The correlation on \texorpdfstring{$S^3$}{the three-sphere}}\label{upper:s3}
Write $x=(\cos r\,\xi,\sin r)$ with $\xi\in S^2$ and $|r|\le\pi/2$.
Under probability surface measure, $\xi$ is uniform on $S^2$ and
independent of $r$, whose density is $\gamma\cos^2r$ with $\gamma=2/\pi$. Reflect the coordinates of $\xi$ to be nonnegative and
interchange the last two so that the second is at least the third.
The representative then has coordinates
$(\sin\theta,\cos\theta\cos\phi,\cos\theta\sin\phi)$ with
$0\le\theta\le\pi/2$, $0\le\phi\le\pi/4$. The folded measure is
$(4/\pi)\cos\theta\,d\theta\,d\phi$.

Divide each angular interval into 128 equal parts. A profile $h$ specifies
an integer $h_{ij}\in[-2048,2048]$ on each cell $(i,j)$. Set
$\beta=|h_{ij}|\pi/4096$ on this cell and define
\[
 s_h=\operatorname{sgn}(r){\bf1}_{|r|>\beta},
 \qquad u_h=\operatorname{sgn}(h_{ij}\xi_1\xi_2\xi_3){\bf1}_{|r|\le\beta}.
\]
Here the product of coordinates uses the original $\xi$. The signs
$f_h=s_h+u_h$, $g_h=s_h-u_h$ are odd almost everywhere. The model
selects one of 32 profiles with rational probability $\mu_h$ and uses
that profile for both responses. In the following normalization set
\begin{align*}
 c_n&=\gamma^{-2}\sum_h\mu_h
          \big(\|\Pi_n s_h\|_2^2-\|\Pi_n u_h\|_2^2\big),\\
 e_n&=\gamma^{-2}\sum_h\mu_h
          \big(\|\Pi_n s_h\|_2^2+\|\Pi_n u_h\|_2^2\big).
\end{align*}
By polarization, $\gamma^2 c_n$ is the averaged inner product of
the projections of the two signs, and $\gamma^2 e_n$ is the averaged
half-sum of their squared norms. In particular $|c_n|\le e_n$ and
$\sum_n e_n=\gamma^{-2}$.

Identify $S^3$ with the unit quaternions. The polynomials
$U_n(\cos\theta)=\sin((n+1)\theta)/\sin\theta$ are the irreducible
characters of $\mathrm{SU}(2)$ at real part $\cos\theta$, and
$Z_n=U_n/(n+1)$ on $S^3$. Apply to the second response left multiplication by
a quaternion with density $(\sum_{i=0}^{1600}b_i U_i)^2/\sum_i b_i^2$
relative to Haar probability, independently followed by left
multiplication by a quaternion of real part $t_j$ and uniform imaginary
direction. There are 13 rational values $t_j$, with probabilities $q_j$.
For a quaternion $q$ with fixed real part $t$ and uniform imaginary direction,
$qx$ is uniformly distributed on $\{y:x\cdot y=t\}$ for each fixed $x$, so degree $n$ is multiplied by $Z_n(t)$.
The identity $U_iU_j=\sum_{k=0}^{\min(i,j)}U_{i+j-2k}$ and character
orthogonality give the total multiplier
\begin{equation}\label{upper:su2filter}
 v_n=
 \frac{\sum_{|i-j|\le n\le i+j,\ i+j-n\ {\rm even}}b_i b_j}
      {(n+1)\sum_i b_i^2}\sum_j q_j\frac{U_n(t_j)}{n+1}.
\end{equation}
All $1601$ integer $b_i$ are positive. After the common Haar rotation in
\eqref{upper:haar}, the correlation coefficients are
$a_n=\gamma^2v_n c_n$ and vanish for $n>3200$. For $t=x/H$ with $x,H$
integers and $H>0$, the integers $A_n=H^nU_n(x/H)$ are generated by
$A_{-1}=0$, $A_0=1$, $A_{n+1}=2xA_n-H^2A_{n-1}$. Thus the class
average in \eqref{upper:su2filter} can be bracketed by adjacent multiples
of $10^{-22}$ using integer division.

For odd $1\le n\le383$, Appendix~\ref{upper:s3integrals} gives a
certified interval $[c_n^-,c_n^+]$ containing $c_n$ and a lower
bound $e_n^-$ on $e_n$.
The upper bound on the unaccounted energy in this normalization is
\[
 T_4=\pi^2/4-\sum_{1\le n\le383,\ n\ {\rm odd}}e_n^- < 0.006966431.
\]
Thus in the numerator of \eqref{upper:isolate} the terms of degree
above 383 contribute at most
\[
 \gamma^2 T_4\max_{385\le n\le3199,\ n\ {\rm odd}}k_n|v_n|.
\]
For the terms of odd degrees from 3 to 383, the numerator in
\eqref{upper:isolate} incurs a cost of at most
$\gamma^2\sum_n k_n |v_n|\max(|c_n^-|,|c_n^+|)$. The sign of the class
average can vary, hence the absolute values in both estimates.

\subsection{Evaluation of the four terms in the bound}\label{upper:table}
We bound the quotient in \eqref{upper:isolate} by $(P+R_1+R_2)/D$.
For order three take $P=1$ and $D=a_1=v_1u_1$. For order four divide
both numerator and denominator by $\gamma^2$, so that $P=\pi^2/4$
and $D=a_1/\gamma^2=v_1c_1$. Each lower bound on $D$ in the table
is the product of positive lower bounds on its two factors, rounded down.
In each column $R_1$ bounds the contribution of odd degrees from $3$
through the last integrated degree ($439$ or $383$). We sum upper bounds
on $k_n|v_n|$ times the larger absolute endpoint of the interval for
$u_n$ or $c_n$, respectively. The tail bound $R_2$ is $T_3$ times an
upper bound on the largest $k_n|v_n|$ over odd $441\le n\le7999$,
or $T_4$ times the corresponding bound over odd $385\le n\le3199$.
For each tail, let $w_n$ be the certified upper endpoint for $|v_n|$.
Process the degrees in decreasing order of $w_n$ and record the
largest product $k_n w_n$ computed so far. If $n$ is the next
unprocessed degree and $1.782214\,w_n$ is at most the recorded
maximum, that maximum bounds all remaining products.

\begin{center}
\begin{tabular}{lcc}
\hline
Directed bound & Order three & Order four\\
\hline
Upper bound on $P$   & $1$                 & $2.46740110027234086$\\
Lower bound on $D$   & $0.69194181052838536$  & $1.62447984606692903$\\
Upper bound on $R_1$ & $0.00000432132950967$ & $0.00017567691171258$\\
Upper bound on $R_2$ & $0.00000447561123572$ & $0.00001831797942532$\\
\hline
\end{tabular}
\end{center}
For order four the calculation gives $v_1>0.999927107904884$,
$T_4<0.006966430190681$ and $\max_{n>383,\ n\ {\rm odd}}|v_n|<
0.001475853843275$. Substituting the displayed endpoints in
$(P+R_1+R_2)/D$ and rounding upwards to 13 decimal places gives
$1.4452209444854$ for order three and $1.5190062844657$ for order four.
Both are strictly below the bounds in Theorem~\ref{upper:theorem}. With the same profiles
and rotations, truncating the sine after degree five on a $10^{-6}$ mesh
and using $1.783$ for every tail degree gives the weaker bounds
$1.4452209479$ and $1.5190062962$.

In the baseline directory, \texttt{refine\_costs.py} evaluates both columns.
In the subdirectory \path{ordre3_maj/}, the order-three profiles,
the final rotation law and the projection intervals are in
\texttt{modele.json}, \texttt{rotations.json} and
\texttt{coefficients.json}, respectively. In particular the $b_i$ in
\eqref{upper:so3filter} are from \texttt{rotations.json}.
The corresponding files in \path{ordre4_maj/} are \texttt{modele4.json},
\texttt{filtre4.json} and \texttt{intervalles4.json}. In both rotation
files the class cosines are the entries of \texttt{points} divided by
\texttt{scale} and the probabilities are the entries of \texttt{weights}
divided by their sum. The scripts \texttt{verify\_energy.py} and
\texttt{verify4.py} regenerate the projection intervals on $S^2$ and
$S^3$, respectively, using the integration formulas and error bounds in
Appendix~\ref{app:projection}.

\section{Universal upper bounds at maximizing vector assignments}
\label{sec:final-bounds}

\subsection{A bound for each harmonic at maximizing directions}
\label{sec:optimal-harmonics}
For $d\ge3$, let $Z_n$ be the degree-$n$ zonal polynomial on $S^{d-1}$
normalized by $Z_n(1)=1$. Unlike the degree bounds in
Section~\ref{upper:costs}, the following estimate concerns directions
that maximize the vector score of the particular matrix under study.

\begin{lemma}\label{lem:optimal-harmonics}
Let $d\ge3$ be an integer and $A=(a_{ij})$ a finite real matrix. If unit vectors $x_i,y_j$
in $\mathbb R^d$ attain $Q_d(A)$, then for every integer $n\ge1$,
\[
  \left|\sum_{i,j}a_{ij} Z_n(x_i\cdot y_j)\right|\le Q_d(A).
\]
\end{lemma}
\begin{proof}
Set $\lambda_i=\sum_j a_{ij}x_i\cdot y_j$ and
$\mu_j=\sum_i a_{ij}x_i\cdot y_j$. Choose tangent vectors
$u_i\perp x_i$ and $v_j\perp y_j$. Normalize $x_i+t u_i$ and
$y_j+t v_j$ to unit length and expand the score at $t=0$.
The second derivative of the score at the maximum is nonpositive. Applying
this inequality with $v_j$ and with $-v_j$ gives
\[
 2\left|\sum_{i,j}a_{ij}u_i\cdot v_j\right|
 \le\sum_i\lambda_i\|u_i\|^2+\sum_j\mu_j\|v_j\|^2 .
\]
Write $z=(x_1,x_2,x_3)$ for the first three coordinates of a point
$x\in S^{d-1}$, and put $p(z)=\operatorname{Re}(z_1+\mathrm i z_2)^n$.
The field $W(x)=(z\times\nabla p(z),0,\ldots,0)$ is tangent to the sphere
and is not identically zero. Each component is harmonic and homogeneous
of degree $n$, since infinitesimal rotations commute with the Laplacian.
For a common Haar rotation $R\in\mathrm{SO}(d)$ substitute
$u_i=R^{-1}W(Rx_i)$ and $v_j=R^{-1}W(Ry_j)$.
The spherical addition formula, applied to each component as in \eqref{upper:haar}, gives the expected inner product
$c_n Z_n(x_i\cdot y_j)$, where $c_n=\int_{S^{d-1}}\|W\|^2\dd\sigma>0$.
Each expected squared norm equals $c_n$.
Averaging and using $\sum_i\lambda_i=\sum_j\mu_j=Q_d(A)$ proves the lemma.
\end{proof}

\subsection{Application to two finite mixtures of profiles}
\label{sec:last-mixtures}
For $d=3,4$, multiply the correlation of the signs after a common random
rotation by $P$, where $P=1$ for $d=3$ and $P=\pi^2/4$ for $d=4$.
Write the resulting zonal function as
\[
 L(t)=\sum_{\substack{n\ge1\\n\ {\rm odd}}}a_n Z_n(t).
\]
For every matrix $A$ and every choice of directions, the absolute score of
$L$ is at most $P Q_1(A)$. The following files in the certificate archive
define the profile and filter mixtures.

On $S^2$ use $92$ pairs of height profiles defined by the convention of
Section~\ref{upper:s2}. The profiles are in \path{rounding/precedent/majoration3/model.json}
and the probabilities in \path{rounding/certificats/weights.json}.
Apply the first, polynomial rotation filter from \eqref{upper:so3filter}
to the second response. For the other filter choose one of $34$ rational
numbers $t_j$ with probabilities $q_j$, given by \path{rounding/certificats/ring.json}.
At direction $x$, choose a uniform point $y$ with $x\cdot y=t_j$ and
average the response there. At $t_j=\pm1$ use $y=\pm x$.
This average has absolute value at most one, so randomization yields a
sign with the prescribed mean. The addition formula gives the multiplier
$\sum_j q_j Z_n(t_j)$, with $Z_n$ the Legendre polynomial.
On $S^3$ use the profiles $f_h,g_h$ of Section~\ref{upper:s3}.
The table in \path{rounding/precedent/majoration4/model.json} specifies $31$ pairs $(f_h,g_h)$
and the additional pair $(f_1,g_{20})$, with indices starting at zero.
Apply the polynomial filter and the thirteen class averages of
\eqref{upper:su2filter} with the probabilities and class parameters in the
\texttt{mix.json} file in the same directory.

For either sphere, let $v_n$ be the product of the two filter multipliers,
and let $p_i$ be the probability of choosing the pair $(f_i,g_i)$.
Equation~\eqref{upper:haar} gives
\[
 a_n=P v_n\sum_i p_i\langle \Pi_n f_i,\Pi_n g_i\rangle,\qquad
 e_n=\frac P2\sum_i p_i
        (\|\Pi_n f_i\|_2^2+\|\Pi_n g_i\|_2^2).
\]
The projections use probability surface measure. Parseval gives
$\sum_n e_n=P$, and Cauchy--Schwarz gives $|a_n|\le |v_n|e_n$.
Appendix~\ref{app:projection} describes the integration over each
profile cell. For the mixed pair on $S^3$, multiply the first
projection coefficient from profile $1$ by the second from profile
$20$ in each harmonic coordinate, and use the half-sum of their
squares for the energy. The interval computations give
$\ell_n\le a_n\le h_n$ and lower bounds $e_n^-$ for $e_n$
through odd degree $N=439$ on $S^2$ and $N=383$ on $S^3$.
For the remaining degrees use
\[
 \sum_{n>N}|a_n|\le T,\qquad
 T=\Big(P-\sum_{n\le N}e_n^-\Big)\max_{n>N,\ n\ {\rm odd}}|v_n|.
\]
Only odd degrees up to $7999$ and $3199$, respectively, can occur.
In the certificate the upper endpoint for $P$ is used in the tail bound.
The multiplier at a rational $t$ on $S^2$ may be computed by the
three-term Legendre recurrence rounded down at mesh $10^{-22}$.
To justify the rounding error, write $Z_k(t)=P_k(t)$ temporarily.
A local additive error $\delta_j$ at degree $j\ge1$ propagates to degree
$n\ge j$ as
$\delta_j\sum_{k=0}^{n-j}\frac{j}{j+k}P_k(t)P_{n-j-k}(t)$.
Indeed the generating function of this propagated error is
$j\delta_j(1-2tz+z^2)^{-1/2}
 \int_0^z s^{j-1}(1-2ts+s^2)^{-1/2}\,ds$,
as follows by summing the three-term recurrence.
Since $|P_k(t)|\le1$, summation over $j$ bounds the error at degree
$n$ by $n(n+1)10^{-22}/2$. On $S^3$ the character recurrence and its
error estimate follow from the Chebyshev recurrence as in
Section~\ref{upper:s2}.

In dimension three put $F=0$ and $\rho=0$. In dimension four add to $L$ a
correction $\rho F$, where $\rho=10^{-4}$ and
$F=\sum_{1\le n\le383,\ n\ {\rm odd}} b_n Z_n$. Set $b_1=3$.
For $n\ge3$, round $-(\ell_n+h_n)/(2\rho)$ to the nearest multiple
of $(n+1)10^{-14}$, rounding ties to an even integer multiple.
We next bound the score of $F$ uniformly for all matrices.
For any zonal expansion $G=\sum_n g_n Z_n$, put
$\|G\|_{\mathcal A}=\sum_n|g_n|$. Each $Z_n(x\cdot y)$ is positive
definite by the addition formula. Products $Z_iZ_j$ are again
positive definite by tensoring their vector realizations. Their
zonal coefficients are nonnegative by orthogonal projection,
and sum to one by evaluation at $1$. Thus
$\|GH\|_{\mathcal A}\le\|G\|_{\mathcal A}\|H\|_{\mathcal A}$.
For $\tau=266903011/10^9$ the certificate gives
\[
  \tau\|F\|_{\mathcal A}<3/2,\qquad
  \|\sin(\tau F)\|_{\mathcal A}\le 0.999999997635729935 .
\]
To verify the second bound, write
$Z_n(\cos\theta)=(z^{-n}+z^{2-n}+\cdots+z^n)/(n+1)$ with
$z=\exp(\mathrm i\theta)$. Use rational Laurent convolutions to compute the sum $D_7$ of the first
four nonzero Taylor terms of $\sin(\tau F)$. If $v_k$ is the coefficient of
$z^k$ in $D_7$, the coefficient of $Z_k$ in $D_7$ is $(k+1)(v_k-v_{k+2})$, with $v_j=0$ beyond the degree.
Sum the absolute values of these coefficients and add
$s^9/[9!(1-s^2/110)]$, where $s=\tau\|F\|_{\mathcal A}$,
to bound the Taylor remainder by submultiplicativity.
The Gaussian sign construction of Section~\ref{upper:costs} applied
to $\sin(\tau F)$ now realizes $(2\tau/\pi)F$ as a sign correlation:
the absolute coefficients sum to at most one and
$\tau\|F\|_\infty<\pi/2$. Consequently $\rho F$ contributes at most
$B Q_1(A)$ to the absolute score, with $B=\rho\pi/(2\tau)$.
In dimension three put $B=0$.

For odd $3\le n\le N$ let $E$ be the sum of
$\max(|\ell_n+\rho b_n|,|h_n+\rho b_n|)$, setting $\rho b_n=0$
in dimension three. On directions attaining $Q_d(A)$,
Lemma~\ref{lem:optimal-harmonics} bounds the combined absolute
contribution of these residual coefficients and of degrees above $N$
by $(E+T)Q_d(A)$. The coefficient of $Z_1(t)=t$ in the corrected
kernel equals $a_1+3\rho$. The absolute score of $L+\rho F$ is at most
$(P+B)Q_1(A)$. Thus
\[
  (\ell_1+3\rho-E-T)Q_d(A)\le(P+B)Q_1(A).
\]
The entries in the following table are scaled by $10^{22}$. Each
lower endpoint is rounded down and each upper endpoint is rounded up.
\begin{center}
\begin{tabular}{lrr}
\hline
Quantity & Order three & Order four\\
\hline
Lower bound for $10^{22}\ell_1$ & $6919419162069766342145$ & $16244732386428635624191$\\
Upper bound for $10^{22}E$ & $14625687987090934$ & $13450377808507490$\\
Upper bound for $10^{22}T$ & $22391277185609269$ & $102847152124336616$\\
\hline
\end{tabular}
\end{center}
The two denominators $\ell_1+3\rho-E-T$ are positive. Substituting
these endpoints and $\pi<3.141592653589794$ proves
\begin{equation}\label{eq:last-upper}
 \KG(3)\le1.4452157418528,\qquad \KG(4)\le1.5189856861370 .
\end{equation}
The program \path{rounding/verify_v10_harmonic.py} reproduces the table,
the Gaussian norm test, and the final divisions by integer and rational
arithmetic.

\section{An obstruction for kernels of degree at most five on the two-sphere}
\label{sec:degree-five}

Let $\sigma$ be the uniform probability measure on $S^2$. For a real polynomial
$k$, let $T_kg(x)=\int_{S^2}k(x\cdot y)g(y)\,d\sigma(y)$ and set
\[
 C(k)=\sup_{f,g}\bigl|\langle f,T_kg\rangle_{L^2(\sigma)}\bigr|,
\]
where $f,g:S^2\to\{-1,1\}$ range over all measurable sign functions.
For every nonzero odd polynomial $k$ of degree at most five, the absolute
vector score divided by $C(k)$ is less than $1.439399$ for every vector
assignment. The ceiling $1.439399$ lies below the matrix lower bound
$1.44063581809$ from Proposition~\ref{strongthree:matrix}.

\begin{proposition}\label{degree-five:obstruction}
Suppose that $k$ is a nonzero odd polynomial of degree at most five.
For every real separable Hilbert space and all measurable maps $U,V$
from $S^2$ to its unit sphere,
\[
 \left|\int_{S^2}\int_{S^2} k(x\cdot y)\langle U(x),V(y)\rangle\,
                 d\sigma(x)\,d\sigma(y)\right|
 \leq \frac{10^9}{694734788}\,C(k)<1.439399\,C(k).
\]
\end{proposition}

\begin{proof}
Write $D=\{1,3,5\}$ and let $\Pi_\ell$ denote orthogonal projection
onto the spherical harmonics of degree $\ell$. By the Funk--Hecke
formula,
\[
 T_k=\sum_{\ell\in D}\lambda_\ell\Pi_\ell,\qquad
 \lambda_\ell=\tfrac12\int_{-1}^1 k(t)P_\ell(t)\,dt,\qquad P_\ell(1)=1.
\]
Put $L=\max_{\ell\in D}|\lambda_\ell|=\|T_k\|_{2\to2}>0$.
Let $U_i,V_i$ be the coordinate functions of $U,V$ in an orthonormal
basis of the Hilbert space. Since both maps have unit norm pointwise
and $\sigma$ has mass one, the vector score has absolute value at most
\[
 \sum_i|\langle U_i,T_kV_i\rangle|
 \leq L\Big(\sum_i\|U_i\|_2^2\Big)^{1/2}
       \Big(\sum_i\|V_i\|_2^2\Big)^{1/2}=L .
\]
Choose $j\in D$ with $|\lambda_j|=L$ and replace $k$ by $-k$ if
necessary so that $\lambda_j=L$. For a pair of signs put
$a_\ell(f,g)=\langle\Pi_\ell f,\Pi_\ell g\rangle$. If
$\bar a_\ell$ is a convex average over sign pairs with the same weights
in each degree, then
\[
 C(k)\ \geq\ \sum_{\ell\in D}\lambda_\ell\bar a_\ell
 \ \geq\ L\left(\bar a_j-\sum_{\ell\in D\setminus\{j\}}|\bar a_\ell|\right).
\]
For each $j$, the baseline file \path{degree_five/signes_degre_cinq.json} specifies three
pairs of sign functions. The table gives their weights $w_1,w_2,w_3$
and a lower bound for the margin of the weighted average.
\[
\begin{array}{c|rrr|r}
 j&w_1\,10^8&w_2\,10^8&w_3\,10^8&
 10^9\bigl(\bar a_j-\sum_{\ell\ne j}|\bar a_\ell|\bigr)\ \geq\\ \hline
 1&51122076&16554215&32323709&694734788\\
 3&79295381&57123&20647496&694852381\\
 5&95769063&3908279&322658&706230912
\end{array}
\]
Each sign function is constant on $96\times128$ cells indexed by
integers $-48\le r<48$ and $0\le s<128$. In cell $(r,s)$ the height $z$
ranges from $r/48$ to $(r+1)/48$, and the azimuth ranges over an arc
of width $2\pi/128$ centered at $2\pi s/128$. For $0\le m\le\ell$
the integral of the normalized spherical harmonic $Y_{\ell m}$ over
this cell with respect to $\sigma$ is
\[
 \frac{e^{2\pi i m s/128}}{256}\,
 \frac{\sin(m\pi/128)}{m\pi/128}
 \sqrt{\frac{(2\ell+1)(\ell-m)!}{(\ell+m)!}}\,
 \int_{r/48}^{(r+1)/48}P_\ell^m(z)\,dz ,
\]
where the sine quotient equals one at $m=0$ and $P_\ell^m$ is the
associated Legendre function. To compute the coefficient
$\int f\overline{Y_{\ell m}}\,d\sigma$, multiply the conjugate of
each cell integral by the value of $f$ on that cell and sum. In the real
inner products $a_\ell$, the terms for $m$ and $-m$ combine to twice
the real part of the positive-$m$ term. The baseline program \path{degree_five/verifie_degre_cinq.py} encloses
the integrals and the resulting margins with outward-rounded rational
intervals. Taking the smallest entry in the last column gives
$C(k)\geq (694734788/10^9)L$, as claimed.
\end{proof}

\section{Matrices with at most five column directions}\label{five:section}

For integers $d,s\ge1$, let $K_{d,s}$ be the supremum of $Q_d(A)/Q_1(A)$ over nonzero real matrices with $s$ columns and any finite number of rows. Appending zero columns gives the same supremum if at most $s$ columns are allowed.

Li~\cite{Li} proved that the maximum ratio of the quantum to the classical
score is $\sqrt2$ for correlation Bell inequalities with two to four
measurement settings on each side. For four columns, the following
proposition permits any number of rows $m\ge2$ and characterizes the
column vectors for which equality is possible.

\begin{proposition}\label{five:four}
Fix integers $d,m\ge2$. The maximum of $Q_d(A)/Q_1(A)$ over nonzero
real $m\times4$ matrices is $\sqrt2$. For prescribed column vectors
$y_1,\ldots,y_4\in S^{d-1}$, the supremum of $S_A(x,y)/Q_1(A)$ over
these matrices and all choices of row vectors
$x_1,\ldots,x_m\in S^{d-1}$ equals $\sqrt2$ if and only if two of
the $y_j$ are orthogonal.
\end{proposition}

\begin{proof}
Fix unit vectors $y_1,\ldots,y_4$ and put $\rho_{ij}=\langle y_i,y_j\rangle$.
Give $b\in\{-1,1\}^4$ the probability
\[
 p(b)=\frac{1}{64}\left\|\sum_{j=1}^4 b_jy_j\right\|^2
     =\frac{1}{16}\left(1+\frac12\sum_{i<j}\rho_{ij}b_ib_j\right).
\]
Orthogonality of the sign products under the uniform measure gives $\sum_b p(b)=1$, $\mathbb E_p b_i b_j=\rho_{ij}/2$ for $i\ne j$, and $\mathbb E_p b_1b_2b_3b_4=0$. We claim that every row $a\in\mathbb R^4$ satisfies
\begin{equation}\label{five:fourrow}
 \left\|\sum_j a_j y_j\right\|\le\sqrt2\,\mathbb E_p|a\cdot b|.
\end{equation}
The hyperplanes $a\cdot b=0$ divide $\mathbb R^4$ into polyhedral
cones. On each closed cone the right side is linear, and the left side
is subadditive and positively homogeneous. The cones are pointed because
the normals span $\mathbb R^4$, so every vector in a cone is a nonnegative combination of generators of
its extreme rays. Subadditivity reduces \eqref{five:fourrow} to these generators.
A vector on such a ray is orthogonal to three independent sign normals.
Change coordinate signs so that the first normal is $(1,1,1,1)$, and
write the three normals as the rows of a $3\times4$ matrix. Each column
has the form $(1,e,f)^{\mathsf T}$ with $e,f\in\{-1,1\}$. If columns
$i$ and $j$ coincide, then $e_i-e_j$ spans the kernel. Otherwise the
four pairs $(e,f)$ form a square. The sum of one pair of opposite
columns equals the sum of the other pair, so a sign vector spans the
kernel. Reversing the coordinate sign changes shows that each ray has a
generator of the form $\pm(e_i\pm e_j)$ or a sign vector.

For $a=e_i\pm e_j$ set $t=\pm\rho_{ij}$. The comparison in \eqref{five:fourrow}, divided by $\sqrt2$, is $\sqrt{1+t}\le 1+t/2$. For a sign vector $a$ let $L=\|\sum_j a_j y_j\|$ and $z_j=a_jb_j$. The identity
\[
 \left|\sum_j z_j\right|=\frac32+\frac12\sum_{i<j}z_i z_j
                             -\frac12 z_1z_2z_3z_4
\]
gives $\mathbb E_p|a\cdot b|=1+L^2/8$. Subtracting $L/\sqrt2$ leaves $(L-2\sqrt2)^2/8$. This proves \eqref{five:fourrow}. Summing over the rows and using
$\sum_i|a_i\cdot b|\le Q_1(A)$ for every $b$ gives
$S_A(x,y)\le\sqrt2\,Q_1(A)$ for every choice of row vectors $x_i$.
If $y_i\perp y_j$, take $e_i+e_j$ and $e_i-e_j$ as the first two
rows and set all other rows to zero. The unit row vectors in the
directions of $y_i+y_j$ and $y_i-y_j$ give a score of $2\sqrt2$.
The sign optimum is $2$ because $|b_i+b_j|+|b_i-b_j|=2$ for every $b$.

For the converse, suppose that no two column vectors are orthogonal. The inequalities for $e_i\pm e_j$ are then strict, since
$\sqrt{1+t}<1+t/2$ for $t\ne0$. If $p(b)=0$ for some $b$, change
the signs of the $y_j$ by this $b$ and relabel the other sign choices.
We then have $\sum_jy_j=0$. Every signed sum is, up to sign, zero,
$2y_i$, or $2(y_i+y_j)$. The last has squared norm $8(1+\rho_{ij})$,
so none has norm $2\sqrt2$ under our assumption. Thus
\eqref{five:fourrow} is also strict on the sign-vector rays.

If $p$ is everywhere positive, let $u$ be the uniform distribution
and put $p_\varepsilon=(1+\varepsilon)p-\varepsilon u$. This is a
probability distribution for sufficiently small $\varepsilon>0$.
On a sign-vector ray giving equality, $L=2\sqrt2$. The expectations
of $|a\cdot b|$ under $p$ and $u$ equal $2$ and $3/2$, respectively.
Consequently $\mathbb E_{p_\varepsilon}|a\cdot b|=2+\varepsilon/2>2$. All previously strict inequalities persist for
sufficiently small $\varepsilon$ because there are only finitely many
rays. In both cases finiteness now gives a common constant strictly
below $\sqrt2$ on all rays of nonzero vector score. The cone argument
extends this bound to every row.
\end{proof}

The probability used for four columns illustrates a difficulty with five.
For five unit vectors $y_j$, the analogous probability on
$b\in\{-1,1\}^5$ is $p_5(b)=\|\sum_j b_j y_j\|^2/160$.
Expanding the square gives
$\mathbb E_{p_5} b_1 b_2=2\langle y_1,y_2\rangle/5$.
Choose $\langle y_1,y_2\rangle=1/2$. For the row $e_1+e_2$, the
vector score is $\|y_1+y_2\|=\sqrt3$, while
$\mathbb E_{p_5}|b_1+b_2|=1+\mathbb E_{p_5} b_1b_2=6/5$.
Thus a five-column analogue of \eqref{five:fourrow} with the distribution $p_5$ would require a constant at least $5\sqrt3/6\approx1.44338$.
To obtain the smaller bound $1.43933537526$ below, we choose weights
that are affine functions of the entries of the Gram matrix
$G=(\langle y_i,y_j\rangle)_{i,j=1}^5$ on each of the 17 domains in
Table~\ref{five:certs}. The domains are determined by which signed sums
have the three smallest energies $\|\sum_j b_jy_j\|^2$ and, in five
of the seven cases up to symmetry, by the interval containing the
smallest energy.

\begin{proposition}\label{five:bound}
For every $d\ge1$,
\[
 K_{d,5}\le U_5,\qquad
 U_5=\frac{71\,966\,768\,763}{50\,000\,000\,000}=1.43933537526.
\]
If a vector assignment for a matrix $A$ has score greater than $U_5 Q_1(A)$, then each of the two vector families determines at least six distinct lines through the origin.
\end{proposition}

\begin{proof}
Fix the five unit column vectors $y_1,\ldots,y_5$ and their Gram matrix $G$. Set $N_G(a)=\sqrt{a^{\mathsf T}Ga}$ for $a\in\mathbb R^5$. Optimizing each row vector separately gives the score $\sum_i N_G(a_i)$, where $a_i$ is the $i$th row of $A$, viewed as a column vector. Optimizing the row signs for each fixed column signing gives
\[
 Q_1(A)=\max_{b\in\mathcal B}\sum_i|a_i\cdot b|,
 \qquad
 \mathcal B=\{(1,b_2,b_3,b_4,b_5): b_j\in\{-1,1\}\}.
\]
For each $G$ we shall construct nonnegative weights $p_b$ satisfying
\begin{equation}\label{five:domination}
 N_G(a)\le\sum_{b\in\mathcal B}p_b|a\cdot b|\quad(a\in\mathbb R^5),
 \qquad \sum_{b\in\mathcal B}p_b\le U_5.
\end{equation}
Indeed, summing the first inequality over rows bounds their optimized
score by $\sum_b p_b\sum_i|a_i\cdot b|\le U_5 Q_1(A)$. Maximization over the column vectors then gives $Q_d(A)\le U_5 Q_1(A)$.

\emph{Extreme rays for the coefficient rows.}
The $16$ hyperplanes $a\cdot b=0$, $b\in\mathcal B$, determine closed polyhedral cones whose union is $\mathbb R^5$ and whose interiors are disjoint.
The cones are pointed because their normals span $\mathbb R^5$.
Each extreme ray lies in four hyperplanes with independent normals.
To enumerate the directions, form the $4\times5$ matrix of each four-element subset of $\mathcal B$ and take its vector of signed $4\times4$ minors.
Discard zero vectors, divide the others by the greatest common divisor of their entries, choose the sign making the first nonzero entry positive, and remove duplicates.
The $\binom{16}{4}=1820$ subsets give a set $\mathcal R$ of 140 vectors.
The sorted absolute entries are $(0,0,0,1,1)$ for 20 of them, $(0,1,1,1,1)$ for 40, and $(1,1,1,1,2)$ for 80.
On each cone the right side of the first inequality in \eqref{five:domination} is linear, while $N_G$ is subadditive and positively homogeneous.
Checking the inequality on $\mathcal R$ therefore suffices, including on cone boundaries.

For fixed $G$, strong linear programming duality identifies the smallest sum of admissible weights in \eqref{five:domination}, before imposing the upper bound $U_5$, with
\begin{equation}\label{five:dual}
 \max_{\lambda_r\ge0}
 \left\{\sum_{r\in\mathcal R}\lambda_r N_G(r):
        \sum_{r\in\mathcal R}\lambda_r|r\cdot b|\le1
        \text{ for every }b\in\mathcal B\right\}.
\end{equation}
The primal problem is feasible by choosing all weights sufficiently large. The dual feasible set is bounded, since each $r\in\mathcal R$ has a nonzero product with some $b\in\mathcal B$. At a vertex, the columns $(|r\cdot b|)_{b\in\mathcal B}$ indexed by the
positive $\lambda_r$ must be linearly independent. Otherwise a sufficiently
small perturbation in either direction along a linear dependence preserves
feasibility. An optimal vertex therefore has at most 16 positive
coordinates. Take the corresponding $\lambda_r r$ as the rows of $A$.
The constraints in \eqref{five:dual} give $Q_1(A)\le1$, and the maximizing
row vectors give the objective value in \eqref{five:dual} for the prescribed
column vectors. Consequently $K_{d,5}$ is exactly the maximum of \eqref{five:dual} over positive semidefinite $G$ with diagonal one and rank at most $d$. This maximum exists because that set is compact and \eqref{five:dual} is the maximum of finitely many continuous vertex objectives.

\emph{The Gram matrices.}
Number the signs in $\mathcal B$ from 0 to 15 in lexicographic order, with $-1<1$.
Write $b_j$ for the sign vector with index $j$ and $E_j=b_j^{\mathsf T}Gb_j$.
Changing the signs of the column vectors permits us to choose $b_{15}=(1,1,1,1,1)$ at a minimum of the energies.
Then $0\le E_{15}\le5$, since the mean of the 16 energies is $\operatorname{tr}G=5$.
Order the other energies in nondecreasing order, choosing any order at ties.
Coordinate permutations act on $\mathcal B$ by permuting coordinates and, when needed, reversing all signs to restore the positive first coordinate.
Move the second sign to the smallest index in the orbit of that sign under coordinate permutations.
Among permutations fixing that representative, choose one that moves the third sign to the smallest index in the resulting orbit.
This gives the seven pairs $(j,k)$ displayed in Table~\ref{five:certs}.
The domain for $(j,k)$ satisfies $E_{15}\le E_j\le E_k$ and $E_k\le E_i$ for $i\notin\{15,j,k\}$.
The use of weak inequalities includes every ordering at a tie.

\begin{table}[htbp]\centering
\caption{Upper bounds for the sum of the 16 weights. The pair gives the indices of the second and third signs after a minimizing sign has been placed at index 15. The column headings give the interval containing $E_{15}$. Each decimal is exact.}\label{five:certs}
\begin{tabular}{c@{\qquad}ccc}
\hline
$(j,k)$ & $[0,5/4]$ & $[5/4,5/2]$ & $[5/2,5]$\\
\hline
$(0,1)$ & \multicolumn{3}{c}{$1.43731362415$ throughout $[0,5]$}\\
$(0,3)$ & $1.43926874538$ & $1.43933537526$ & $1.42304609687$\\
$(0,7)$ & $1.43749918176$ & $1.43645408094$ & $1.42355998840$\\
$(1,0)$ & \multicolumn{3}{c}{$1.43911851350$ throughout $[0,5]$}\\
$(1,2)$ & $1.43724075456$ & $1.43811974776$ & $1.42296121378$\\
$(1,3)$ & $1.43887557586$ & $1.43807725081$ & $1.42304609683$\\
$(1,7)$ & $1.43900839951$ & $1.43933537524$ & $1.42304609679$\\
\hline
\end{tabular}
\end{table}

\emph{The rational certificates.}
For each of the 17 domains in Table~\ref{five:certs}, a JSON file in the
baseline subdirectory \path{cinq_colonnes/} specifies 16 affine forms $p_b$ in
the ten entries $G_{ij}$ with $i<j$. The program \texttt{verifier\_cinq.py} in
that directory checks all 17 files.
Their coefficients have common denominator $10^{11}$.
We describe the rational tests defining the certificate.
For a weight test the target affine form is $p_b$.
For a row test at $r\in\mathcal R$ the target is
\[
 \sum_{b\in\mathcal B}p_b|r\cdot b|
       -\sum_t\omega_t\frac{r^{\mathsf T}Gr+t^2}{2t},
 \qquad t\in\mathbb Q_{>0},\quad \omega_t\ge0,\quad\sum_t\omega_t=1.
\]
For each $t>0$, expanding $(N_G(r)-t)^2\ge0$ gives
$(r^{\mathsf T}Gr+t^2)/(2t)\ge N_G(r)$. Thus nonnegativity of the
displayed affine form implies the first inequality of
\eqref{five:domination} at $a=r$.

For each weight test and each row test, the certificate expresses the target affine form as a nonnegative rational combination of known nonnegative affine forms, plus a remainder $a_0+\sum_{i<j}a_{ij}G_{ij}$ satisfying $a_0\ge\sum_{i<j}|a_{ij}|$.
The available forms are the constant one, $q^{\mathsf T}Gq$ for $q\in\{-2,-1,0,1,2\}^5$, energy differences prescribed by the ordering, and the two differences specifying the interval for $E_{15}$ when a subdivision is used.
Each may be divided by a positive common factor and averaged over permutations that preserve the domain and the test.
The remainder is nonnegative because $|G_{ij}|\le1$.
Equivariance of the weight forms under the domain's permutation group extends the listed identities to every sign and row direction.
Finally, $|G_{ij}|\le1$ bounds the total weight
$\sum_b p_b=c_0+\sum_{i<j}c_{ij}G_{ij}$ by
$c_0+\sum_{i<j}|c_{ij}|$. Evaluating this upper bound on the 17 domains gives Table~\ref{five:certs}.
The largest entry equals $U_5$, which proves the total-weight inequality in \eqref{five:domination}.

If an assignment uses at most five distinct lines among its column vectors, change column signs to align all vectors on each such line and add the columns in each group.
This operation preserves the assigned vector score.
Each sign assignment for the grouped columns lifts to one for the original matrix, so the sign optimum of the grouped matrix is at most $Q_1(A)$.
Appending zero columns if necessary and applying the bound just proved gives a score at most $U_5Q_1(A)$.
Transposition gives the same conclusion for the row vectors.
\end{proof}

By Theorem~\ref{thm:main}, both $\KG(3)$ and $\KG(4)$ exceed
$1.44>U_5$. Thus a sequence of vector assignments whose scores divided by
the respective sign optima tend to either constant must eventually use
at least six distinct lines on each side.

Appending a fifth zero column to the two-row example in Proposition~\ref{five:four} gives $K_{d,5}\ge\sqrt2$ for $d\ge2$. Krivine's equality $\KG(2)=\sqrt2$ \cite{Krivine} gives the matching
upper bound for $K_{2,5}$. For $d\ge5$ one has $K_{d,5}=K_{5,5}$,
since \eqref{five:dual} depends only on the Gram matrix of five column
vectors, whose rank is at most five. Numerical searches for the largest
value of \eqref{five:dual} over Gram matrices of rank at most three,
four and five suggest $K_{5,5}=\sqrt2$. The certified interval is
$\sqrt2\le K_{5,5}\le1.43933537526$. Equality at the lower endpoint
would give $K_{d,5}=\sqrt2$ for every $d\ge2$ by monotonicity in $d$.

\section{Further questions}\label{sec:questions}
For $d\ge5$, does $\Cc_c=L_c$ hold on the entire interval
$0\le c\le c_d$, as proposed in \cite[Conjecture~1]{BV}? The bound
$80/(9\pi^2)$ in Lemma~\ref{lem:circle} holds in every dimension
$n\ge2$. The estimate on opposite half-meridians would also have to
control the higher-dimensional equatorial moments.

In dimension four, what is the exact sign optimum $\Cc_c$ at the
parameters used for the lower bounds, for example $c=7\,000/5\,211$?
As $c$ varies, does the
identity assignment for $t-ct^3$ give
$\sup_{c\ge0,\,V_c>0}V_c/\Cc_c=\KG(4)$?
Corollary~\ref{lowerfour:finite-improved} gives a finite integer matrix of rank
at most twenty by a rotation average and a rational approximation.
Can one specify the entries of such a matrix and verify
$Q_4(A)>3Q_1(A)/2$ for that choice?

In dimension three, Bhattiprolu and Hein\"avaara conjecture that
$\KG(3)=1/\log 2=1.4426950408\ldots$ \cite[Sec.~3.15]{Hei}.
The analytic supplement \cite{MarseilleTeamMaths} defines the operator $T$ on $S^2$ with
principal-value kernel $1/(x\cdot y)$ and probability surface measure. For a fixed
axis, $\|Tg\|_1\le\log 2$ whenever $g:S^2\to[-1,1]$ depends on height alone or
on longitude alone \cite[Theorem~2.1]{Nicolas}. The same estimate holds for every
$g$ with $\|g\|_\infty\le1$ in the span of at most five hemisphere signs, with
arbitrary pole directions \cite[Theorem~3.2]{Nicolas}. For the alternating
half-sum of four distinct hemisphere signs whose poles follow the cyclic order on
the conic of directions proportional to $(\cos s,2^{-1/2}\sin s,1)$, the
supremum is $\log(1+1/\sqrt2)$ \cite[Theorem~6.1]{Nicolas}.

Does $\|Tg\|_1\le\log 2$ hold for every measurable response $g:S^2\to[-1,1]$?
An affirmative answer would give $\KG(3)\ge1/\log 2$
\cite[Proposition~1.1]{Nicolas}. Under the same hypothesis, the equality $\KG(3)=1/\log 2$
holds if and only if there is a probability law on sign pairs $(f,g)$ with the
following properties \cite[Theorem~7.2]{Nicolas}. The pairing $\langle f,Tg\rangle$
equals $\log 2$ almost surely. If $\Pi_n$ denotes projection onto the degree-$n$
spherical harmonics, the mean of $\langle f,\Pi_n g\rangle$ equals $\log 2$
for $n=1$ and zero for every other degree.

\appendix
\section{Integration and error bounds for the spherical projections}
\label{app:projection}

The estimates in Section~\ref{upper:table} use intervals for the
harmonic coefficients of the sign functions on $S^2$ and $S^3$.
We derive these intervals in the normalizations of
Sections~\ref{upper:s2} and~\ref{upper:s3}.

\subsection{Projection intervals on the two-sphere}\label{upper:s2integrals}
Fix an odd degree $1\le n\le439$ and use the associated Legendre
functions with the Condon--Shortley phase. For $0\le m\le n$, set
\[
 N_{nm}=\sqrt{\frac{(2n+1)(n-m)!}{(n+m)!}},\qquad
 I_{nm}(h)=N_{nm}\int_h^1P_n^m(z)\,dz .
\]
Then $Y_{nm}=N_{nm}P_n^m(z)e^{im\phi}$, together with the complex
conjugates for $m>0$, gives an orthonormal basis of the complex
degree-$n$ harmonics for probability surface measure $\sigma$.
For either response $s_p$ ($s=f$ or $g$) of pair $p$, integration over
the $N=1024$ sectors gives the coefficient
$F^s_{pnm}=\int_{S^2} s_p\,\overline{Y_{nm}}\,d\sigma$ as
\[
 F^s_{pnm}
 =\frac{d_m}{N}\sum_{j=0}^{N-1}I_{nm}(h^s_{pj})e^{-im\phi_j},
 \qquad d_0=1,\quad d_m=\frac{\sin(m\pi/N)}{m\pi/N}\quad(m>0).
\]
Indeed $\operatorname{sgn}(z-h)=2{\bf1}_{z>h}-1$, and the constant
contributes nothing in positive degree. On sector $j$, the integral of
$e^{-im\phi}\,d\phi/(2\pi)$ equals $d_m e^{-im\phi_j}/N$. Thus the
inner product in $u_n$ is the sum of
$\operatorname{Re}(F^f_{pnm}\overline{F^g_{pnm}})$ over $0\le m\le n$,
with multiplicity two for $m>0$. Replacing the product by
$|F^s_{pnm}|^2$ gives the corresponding projection energy.

The integrals in this sum satisfy the following recurrences. For $h\ge0$
let $q=\sqrt{1-h^2}$ and divide $P_n^m(h)$ and
$\int_h^1P_n^m(z)\,dz$ by $(2m-1)!!$ to obtain $J_{nm}$ and $L_{nm}$
respectively, with $(-1)!!=1$. Put
$B_j=\int_{\arcsin h}^{\pi/2}\cos^j\theta\,d\theta$. Then
\[
 B_0=2\arctan\frac{q}{1+h},\qquad B_1=1-h,\qquad
 jB_j=(j-1)B_{j-2}-hq^{j-1}\quad(j\ge2).
\]
The starting values are
\begin{align*}
 J_{mm}&=(-1)^m q^m,& J_{m+1,m}&=(2m+1)hJ_{mm},\\
 L_{mm}&=(-1)^m B_{m+1},& L_{m+1,m}&=(-1)^m(2m+1)q^{m+2}/(m+2),
\end{align*}
and for $n\ge m+2$ the recurrences are
\begin{align*}
 (n-m)J_{nm}&=(2n-1)hJ_{n-1,m}-(n+m-1)J_{n-2,m},\\
 (n+1)(n-m)L_{nm}&=(2n-1)q^2J_{n-1,m}+(n-2)(n+m-1)L_{n-2,m}.
\end{align*}
The last identity follows by integrating the derivative of
$(1-z^2)P_{n-1}^m(z)$ and using the Legendre recurrence.
We recover $I_{nm}(h)=N_{nm}(2m-1)!! L_{nm}$. Parity gives
$I_{nm}(-h)=I_{nm}(0)+(-1)^{n+m}(I_{nm}(0)-I_{nm}(h))$.

The interval calculations round outward on a grid of mesh $2^{-1600}$.
Integer square root bounds the radicals. Half-angle reduction followed
by the alternating arctangent series bounds $B_0$ and $\pi$.
Half-angle formulas, cosine recurrences and quadrant symmetries enclose
the longitude factors. Let $S=2^{45}$. Before converting a factor
to a grid integer, check that its interval has width at most $1/S$.
Rounding its lower endpoint down to a multiple of $1/S$ then incurs
error at most $2/S$. Cauchy--Schwarz gives $|I_{nm}|\le2$, so a product
of an integral with a longitude sine or cosine incurs error at most
$(6+4/S)/S<7/S$. If $J$ is the sum of the $N$ integer products, the
real or imaginary component before multiplication by $d_m$ lies in
$[J-7NS,J+7NS]/(NS^2)$. Take the minimum and maximum of the four
endpoint products when multiplying two component intervals. For energy
lower bounds, use the squared distance of each interval from zero.
Multiplying by the positive interval for $d_m^2$ and summing with the
stated multiplicities gives the required inner products and energies.

\subsection{Projection intervals on the three-sphere}\label{upper:s3integrals}
Fix an odd degree $1\le n\le383$. Separation of variables gives a real
orthonormal basis on $S^3$ consisting of products
$R_{n\ell}(r)Y_{\ell m}(\xi)$, where the $Y_{\ell m}$ range over a real
orthonormal basis of degree $\ell$ on $S^2$ for probability surface
measure, $0\le\ell\le n$, and
\[
 R_{n\ell}(r)=I_{n\ell}^{-1/2}\cos^\ell r\,
 C_{n-\ell}^{\ell+1}(\sin r),\qquad
 I_{n\ell}=\frac{(n+\ell+1)!}
 {2^{2\ell}(n-\ell)!(n+1)(\ell!)^2}.
\]
Here $C_j^\lambda$ is the Gegenbauer polynomial. The normalization is
with respect to $\gamma\cos^2r\,dr$ and follows by setting $z=\sin r$ in
Gegenbauer orthogonality. Write the angular functions as
$N_{\ell m}P_\ell^m(\sin\theta)v_m(\phi)$, where $0\le m\le\ell$ and
$v_m(\phi)$ is $\cos(m\phi)$ or, for $m>0$, $\sin(m\phi)$. Here
$N_{\ell m}^2=(2-{\bf1}_{m=0})(2\ell+1)(\ell-m)!/(\ell+m)!$.
Under the coordinate reflections of $\xi$, $s_h$ is invariant and
$u_h$ changes sign at each reflection. Both are invariant under exchange
of the last two coordinates. These symmetries leave only even $\ell$ and cosine factors with
$m\equiv0\pmod4$ in the expansion of $s_h$. In the expansion of $u_h$,
the surviving terms have odd $\ell$ and sine factors with $m\equiv2\pmod4$.

Index the cell endpoints by $\theta_i,\phi_j$ and set
$\beta_k=\pi k/4096$. For an allowed mode let
\begin{align*}
 T_i&=\int_{\theta_i}^{\theta_{i+1}}N_{\ell m}P_\ell^m(\sin\theta)
                      \cos\theta\,d\theta,&
 V_j&=\frac4\pi\int_{\phi_j}^{\phi_{j+1}}v_m(\phi)\,d\phi,\\
 B_{n\ell}(k)&=
 \begin{cases}
 2\int_{\beta_k}^{\pi/2}R_{n\ell}(r)\cos^2r\,dr,&\ell\text{ even},\\
 2\int_0^{\beta_k}R_{n\ell}(r)\cos^2r\,dr,&\ell\text{ odd}.
 \end{cases}
\end{align*}
The radial factor has parity $(-1)^{n-\ell}$. On an allowed mode the
projection coefficient of $s_h$ for even $\ell$, or of $u_h$ for odd
$\ell$, equals $\gamma H_{n\ell m}(h)$. Integration on the folded cells
gives
\[
 H_{n\ell m}(h)=\sum_{ij}T_i V_j B_{n\ell}(|h_{ij}|)\sigma_{ij},
 \qquad \sigma_{ij}=
 \begin{cases}1,&\ell\text{ even},\\
 \operatorname{sgn}(h_{ij}),&\ell\text{ odd}.\end{cases}
\]
The choice of sign at $h_{ij}=0$ has no effect for odd $\ell$, since
$B_{n\ell}(0)=0$ in that case. Summing over the allowed modes gives
$c_n=\sum_h\mu_h\sum_{\ell,m}(-1)^\ell H_{n\ell m}(h)^2$.
Omitting $(-1)^\ell$ gives $e_n$.

For an explicit primitive put $v=e^{i(\pi/2-r)}$ and expand
\[
 C_j^\lambda(\sin r)=\sum_{t=0}^j
 \frac{(\lambda)_t(\lambda)_{j-t}}{t!(j-t)!}v^{2t-j},
 \qquad \cos^A r=\frac{(v-v^{-1})^A}{(2i)^A},
\]
where $(\lambda)_t$ is the rising factorial. For $B_{n\ell}$ multiply
these polynomials with $(j,\lambda,A)=(n-\ell,\ell+1,\ell+2)$ and
prefactor $2/\sqrt{I_{n\ell}}$. For $T_i$ use the same expansion
in $\theta$ with $(j,\lambda,A)=(\ell-m,m+\tfrac12,m+1)$ and
prefactor $N_{\ell m}(2m)!/(2^m m!)$, by the associated Legendre
derivative formula for even $m$. No constant term occurs. In the
radial case $j+A=n+2$ is odd. In the angular case $A=m+1$ is odd
and the Laurent polynomial is antisymmetric under $v\mapsto v^{-1}$.
Pair conjugate terms and integrate each trigonometric mode by dividing
by its positive frequency. Each resulting real coefficient is a
rational multiple of a square root of a rational number.

For completeness, we give the absolute error used in each scaled
coefficient $H_{n\ell m}$. Write $S_*=2^{52}$. Each Fourier coefficient
of a primitive is rounded to a multiple of $1/S_*$ by integer square
root and division. The sine table at multiples of $\pi/4096$ has
absolute error at most $2/S_*$. To construct the sine table, use Machin's formula with
110 terms in each alternating arctangent expansion and Taylor bounds
for the initial rotation through $\pi/4096$. Successive complex
multiplications on the $10^{-65}$ grid each incur error below
$10\cdot10^{-65}$ and the rounded multiplier has norm at most
$1+10\cdot10^{-65}$. The error after at most 2048 steps is less than
$20\cdot2048\cdot10^{-65}<1/S_*$. Rounding to the final grid contributes
at most $1/S_*$, and symmetries give the other quadrants.

By the addition formula on $S^2$ the squared angular basis functions
of degree $\ell$ sum to $2\ell+1$. In particular,
$|N_{\ell m}P_\ell^m|\le\sqrt{2\ell+1}$, by taking a longitude at which
$|v_m|=1$. The sum of squares of the product modes at fixed $\ell$
is $(2\ell+1)R_{n\ell}^2$, bounded by the sum $(n+1)^2$ over all
degree-$n$ modes on $S^3$. Hence $|R_{n\ell}|\le n+1$. On the full
circle the radial and latitude integrands are bounded by $2(n+1)$,
and their real Fourier coefficients by $4(n+1)$. Division by a positive
integer frequency preserves this bound. A rounded coefficient has
absolute value at most $5(n+1)$. There are fewer than $n+3$ frequencies.
Including the final rounding of the sum, each primitive has error at most
\[
 p_n=\frac{(n+3)(1+10(n+1))+1}{S_*}.
\]
Thus $e_r=2p_n$ bounds the errors in $B_{n\ell}(k)$ and $T_i$. In
longitude, $e_v=12/S_*$ bounds the error in $V_j$. Indeed, for $m>0$ the
endpoint formulas have prefactor $4/(m\pi)<1$, rounded with error at
most $2/S_*$. Each product incurs one further rounding. The constant
longitude mode is integrated exactly.

Let $N=128$. By Cauchy--Schwarz, $\sum_i|T_i|\le\sqrt{2}$ and
$|B_{n\ell}(k)|\le\pi/2$, while $\sum_j|V_j|\le1$. Replacing the
radial, latitude and longitude factors successively in the cell sum,
and including one rounding of each inner sum and the outer sum, gives
the error bound
\[
 \epsilon_n=\tfrac32 e_r+
 (\tfrac32+Ne_r)Ne_v(2+e_r)+Ne_r(2+e_r)+(\tfrac52+Ne_r)/S_* .
\]
If $\widehat H$ is the computed value of $H=H_{n\ell m}(h)$,
then $|\widehat H-H|\le\epsilon_n$, and hence
$|\widehat H^2-H^2|\le 2|\widehat H|\epsilon_n+\epsilon_n^2$.
Summing the squared-coefficient intervals over modes with weight $(-1)^\ell$
for $c_n$ or weight one for $e_n$, and
averaging over profiles with weights $\mu_h$ yields
the intervals for $c_n$ and the lower bounds for $e_n$ used in
Section~\ref{upper:table}.

\end{document}